\documentclass[12pt,reqno]{amsart}
\usepackage{amsmath,amsthm,amsfonts,amssymb,mathrsfs,graphicx}
\usepackage{array,enumerate,booktabs,xcolor,microtype}
\usepackage{mathtools}
\usepackage{tikz}
\definecolor{deepblue}{RGB}{27,60,97}
\definecolor{inkgreen}{RGB}{0,91,82}
\usepackage[colorlinks,citecolor=inkgreen,linkcolor=deepblue,
 urlcolor=deepblue,pagebackref,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Sharp Lp Bounds for Marcinkiewicz Integrals under the Grafakos-Stefanov Condition},pdfauthor={Jiecheng Chen, Dashan Fan, Weitao Hu, and Shaolei Ru},bookmarksnumbered=true}
\allowdisplaybreaks[4]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter
\def\@biblabel#1{#1.}
\makeatother
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\eps}{\varepsilon}
\newcommand{\N}{\mathbb N}
\newcommand{\Sph}{\mathbb{S}^{n-1}}

\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\dist}{\operatorname{dist}}
\definecolor{rangeink}{RGB}{13,79,95}
\definecolor{rangefill}{RGB}{217,238,239}
\definecolor{exink}{RGB}{144,60,25}
\definecolor{exfill}{RGB}{252,232,211}
\definecolor{axes}{RGB}{36,50,60}
\definecolor{oldline}{RGB}{77,100,118}
\tikzset{borderplot/.style={draw=rangeink,line width=1.05pt},
         oldplot/.style={draw=oldline,dash pattern=on 4pt off 2.3pt,line width=.62pt},
         wulabel/.style={font=\small,text=oldline!84!black,fill=rangefill,inner sep=1.25pt},
         plotaxis/.style={draw=axes,line width=.5pt},
         plottext/.style={font=\small,text=axes,inner sep=1pt},
         finegrid/.style={draw=axes!15,line width=.3pt}}
\newcommand{\FullRangePlot}[5]{%
\begin{tikzpicture}[x=11.7cm,y=6.8cm,font=\small]
 \fill[exfill] (0,0) rectangle (1,1);
 \fill[rangefill]
   plot[domain=0:1,samples=81] (\x,{(#1)*(1-\x)/(1+\x)})
   -- plot[domain=1:0,samples=81] (\x,{1-(#1)*(1-\x)/(1+\x)}) -- cycle;
 \foreach \x in {0.2,0.3333333,0.5,0.6666667,0.8,0.9}
    {\draw[finegrid] (\x,0)--(\x,1);}
 \draw[finegrid] (0,0.5)--(1,0.5);
 \draw[plotaxis,draw=axes!48] (0,1)--(1,1);
 \draw[plotaxis,dotted,draw=axes!50] (1,0)--(1,1);
 \draw[plotaxis,->] (0,0)--(1.049,0) node[right,plottext] {$\alpha$};
 \draw[plotaxis,->] (0,0)--(0,1.077) node[above,plottext] {$1/p$};
 \draw[oldplot] plot[domain=0:1,samples=81] (\x,{(1-\x)/(3+\x)});
 \draw[oldplot] plot[domain=0:1,samples=81] (\x,{1-(1-\x)/(3+\x)});
 \draw[borderplot] plot[domain=0:1,samples=81] (\x,{(#1)*(1-\x)/(1+\x)});
 \draw[borderplot] plot[domain=0:1,samples=81] (\x,{1-(#1)*(1-\x)/(1+\x)});
 \foreach \x/\lx in {0/0,0.2/{\tfrac12},0.3333333/1,0.5/2,0.6666667/4,0.8/8,0.9/18,1/{\infty}}{
   \draw[plotaxis] (\x,0)--++(0,-.019) node[below=1.6pt,plottext] {$\lx$};}
 \foreach \y/\ly in {0/0,.5/{\tfrac12},1/1}{
   \draw[plotaxis] (0,\y)--++(-.009,0) node[left=1.5pt,plottext] {$\ly$};}
 \node[plottext,anchor=east,text=rangeink] at (-.011,{#1}) {$#2$};
 \node[plottext,anchor=east,text=rangeink] at (-.011,{1-(#1)}) {$#3$};
 \foreach \y in {{#1},{1-(#1)}}{\draw[rangeink,fill=white,line width=.8pt] (0,{\y}) circle[radius=1.9pt];}
 \foreach \y in {0,1}{\draw[rangeink,fill=white,line width=.8pt] (1,\y) circle[radius=1.9pt];}
 \pgfmathsetmacro{\wux}{.415}
 \pgfmathsetmacro{\wuy}{(1-\wux)/(3+\wux)}
 \pgfmathsetmacro{\wuangle}{atan(4*6.8/(11.7*(3+\wux)^2))}
 \node[wulabel,rotate=\wuangle,anchor=north] at (\wux,{1-\wuy-.013}) {Wu (2006)};
 \node[wulabel,rotate=-\wuangle,anchor=south] at (\wux,{\wuy+.013}) {Wu (2006)};
 \node[text=exink,font=\footnotesize] at (.138,.940) {Counterexamples};
 \node[text=exink,font=\footnotesize] at (.138,.060) {Counterexamples};
 \node[text=rangeink,fill=rangefill,inner sep=3pt,font=\normalsize] at (.5,.550)
      {Strong type in $\R^{#5}$ for every admissible kernel};
 \node[text=rangeink,fill=rangefill,inner sep=3pt,font=\normalsize] at (.5,.439)
      {$\displaystyle #4$};
\end{tikzpicture}}

\begin{document}
\setlength{\abovedisplayskip}{4pt plus 3pt minus 1.5pt}
\setlength{\belowdisplayskip}{4pt plus 3pt minus 1.5pt}
\setlength{\jot}{2.5pt}
\begin{center}
{\LARGE Sharp $L^p$ Bounds for Marcinkiewicz Integrals\\[.12em]
under the Grafakos--Stefanov Condition\\[.12em]
\par}
\medskip
{\large Jiecheng Chen, Dashan Fan, Weitao Hu, and Shaolei Ru}
\par\medskip
{\small
School of Mathematical Sciences, Zhejiang Normal University,\\
Jinhua 321004, Zhejiang, China
\par\medskip
\begin{tabular}{@{}l@{\enspace}l@{\qquad}l@{\enspace}l@{}}
  J.~Chen & \href{mailto:jcchen@zjnu.edu.cn}{jcchen@zjnu.edu.cn} &
  D.~Fan & \href{mailto:fandashan2@zjnu.edu.cn}{fandashan2@zjnu.edu.cn}\\
  W.~Hu & \href{mailto:huweitao@zjnu.edu.cn}{huweitao@zjnu.edu.cn} &
  S.~Ru & \href{mailto:rushaolei@zjnu.edu.cn}{rushaolei@zjnu.edu.cn}
\end{tabular}\par}
\end{center}
\medskip

\noindent\textbf{Abstract.}
We determine the sharp $L^p$ range for the Marcinkiewicz integral
under the Grafakos--Stefanov condition of order $1+\alpha$ in
dimensions $2\le n\le12$. For every $\alpha>0$ it is $[q',q]$,
where $q=(4+2/(n-1))(1+\alpha)$, with strong type at both endpoints.
For $n\ge13$ the same conclusion holds above an explicit threshold
$\alpha_n$ ($\alpha_{13}\approx0.050563$). At equality only the
two endpoints remain undecided. Below the threshold we obtain
strong type on $(R',R)$, where $4(1+\alpha)<R<q$, leaving
$[q',R']$ and $[R,q]$ open. In every dimension a single admissible
kernel for each $\alpha$ violates restricted weak type at every
exponent outside $[q',q]$ in $(1,\infty)$. We estimate sparse
projections by comparing the two ends of a directional path and
combine annular moment bounds with counting across scales.



\section{Introduction and Main Results}

We study how angular concentration near equators affects the $L^p$
bounds of the Marcinkiewicz integral. Let $n\ge2$, let $d\theta$
denote surface measure on $\Sph$, and extend $\Omega$ homogeneously
of degree zero. Assume
\begin{equation}\label{intro:cancel}
 \Omega\in L^1(\Sph),\qquad \int_{\Sph}\Omega(\theta)\,d\theta=0 .
\end{equation}
For $1<p<\infty$, Calder\'on and Zygmund \cite{CZ52,CZ} proved that
$\Omega\in L\log L(\Sph)$ implies $L^p(\R^n)$ boundedness of
\[
 T_\Omega f(x)=\operatorname{p.v.}\int_{\R^n}
 \frac{\Omega(y)}{|y|^n}f(x-y)\,dy .
\]
Connett~\cite{Connett} and, independently, Ricci and Weiss~\cite{RW}
obtained the same conclusion for $\Omega\in H^1(\Sph)$. For odd
$\Omega$, the method of rotations requires only $L^1(\Sph)$
\cite{GSsurvey,Stein70}.

Stein \cite{Stein58} extended the square function of Marcinkiewicz
\cite{Marc} to $\R^n$. We use the normalization of Chen, Fan and Pan
\cite[(1.2)--(1.3)]{CFP}. For $f\in\mathcal S(\R^n)$ put
\begin{equation}\label{intro:identity}
 \mu_\Omega(f)(x)=\left(\int_\R |2^{-t}F_{\Omega,t}(x)|^2\,dt\right)^{1/2},
 \quad F_{\Omega,t}(x)=\int_{|y|<2^t}
       \frac{\Omega(y)}{|y|^{n-1}}f(x-y)\,dy .
\end{equation}
Both operators use the same averages. Indeed,
$T_\Omega f=(\log 2)\int_\R 2^{-t}F_{\Omega,t}\,dt$ by Fubini and
$(\log 2)\int_{\log_2 r}^\infty 2^{-t}\,dt=1/r$.
By \eqref{intro:cancel} we may first subtract $f(x)\one_{\{r<1\}}$
from $f(x-r\theta)$ to ensure absolute convergence.

Stein \cite{Stein58} proved $L^p$ boundedness of $\mu_\Omega$ for
$1<p\le2$ with Lipschitz kernels. Benedek, Calder\'on and Panzone
\cite{BCP} obtained $1<p<\infty$ for $C^1$ kernels. Walsh~\cite{Walsh}
identified $1/2$ as the optimal logarithmic power in $L(\log^+L)^{1/2}$
at $p=2$. Ding, Fan and Pan \cite{DFP} established the full range
for $\Omega\in H^1(\Sph)$, and Al-Salman, Al-Qassem, Cheng and Pan
\cite{AS} proved that Walsh's power suffices throughout $1<p<\infty$.

The $L(\log^+ L)^{1/2}$ condition is rearrangement invariant.
The condition of Grafakos and Stefanov \cite{GS} for $T_\Omega$
measures concentration near equators. For $\alpha>0$ we call
$\Omega$ \emph{admissible} if \eqref{intro:cancel} holds and
\begin{equation}\label{intro:GS}
 G_{\alpha}(\Omega):=
 \sup_{\xi\in\Sph}\int_{\Sph}
 |\Omega(\theta)|\left(\ln\frac{1}{|\theta\cdot\xi|}\right)^{1+\alpha}
 \,d\theta<+\infty .
\end{equation}
In particular, for $0<\delta<1$,
\[
 \sup_{\xi\in\Sph}\int_{|\theta\cdot\xi|\le\delta}
    |\Omega(\theta)|\,d\theta
 \le \frac{G_\alpha(\Omega)}{(\ln(1/\delta))^{1+\alpha}} .
\]
This controls all caps of radius $\delta$ centered on the same
equator simultaneously. To see why these bands occur, take
$\zeta\ne0$ and $\xi=\zeta/|\zeta|$. Then
\[
 \left|\int_0^1 e^{-2\pi i2^t r\theta\cdot\zeta}\,dr\right|
 \lesssim \min\{1,(2^t|\zeta|\,|\theta\cdot\xi|)^{-1}\}.
\]
At $2^t|\zeta|=e^D>1$ the band without decay has width $e^{-D}$
and mass at most $D^{-1-\alpha}G_\alpha(\Omega)$. Higher moments
require spatial overlap estimates as $\xi$ varies.

Write $p'=p/(p-1)$ and $p^\#=\max(p,p')$ for $1<p<\infty$.
For $T_\Omega$, Fan, Guo and Pan \cite[Theorem~1]{FGP} obtained
$p^\#<2(1+\alpha)$. Counterexamples of Grafakos, Honz\'ik and
Ryabogin \cite{GHR} and Honz\'ik \cite{H} show the dependence on
$\alpha$. Recently, Chen, Fan, Hu and Ru~\cite{planar,three} determined
the sharp $L^p$ ranges for $T_\Omega$ under \eqref{intro:GS} in
dimensions two and three and settled both endpoint questions.
At $\alpha=1/3$ and $1/5$ the respective ranges are $(4/3,4)$
and $(3/2,3)$.

For $\mu_\Omega$, the identity case of Chen, Fan and Pan
\cite[Theorem~1]{CFP} and Wu's theorem on surfaces of revolution
\cite[Theorem~3]{Wu} give, respectively,
\begin{equation}\label{intro:previous}
 p^\#<2(1+\alpha)\qquad\text{and}\qquad p^\#<3+2\alpha .
\end{equation}
The parameter in \cite[(1.3)]{Wu} is $1+\alpha$. Taking $\phi\equiv0$ and
testing on $f\otimes g$ in $\R^n\times\R$ gives
$\sqrt{\log 2}\,\mu_\Omega(f)(x)|g(u)|$ after the change $r=2^t$.
Hu and Chen \cite[Theorem~1.1]{HC} constructed an admissible even
planar kernel for which weak type fails when $1<p<6(1+\alpha)/(5+6\alpha)$.
The two planar ranges left open were
\[
 \frac{6(1+\alpha)}{5+6\alpha}\le p\le
 \frac{3+2\alpha}{2(1+\alpha)}
 \qquad\text{and}\qquad 3+2\alpha\le p<\infty .
\]
Nonlinearity precludes a direct duality argument for the upper gap.

\subsection{Main results}
For which $1<p<\infty$ is $\mu_\Omega$ bounded on
$L^p(\R^n)$ for \emph{every} admissible kernel? Set
\begin{equation}\label{intro:q}
 d=n-1,\qquad P=n/d,\qquad \beta=1+P,\qquad
 q=2\beta(1+\alpha)=\left(4+\frac2d\right)(1+\alpha).
\end{equation}
In the plane $q'$ is the threshold in \cite{HC}. To see why $q$
also enters, use Cauchy--Schwarz on a bounded interval $I$ to obtain
\[
 \left|\int_I 2^{-t}F_{\Omega,t}(x)\,dt\right|
 \le |I|^{1/2}\mu_\Omega(f)(x).
\]
For real even $\Omega$, the operator
$S_I f=|I|^{-1/2}\int_I 2^{-t}F_{\Omega,t}\,dt$ is self-adjoint.
Restricted weak type $(p,p)$ of $\mu_\Omega$ would therefore give
\[
 |\langle S_I\one_A,\one_B\rangle|
 \lesssim_{p,\Omega}
 \min\{|A|^{1/p}|B|^{1/p'},\,|A|^{1/p'}|B|^{1/p}\}
\]
uniformly in $I$ for sets $A,B$ of finite measure. Thus one
construction tests both $p$ and $p'$ in Theorem~\ref{thm:obstruction}.

For sufficiency, a point hit by $k$ of $m$ directions costs
$(m/k)^z$ in \eqref{target}, requiring a moment $v>2+z$.
For $n\ge13$ put $B(z)=z(z+1)^2/(z+2)$ and define
\begin{equation}\label{intro:phi}
 \begin{aligned}
 Z_n&=\inf\{z\in[19/8,n-2]:\lceil z+1\rceil+B(z)+\Psi(z)>d\},\\
 \alpha_n&=\frac{2+Z_n}{4+2/d}-1 .
 \end{aligned}
\end{equation}
Here $\Psi(z)$ is the finite maximum in \eqref{ends:gain}. Its first
term suffices for $13\le n\le20$. In particular,
$\alpha_{13}\approx0.050563$ and $\alpha_{20}\approx0.312540$.
The endpoint argument in Section~\ref{sec:strategy} requires
$2+Z_n<q$, equivalently $\alpha>\alpha_n$.

\begin{theorem}[Strong type]\label{main}
Let $n\ge2$, $\alpha>0$ and let $\Omega$ be admissible. Then
\begin{equation}\label{intro:strong}
 \|\mu_\Omega(f)\|_{L^p(\R^n)}
 \le C_{n,p,\alpha}\bigl(\|\Omega\|_1+G_{\alpha}(\Omega)\bigr)\|f\|_{L^p(\R^n)}
\end{equation}
in the following ranges.
\begin{enumerate}
\item If $2\le n\le12$, or if $n\ge13$ and $\alpha>\alpha_n$, the estimate
holds for $q'\le p\le q$.
\item If $n\ge13$ and $0<\alpha\le\alpha_n$, the estimate holds for
$R'<p<R$, where
\begin{equation}\label{intro:R}
 R=R_n(1+\alpha)=\frac{4(1+\alpha)(H_*-1)}{H_*-2(1+\alpha)},\qquad H_*=d Z_n .
\end{equation}
\end{enumerate}
\end{theorem}

Recall that restricted weak type $(p,p)$ means
\[
  \|\mu_\Omega(\one_E)\|_{L^{p,\infty}(\R^n)}\le C|E|^{1/p}
\]
for all measurable $E$ of finite measure, with $C$ independent of $E$.

\begin{theorem}[Counterexamples in every dimension]\label{thm:obstruction}
For every $n\ge2$ and $\alpha>0$ there is a single real even
admissible kernel, bounded from below, for which $\mu_\Omega$
fails to be of restricted weak type $(p,p)$ at every $1<p<\infty$ with
$p^\#>q$.
\end{theorem}

\clearpage
\subsection{Sharp ranges and remaining gaps}\label{intro:scope}
\leavevmode\par\nobreak\smallskip
\noindent
\textbf{In dimensions two through twelve, the range is sharp for
every $\alpha>0$.} With $q=(4+2/(n-1))(1+\alpha)$, we have
\[
  \mu_\Omega\text{ is bounded on }L^p(\R^n)
  \text{ for every admissible }\Omega
  \quad\Longleftrightarrow\quad q'\le p\le q .
\]
By Theorems~\ref{main} and~\ref{thm:obstruction}, the same equivalence
holds for restricted weak type. A single kernel for each $(n,\alpha)$
witnesses failure throughout the complement of $[q',q]$ in $(1,\infty)$.
Table~\ref{tab:scope} also covers $n\ge13$, with $R$ as in \eqref{intro:R}.

\begin{table}[!ht]
\centering
\caption{Strong type and unresolved exponents for $\mu_\Omega$.}\label{tab:scope}
\small
\renewcommand{\arraystretch}{1.31}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}cccc@{}}
\toprule
Dimension & Parameter & Strong type for all admissible $\Omega$ & Undecided $p$\\
\midrule
$2\le n\le12$ & $\alpha>0$ & $[q',q]$ & None\\
$n\ge13$ & $\alpha>\alpha_n$ & $[q',q]$ & None\\
$n\ge13$ & $\alpha=\alpha_n$ & $(q',q)$ & $\{q',q\}$\\
$n\ge13$ & $0<\alpha<\alpha_n$ & $(R',R)$ & $[q',R']\cup[R,q]$\\
\midrule
\multicolumn{4}{@{}c@{}}{In all four cases restricted weak type can fail for $1<p<q'$ or $q<p<\infty$.}\\
\bottomrule
\end{tabular*}
\end{table}

For $n\ge13$, $\alpha_n$ is the threshold for our endpoint argument. Whether the
optimal range changes there remains open. For $0<\alpha\le\alpha_n$,
$2(1+\alpha)\le(2+Z_n)/(2+1/d)<Z_n$, so $H_*>2(1+\alpha)$ and
\begin{equation}\label{intro:gap}
 R-4(1+\alpha)=\frac{4(1+\alpha)(1+2\alpha)}{H_*-2(1+\alpha)},\qquad
 \frac1R-\frac1q=\frac{\alpha_n-\alpha}{2(1+\alpha)(H_*-1)}.
\end{equation}
The second identity gives the width of each gap in $1/p$. At
$\alpha=\alpha_n$, $R=q$ and only $q',q$ remain open. For example,
when $n=13$, the upper gap is $[R,4.375]$ with $R\approx4.37481$ at
$\alpha=0.05$, while both endpoints are attained at $\alpha=0.051$.

For fixed $\alpha>0$, the largest range valid in \emph{every}
dimension (with constants depending on $n$) is
\[
 p^\#\le4(1+\alpha).
\]
Indeed, $R>4(1+\alpha)$ whenever \eqref{intro:R} applies, and
$q\downarrow4(1+\alpha)$ as $n\to\infty$. Thus Theorem~\ref{main}
improves Wu's $p^\#<3+2\alpha$ throughout this range, while
Theorem~\ref{thm:obstruction} excludes each larger $p^\#$ for all
sufficiently large $n$.

Figures~\ref{fig:two} and~\ref{fig:three} illustrate the exact ranges
\[
 \R^2:\ \frac{6(1+\alpha)}{5+6\alpha}\le p\le6(1+\alpha),\qquad
 \R^3:\ \frac{5(1+\alpha)}{4+5\alpha}\le p\le5(1+\alpha).
\]
At $\alpha=1$, for instance, $p=11$ belongs to the planar range alone. At the transition
values for $T_\Omega$, the two sharp ranges are
\[
 \begin{array}{c|cc}
 (n,\alpha)& T_\Omega\ \text{\cite{planar,three}} & \mu_\Omega\\ \hline
 (2,1/3)&(4/3,4)&[8/7,8]\\
 (3,1/5)&(3/2,3)&[6/5,6]
 \end{array}.
\]

\clearpage
\begin{figure}[!p]
\centering
\FullRangePlot{1/6}{\tfrac16}{\tfrac56}{\frac{1}{6(1+\alpha)}\le\frac1p\le 1-\frac{1}{6(1+\alpha)}}{2}
\caption{The plane. The solid curves belong to the blue strong type
region. In the outer regions one kernel for each $\alpha$ violates
restricted weak type. The dashed curves bound Wu's open range.}
\label{fig:two}
\end{figure}
\begin{figure}[!p]
\centering
\FullRangePlot{1/5}{\tfrac15}{\tfrac45}{\frac{1}{5(1+\alpha)}\le\frac1p\le 1-\frac{1}{5(1+\alpha)}}{3}
\caption{Three dimensions, with the same conventions as in
Figure~\ref{fig:two}. In both plots the horizontal position is
$\alpha/(2+\alpha)$ and the tick labels give $\alpha$. Open circles
indicate limiting values only.}
\label{fig:three}
\end{figure}

\clearpage
\subsection{Proof strategy}\label{sec:strategy}
On a time interval of length $D$, an average $2^{-t}F_{\Omega,t}$
close to one contributes $\asymp D$ to the time integral and
$\asymp\sqrt D$ to $\mu_\Omega$. We estimate both its size and
its duration.

\[
 \underbrace{\text{GS condition}}_{\eqref{intro:GS},\,\eqref{eq:strip}}
 \Rightarrow
 \underbrace{\text{Sparse projections}}_{\text{Sections~\ref{sec:line} and \ref{sec:geometry}}}
 \Rightarrow
 \underbrace{\text{Annular moments}}_{\text{Proposition~\ref{prop:marcinterval}}}
 \Rightarrow
 \underbrace{\text{Strong endpoints}}_{\text{Section~\ref{sec:sum}}}.
\]
Fix $D=2^j\ge1$, $N=D^{1+\alpha}$ and $I\subset[3D,7D]$ with
$|I|\asymp D$. On a rescaled annulus let $F_I$ be the square
function operator normalized by $|I|^{-1/2}$ as in
Section~\ref{sec:commoninterval}. For $g\in L^2$, $|g|\le1$,
the band mass $O(N^{-1})$ gives \eqref{eq:marcprofiles}. Near
$q$ we seek the extra factor $N^{-1/d}$ in the second estimate below.
\[
 \underbrace{\|F_Ig\|_2^2\lesssim N^{-2}E_D(g)}_{\text{Fourier estimate}}
 \qquad
 \underbrace{\|F_Ig\|_v^v\lesssim N^{-2-1/d}E_D(g)}_{\text{target near }q},
 \qquad E_D(g)\lesssim\|g\|_2^2 .
\]

Compare two separated times. The earlier average localizes to small
cubes and controls the cost of discarding dense projections.
The later profile varies slowly along each line, so we count the
remaining lines by their projections. For $m$ equally weighted
directions, fixed heights and a fixed subdivision of $I$, the first
generation of surviving cubes has band count $K$, density bound $h$
and weighted projection measure $M_\eta$ satisfying
\[
 K\lesssim m/N,\qquad h\lesssim N^{-1},\qquad
 M_\eta\lesssim (m/N)E_D(g).
\]
For $n\ge5$ and $k\asymp m$ hits, summing \eqref{target} gives
\[
 K M_\eta k^{-2}h^{1/d}\lesssim N^{-2-1/d}E_D(g).
\]
Small $k/m$ and short intervals impose lower bounds on $v$.
Restoring the factor $|I|^{1/2}$ gives
\[
 D^{v/2}N^{-\beta}=D^{(v-q)/2}.
\]
At $v=q$ there is no decay in $D$. To count simultaneous large
outputs, Section~\ref{sec:commoninterval} extracts three separated
intervals. The first controls local density and the other two supply
projections for comparing depths. Section~\ref{sec:sum} combines
this count with moments $v_-<q<v_+$ for both the linear map into
$L^2(dt)$ and its adjoint.

The geometric thresholds are
\begin{equation}\label{intro:zn}
 z_n=\begin{cases}24/11,&5\le n\le12,\\ Z_n,&n\ge13,\end{cases}
 \qquad
 v_*=\begin{cases} n+1/d,& 2\le n\le4,\\ 2+z_n,& n\ge5.\end{cases}
\end{equation}
For $n\ge3$, using Lemma~\ref{lem:recursive} alone in the
two-interval estimate requires $v>n+1/d$. As $\alpha\downarrow0$,
\[
 \begin{array}{c|ccc}
 n& n+1/d &&\lim_{\alpha\downarrow0}q\\ \hline
 4&13/3&<&14/3\\
 5&21/4&>&9/2
 \end{array}
\]
Thus in dimension five this argument already misses small $\alpha$.
For $n\ge5$ the paths in Section~\ref{sec:geometry} reduce the
loss in $m/k$ and replace $n+1/d$ by $2+z_n$. For $n\le4$ one
may skip that section.

Time subdivision requires $v>4+2\alpha$. Since $4+2\alpha<q$ and
$2+24/11\le4+2/d$ for $5\le n\le12$, the condition for choosing
$v_\pm$ is precisely
\[
 \max(4+2\alpha,v_*)<q
 \quad\Longleftrightarrow\quad
 n\le12\ \text{ or }\ (n\ge13,\ \alpha>\alpha_n).
\]

The constants in $\lesssim$ and $\asymp$ may depend on $n,\alpha$
and fixed exponents, but are uniform in scales, list sizes and
finite truncations unless indicated. Logarithms are natural by default.

\section{Preliminaries and Geometric Incidence Estimates}\label{sec:line}
Following \cite{DR}, we localize the multiplier to angular bands.
The band count controls line integrals, while transversality
controls intersections of the corresponding cylinders.

\subsection{Reduction to line averages}

To replace radial decay by exact frequency support, we match the
masses of two kernels on each line. Use the phase $-2\pi ix\cdot\xi$
and a smooth even cutoff $\psi$, nonincreasing on $[0,\infty)$,
with $\one_{[-1,1]}\le\psi\le\one_{[-3/2,3/2]}$. Set $H=L^2(\R,dt)$.
By \eqref{intro:identity},
\[
 \mu_\Omega(f)(x)=\bigl\|2^{-t}F_{\Omega,t}(x)\bigr\|_H .
\]
Let $L_t$ be the operator with symbol
\[
 L_t(\xi)=\int_{\Sph}\Omega(\theta)\psi(2^t\theta\cdot\xi)\,d\theta.
\]
We claim that
\[
 \|2^{-t}F_{\Omega,t}-L_t f\|_{L^p(H)}
 \lesssim_p\|\Omega\|_1\|f\|_p,\qquad 1<p<\infty .
\]
In polar coordinates the error on each line has kernel
$K(x)(t)=2^{-t}k(2^{-t}x)$, where
$k=\one_{[0,1]}-\check\psi$ and $\int k=0$.
Since $|\widehat k(\tau)|\lesssim\min(|\tau|,|\tau|^{-1})$,
Plancherel gives the $L^2$ bound. Also
$\|K(x)\|_H\lesssim |x|^{-1}$ and, for $|x|>2|h|$,
\[
 \|K(x-h)-K(x)\|_H
 \lesssim |h|^{1/2}|x|^{-3/2}+|h||x|^{-2}.
\]
The terms follow from the indicator difference on an interval of length
$O(|h|/|x|)$ at $2^t\asymp|x|$ and the $H$-norm of the smooth
term's derivative. Apply the Hilbert-valued Calder\'on--Zygmund
theorem \cite{BCP,Stein93} and duality on the line, then Fubini
and Minkowski in $\theta$.

At depth $D$, the bound $D^{1+\alpha}O(D^{-1-\alpha})=O(1)$
is not summable. We sum first at each $\theta$ and normalize
to a probability measure for later sampling.

Normalize $\|\Omega\|_1+G_{\alpha}(\Omega)\le1$ and write
$d\nu(\theta)=(|\Omega(\theta)|+(1-\|\Omega\|_1)/|\Sph|)\,d\theta$,
$c(\theta)\,d\nu(\theta)=\Omega(\theta)\,d\theta$. Thus $\nu$ is an absolutely continuous
probability of bounded moment, $|c|\le1$ and $\int c\,d\nu=0$.
For fixed $C,a>0$,
\begin{equation}\label{eq:strip}
 \sup_{\xi\in\Sph}\sum_{j\ge0}2^{j(1+\alpha)}
 \nu\{\theta:|\theta\cdot\xi|\le C2^{-a2^j}\}\lesssim_{a,C,\alpha,n}1.
\end{equation}
Indeed, for $s=|\theta\cdot\xi|>0$,
$\sum_{2^j\le a^{-1}\log_2(C/s)}2^{j(1+\alpha)}
\lesssim_{a,C,\alpha}1+\ln^{1+\alpha}(1/s)$.
Integrate in $\nu$ and use \eqref{intro:GS}.
It follows that $|L_t(\xi)|\lesssim(1+t+\log_2|\xi|)^{-1-\alpha}$
when $2^t|\xi|\ge1$, and $L_t(\xi)=0$ when $2^t|\xi|\le1$.
In particular $f\mapsto(L_t f)_t$ maps $L^2$ to $L^2(H)$.

To isolate $t+\log_2|\xi|\asymp D$ we pair adjacent annuli of
logarithmic width $D$ and telescope in $D$.

For $D=2^j$, $j\ge0$, let $\Delta_{a,D}$ have symbol
\[
 d_{a,D}(\xi)=\psi(2^{1-(a+1)D}|\xi|)-\psi(2^{1-aD}|\xi|),\qquad a\in\Z .
\]
Then $\sum_a d_{a,D}(\xi)=1$ for $\xi\ne0$ and
$\supp d_{a,D}\subset\{2^{aD-1}\le|\xi|\le2^{(a+1)D}\}$.
Define $S_D$ by the symbol
$\sum_a d_{a,D}(\xi)\one_{\{t\le(3-a)D\}}L_t(\xi)$.
Bounded overlap and the preceding decay give
$\|(L_t)_t-S_D\|_{L^2\to L^2(H)}\lesssim
(\int_{2D}^\infty s^{-2-2\alpha}\,ds)^{1/2}\lesssim D^{-1/2-\alpha}$.
For $D=1$, $|2^{-a}\xi|\asymp1$ and $|t+a|\lesssim1$ on each
symbol support. Integration by parts in $2^{-a}\xi$ gives, for the
$a$th spatial kernel and $l=0,1$,
\[
 \|\nabla^l K_a(x)\|_H\le C_L 2^{a(n+l)}(1+2^a|x|)^{-L}.
\]
Summation gives $O(|x|^{-n-l})$. Together with the $L^2$ bound,
the Hilbert-valued Calder\'on--Zygmund theorem yields
$S_1:L^p\to L^p(H)$ for $1<p<\infty$.

Since $d_{a,2D}=d_{2a,D}+d_{2a+1,D}$, the difference
$Y_j=S_{2D}-S_D$ has symbol
\begin{equation}\label{eq:radial}
 \sum_a d_{a,D}(\xi)\one_{\{(3-a)D<t\le(6+e_a-a)D\}}L_t(\xi),
 \quad e_a=a-2\lfloor a/2\rfloor .
\end{equation}
Hence $t+aD\in(3D,(6+e_a)D]$ with $e_a\in\{0,1\}$.
For $q>v_*$ we estimate the finite sums
\[
 \sum_jY_j:L^q\to L^q(H),\qquad
 \sum_jY_j^*:L^q(H)\to L^q
\]
uniformly in all truncations. The adjoint integrates the conjugate
symbol in $t$ and gives the $q'$ endpoint by duality.
We write $Y_j$ for either operator in arguments common to both.

\subsection{Two density estimates for transverse groups}\label{sec:count}
The line $x+\R v_i$ is determined by $\pi_i x$, where $\pi_i$
projects onto $v_i^\perp$. For unit directions $v_1,\ldots,v_m$
(repetitions allowed) and measurable $U_i\subset v_i^\perp$, put
\[
 M=\sum_i|U_i|<\infty,\qquad
 X(x)=\sum_i\one_{U_i}(\pi_i x).
\]
Thus $X(x)$ counts the indices hitting $x$. Assume
\begin{equation}\label{eq:bandinc}
 \sup_{\xi\in\Sph}\#\{i:|v_i\cdot\xi|\le r\}\le K,
 \qquad 0<r<1/10,\quad 1\le K\le m .
\end{equation}
The same stopping argument gives a density gain with exponent
$1/n$ for $E\subset\R^n$ and $1/d$ for the profiles $U_i\subset v_i^\perp$.

\begin{lemma}\label{lem:density}
Let $A$ have singular values in $[\lambda,1]$, $\lambda>0$,
and let $I_1,\ldots,I_n$ be disjoint groups such that
$w_i=Av_i/|Av_i|$ satisfy $|\det(w_{i_1},\ldots,w_{i_n})|\ge\kappa>0$
whenever $i_j\in I_j$. Suppose $E$ lies in a unit cube, every
point of $E$ has at least $k>0$ hits in each group, and
$0<\delta\le c_n\lambda^3 r^2$. The following estimates hold with
constants depending on $n,\kappa$.
\begin{enumerate}
\item[\textup{(i)}] If $k\ge K$ and $E$ has density at most $\rho$ on
each cube of side $\delta$, with $k\rho/K$ sufficiently small, then
$|E|\lesssim K k^{-2}(k\rho/K)^{1/n}M$.
\item[\textup{(ii)}] If each $U_i$ has density at most $h$ on every
ball of radius $\delta$ in its plane, with $mh/k$ sufficiently small,
then $|E|\lesssim K k^{-2}(mh/k)^{1/d}M$.
\end{enumerate}
\end{lemma}

\begin{proof}
The band count controls line integrals below scale $\delta$.
After discarding lines of high overlap we apply multilinear
Kakeya in each remaining cube.

First let $A=\mathrm{Id}$. For $G\in L^2$ supported in a ball
of fixed radius let $T_iG(z)=\int_\R G(z+tv_i)\,dt$. On each
projection plane let $P_i$ have symbol $\eta(\delta\xi)$ with $\eta$
smooth, radial, one on the unit ball and zero outside twice that ball.
Whenever $0<\delta\le r^2$,
\begin{equation}\label{eq:slicebound}
 \sum_i\|(1-P_i)T_i G\|_2^2\lesssim K\|G\|_2^2 .
\end{equation}
Indeed a smooth cutoff on the support and Cauchy--Schwarz give
$|\widehat G(\xi)|^2\lesssim_L\int|\widehat G(\zeta)|^2
(1+|\xi-\zeta|)^{-L}\,d\zeta$. Integrate on $v_i^\perp$ for
$|\xi|\ge\delta^{-1}$. For fixed $\zeta$ the part
$|\xi-\zeta|\le r/(4\delta)$ occurs for at most $K$ indices by
\eqref{eq:bandinc}. Its weight has bounded integral on each plane.
The tails sum to $O_L(m(\delta/r)^{L-d})=O(K)$ for $L>d+1$,
since $mr\lesssim K$ by averaging over $\xi\in\Sph$. Now use
$\widehat{T_iG}=\widehat G|_{v_i^\perp}$ and Plancherel.

For profiles $V_i\subset v_i^\perp$ the endpoint multilinear
Kakeya inequality \cite{BCT,Guth} gives
\begin{equation}\label{eq:groupK}
 \int_{\R^n}\prod_{j=1}^n\Big(\sum_{i\in I_j}\one_{V_i}(\pi_i x)\Big)^{1/d}\,dx
 \lesssim_{n,\kappa}\prod_{j=1}^n\Big(\sum_{i\in I_j}|V_i|\Big)^{1/d}.
\end{equation}
For a finite union of grid cubes of side $l$ in each plane, cover
each column by a tube of radius $C_n l$ and rescale
\cite{Guth}. The volume factor is $l^n=(l^d)^{n/d}$.
Approximation in measure followed by a subsequence and Fatou gives
the general case, since null sets lift to null sets. In the plane
use a change of variables for each transverse pair.

To localize \eqref{eq:groupK} below $\delta$, stop at maximal
dyadic subcubes $Q$ of the unit cube with $|E\cap Q|>a|Q|$.
For a large fixed $C_0$ take
\[
 a=C_0 k\rho/K\quad\text{in (i)},\qquad
 a=C_0(mh/k)^P\quad\text{in (ii)}.
\]
We may assume $0<a<1$. For $\ell(Q)\ge\delta$, covering gives
density $O_n(\rho)$ in (i). In (ii), $|U_i\cap\pi_i Q|\lesssim h\ell(Q)^d$,
so \eqref{eq:groupK} gives density $O_{n,\kappa}((mh/k)^P)$.
Thus $\ell(Q)<\delta$ on stopping. By differentiation and maximality
the stopped cubes cover $E$ up to a null set and satisfy
\[
 a|Q|<|E\cap Q|\le 2^na|Q|,\qquad S:=\sum_Q|Q|\le |E|/a.
\]

Take $G=\sum_Q\one_{C_3Q}$ with $C_3>C_2+10n$, $C_2>10n$ fixed.
Then $\|G\|_1\lesssim S$ and $\|G\|_2^2\lesssim S$, since
$\int G|f|\lesssim\sum_Q\int_Q\mathcal M f\lesssim S^{1/2}\|f\|_2$
for the ball maximal operator $\mathcal M$. Write $u_i=T_iG$,
$L_i=W_\delta*u_i$, where $W_\delta(z)=C_n\delta^{-d}
(1+|z|/\delta)^{-10n}$ dominates the kernel of $P_i$ in modulus.
Set $b=C_4 K/k$. Discard $i$ on $Q$ if for some $z\in\pi_i Q$,
\[
 T_i\Big(\sum_{\ell(Q')\ge\ell(Q)}\one_{C_2 Q'}\Big)(z)>C_5(b+L_i(z)).
\]
Then $\pi_i Q\subset Z_i=\{u_i>2(b+|P_i u_i|)\}$ for $C_5$ large.
Indeed $L_i$ varies by at most a fixed factor across $\pi_i Q$,
and translating the line within this projection is covered by the
larger dilates $C_3Q'$. The total measure of discarded incidences on
$E$ is therefore at most
\[
 2^na\sum_i\int_{Z_i}u_i\lesssim a b^{-1}
 \sum_i\|(1-P_i)u_i\|_2^2\lesssim a b^{-1}KS\le k|E|/4
\]
by \eqref{eq:slicebound} and a large $C_4$. On a subset $E'$ of
measure at least $|E|/2$ each group retains at least $k/2$ hits.

Let $V_{i,Q}=U_i\cap\pi_i Q$ for retained indices, empty otherwise.
Then $\sum_{Q:z\in V_{i,Q}}\ell(Q)\lesssim b+L_i(z)$.
Indeed, in any finite subsum apply the retention inequality to a
smallest cube. Each dilate meets the line in length at least its
side before dilation. Interpolate \eqref{eq:groupK} and
$|E'\cap Q|\le 2^na|Q|$ with weights $d/n,1/n$ and sum to get
\begin{equation}\label{eq:charge}
 |E|\lesssim\frac{a^{1/n}}k\sum_{i,Q}\ell(Q)|V_{i,Q}|
 \lesssim\frac{a^{1/n}}k\left(bM+\sum_i\int_{U_i}L_i\right).
\end{equation}
In (i), $\int_B G\lesssim a^{-1}|E\cap C B|\lesssim(\rho/a)|B|$
on every cube $B$ of side at least $\delta$, since each contributing
$Q$ lies in $C B$. Covering the support in a cylinder of transverse
radius $\delta\le l\le1$ by $O_n(l^{-1})$ cubes of side comparable to
$l$ gives $\int_{B(z,l)}u_i\lesssim(\rho/a)l^d$.
For larger radii use $\|G\|_1\lesssim\rho/a$. Summing annuli yields
$L_i\lesssim\rho/a\lesssim b$. In (ii) the same annular summation
on the plane gives $W_\delta*\one_{U_i}\lesssim h$, so the last
sum in \eqref{eq:charge} is $O(mh S)$. Its contribution is absorbed
because $a^{-d/n}mh/k=C_0^{-d/n}$. This proves both estimates.

For general $A$, the invariant quantity is cylinder volume
divided by $|\det A|$. Tile $y=Ax$ space by cubes of side $\lambda$
and rescale to unit size. For $w_i=Av_i/|Av_i|$ and $\pi_i'$ the
projection onto $w_i^\perp$,
\[
 |w_i\cdot\xi|\le\lambda r,\quad |\xi|=1
 \quad\Longrightarrow\quad
 |v_i\cdot A^{\mathsf T}\xi|\le r|A^{\mathsf T}\xi|,
\]
since $|A^{\mathsf T}\xi|\ge\lambda$. Moreover
$\pi_i'A=(\pi_i'A|_{v_i^\perp})\pi_i$, with restricted singular
values in $[\lambda,1]$ by comparison of distances to the lines.
Before rescaling, inverse images of the $\delta$-cubes or
$\delta$-balls have inradius $\gtrsim\delta$. A maximal separated
net covers them by the original test sets of comparable total
volume. The density bounds thus persist up to dimensional factors
at scale $\delta/\lambda\le(\lambda r)^2$.

Restrict each transformed profile to the projection of its tile.
By slicing, $\lambda$ times its measure is bounded by the cylinder
volume in a fixed dilate of the tile. These dilates overlap boundedly.
For tiles meeting the transformed unit cube their preimages lie in a
fixed enlargement of the original cube. Summation and division by
$|\det A|$ therefore cost at most $C_nM$.
\end{proof}

\subsection{Selecting transverse groups}\label{sec:recursive}
The matrix separating the directions can depend on the hits at
$x$, but Lemma~\ref{lem:density} requires fixed groups and a single
matrix. We first partition the list. After normalization only
classes crossing angular cell boundaries can obstruct the selection.

Fix an integer $2\le J\le m/4$.
There is a partition into at most $2J$ classes of size at most $2m/J$
such that any homogeneous linear test takes both strict signs on
at most $C_d J^{1-1/d}$ classes, after orienting the vectors in a
common open hemisphere. Indeed, in the corresponding projective chart
the tests are affine. For $d\ge2$ use Matou\v sek's partition theorem
\cite[Theorem~3.1]{Matousek} with parameter $\lfloor m/J\rfloor$.
Repeated points are allowed, by perturbing to preserve the strict signs
of one witness for each of the finitely many realized sign patterns.
For $d=1$ take consecutive groups in sorted order.

For $l=\lceil k\rceil\ge2nK$ hits indexed by $S$, use radial
isotropic normalization \cite{Barthe}. Minimize
\[
 \Phi(A)=\sum_{i\in S}\log|Av_i|-\frac ln\log\det A,\qquad
 A>0,\quad\|A\|=1 .
\]
By \eqref{eq:bandinc} at a top eigenvector,
$\Phi(A)\ge(l-K)\log r+(K-l/n)\log\lambda$ for the smallest
eigenvalue $\lambda$. Since $K-l/n\le-l/(2n)$ and
$\Phi(\mathrm{Id})=0$, a minimizer exists with $\lambda\ge r^{2n}$.
Scale invariance and polar decomposition extend minimality to
invertible matrices with $|\det A|$ in the logarithm. Thus, for
every symmetric $H$,
\[
 \left.\frac{d}{dt}\Phi((\mathrm{Id}+tH)A)\right|_{t=0}=0
 \quad\Longrightarrow\quad
 \frac1l\sum_{i\in S} w_iw_i^{\mathsf T}=\frac{\mathrm{Id}}n .
\]

On the transformed sphere take a fixed fine net of normals, rotated
slightly to avoid zero signs on the list. Approximating normalized
differences by net points makes each sign cell have diameter less
than $(2\sqrt n)^{1-n}/(4n)$. Pulled back to the chart, the tests
cut at most $Z=C_nJ^{1-1/d}$ classes in all. If fewer than $k/(4n)$
chosen hits are in cut classes, the remaining second moment matrix
with divisor $l$ is at least $\mathrm{Id}/(2n)$. Testing a normal to
any proper subspace yields at least $k/(4n)$ hits at distance
$\ge(2\sqrt n)^{-1}$ from it. Successive selection gives
$\gtrsim_n k^n$ tuples with absolute determinant $\ge(2\sqrt n)^{1-n}$.
A single product of cells contains $\gtrsim_n k^n$ such tuples.
The diameter bound gives uniform transversality throughout the
product. Its factors therefore supply $n$ disjoint unions of uncut
classes, each with at least $c_n k$ hits.

Fix one witnessing $A$ per realizable choice of groups.
Since $\lambda\ge r^{2n}$, $\delta\le c_n r^{6n+2}$ suffices in
Lemma~\ref{lem:density}.

For sparse point sets keep $J$ fixed. If the transverse selection
fails, at least $k/(4n)$ hits lie in at most $Z$ cut classes.
We choose $z$ so that recursion on these classes gives a contraction.

\begin{lemma}\label{lem:recursive}
Assume \eqref{eq:bandinc} and put $b=1-1/d+\eps$,
$z=(d-1)(1-1/n)+\eps$, $0<\eps<1/d$.
Let $E$ in a unit cube have density at most $\rho$ on every cube
of side $0<\delta\le c_n r^{6n+2}$. If $k\rho/K\le c_n$ and
$C_{n,\eps}m^b K^{1-b}\le k\le m$, then
\[
 |\{x\in E:\#\{i:\pi_i x\in U_i\}\ge k\}|
 \lesssim_{n,\eps}(m/k)^z Kk^{-2}(k\rho/K)^{1/n}M.
\]
\end{lemma}
\begin{proof}
With $p_0=2-1/n+z$ prove the bound
$C_*K^{1-1/n}\rho^{1/n} M m^z k^{-p_0}$ by induction on $m$,
allowing real thresholds. Fix a large $J=J(n,\eps)$ and take
$C_{n,\eps}$ so large that $m\ge4J$ and $c_n k\ge2nK$
whenever the hypotheses are nonvacuous.
For points giving the transverse unions above,
Lemma~\ref{lem:density}(i) with threshold $c_n k$ and the
$O_{n,J}(1)$ possible unions gives a total of
$O_{n,J}(K^{1-1/n}\rho^{1/n} M k^{-2+1/n})$.

In the remaining case at least $k/(4n)$ chosen hits lie in cut classes.
Write $X_\nu$ for the hit count in class $\nu$ of size $m_\nu$,
$M_\nu$ for its profile cost, and $t_0=k/(8nZ)$.
Then $\sum_\nu\min(X_\nu,k)\one_{\{X_\nu\ge t_0\}}\ge k/(8n)$.
For large $J$, $t_0/k\ge(2/J)^b$, so the induction hypotheses hold
for $t_0\le t\le\min(k,m_\nu)$ with list size $m_\nu$.
Indeed $t\ge C_{n,\eps} m_\nu^b K^{1-b}$, which also forces
$m_\nu\ge K$ on nonempty threshold intervals. Layer integration
(including the term at $t_0$) bounds the measure in this case by
\begin{align*}
 \frac{8n}{k}\sum_\nu\int_E\min(X_\nu,k)\one_{\{X_\nu\ge t_0\}}
 &\lesssim C_*K^{1-1/n}\rho^{1/n} k^{-1}t_0^{1-p_0}
 \sum_\nu m_\nu^z M_\nu\\
 &\lesssim C_*K^{1-1/n}\rho^{1/n} M m^z k^{-p_0}
 J^{(1-1/d)(p_0-1)-z}.
\end{align*}
The exponent is $-\eps/d$. Choose $J$ to absorb this cost and
then $C_*$ for the first case.
\end{proof}

For comparing depths, a polynomial loss in $m/k$ is harmless.
Taking $J\asymp_n(m/k)^d$ with a large constant makes $2mZ/J<k/(4n)$, avoiding
recursion and retaining the gain $h^{1/d}$.

\begin{lemma}\label{lem:singlelayer}
Let $2\le A_0\le A$, $B\ge2$, $N=D^{1+\alpha}$, $\sigma=e^{-D/A_0}$,
$r=\sigma^{1/(100n)}$ and $N\ge(2A)^{C_0} B$ with $C_0$ sufficiently
large. Assume \eqref{eq:bandinc} with $K=C_\alpha A_0^{1+\alpha} m/N$, and suppose
each $U_i$ has density at most $B/N$ on every ball of radius
$\sigma$ in its plane. For a unit cube $Q$ and $k\ge m/(2A)$,
\begin{equation}\label{eq:singlelayer}
 |\{x\in Q:\#\{i:\pi_i x\in U_i\}\ge k\}|
 \lesssim A^C B^{1/d}N^{-P} M/m .
\end{equation}
Constants may depend on $n,\alpha,C_\alpha$.
\end{lemma}
\begin{proof}
Assume $k\le m$ and take $J=\lceil(C'_n m/k)^d\rceil$. Since
$K\ge1$, the lower bound on $N$ ensures $m\ge4J$ and $k\ge2nK$.
As $Z\lesssim_n J^{1-1/d}$, the cut classes contain at most
$2mZ/J\lesssim_n mJ^{-1/d}<k/(4n)$ indices for $C'_n$ large. From each of the $n$ transverse unions choose one
class carrying at least $t=c_n k/(2J)$ hits. There are at most
$(2J)^n$ ordered choices, each admitting a fixed matrix with
$\lambda\ge r^{2n}$. Apply Lemma~\ref{lem:density}(ii) with
$\delta=\sigma=r^{100n}$ and $h=B/N$, since $mh/t\lesssim AJB/N$
is small. Summing gives
\[
 C J^n K t^{-2}(mB/(Nt))^{1/d}M
 \lesssim A^{C'} B^{1/d}N^{-1-1/d}M/m ,
\]
as $J\lesssim_n A^d$. This proves \eqref{eq:singlelayer}.
\end{proof}

\section{Sparse Projections and Directional Paths}\label{sec:geometry}

For $\lambda=k/m\ll1$ the loss $\lambda^{-z}$ determines the lowest
usable moment. We estimate it along paths of incident points and lines.
Set $d=n-1$, $P=n/d$, $D_n=2^{10(n+1)^2}$ and let $\pi_i$ project
orthogonally onto $v_i^\perp$. Count indices with multiplicity.

\begin{proposition}[Sparse projections]\label{prop:sparse}
Let $n\ge5$, $1-1/d<b_0<1$, $z>z_n$, $0<r<1/10$ and $K\ge1$.
Suppose that $v_1,\ldots,v_m$ are unit vectors and
\[
 \sup_{\xi\in\Sph}\#\{i:|v_i\cdot\xi|\le r\}\le K,\qquad
 4n m^{b_0}K^{1-b_0}\le k\le m.
\]
Put $\lambda=k/m$, $0<h\le c_n\lambda$ and $0<\delta\le r^{D_n}$,
where $c_n>0$ is sufficiently small. For each $i$ let the measurable
set $U_i\subset v_i^\perp$ satisfy $|U_i\cap B|\le h|B|$ on every
$\delta$-ball of that plane, with $0<M=\sum_i|U_i|<\infty$.
If every point of a measurable set $E$ in a unit cube lies in at least
$k$ cylinders $\pi_i^{-1}U_i$, then
\begin{equation}\label{target}
 |E|\lesssim_{n,b_0,z} KM k^{-2} h^{1/d}\lambda^{-z}.
\end{equation}
\end{proposition}

\setcounter{subsection}{-1}
\subsection{An informal outline of the proof}\label{sec:outline}
At each $x\in E$ there are $\gtrsim k^n$ transverse ordered
$n$-tuples. Each contributes a factor $h^{1/d}$ by \eqref{geom:tuple}, but fixing
one index leaves up to $m^{n-1}$ choices. Thus counting at a single
point gives only
\[
 |E|\lesssim h^{1/d}\frac{m^{n-1}M}{k^n}.
\]
For $k\asymp m$ this loses a factor $\asymp m/K$ in \eqref{target}.
To exploit $\pi_i(x+tv_i)=\pi_i x$, we follow successive incidences.

If \eqref{target} fails, take a near maximizer of
$|E|k^2\lambda^z/(KMh^{1/d})$ under restriction.
Start with $X$ uniform on $E$. Choose $\ell$ uniformly among
$k$ selected lines through $X$, then choose $Y$ uniformly on
the selected part of $\ell$. The key symmetry is
\[
 X\longrightarrow\ell\longrightarrow Y,\qquad
 \mathcal L(X,Y\mid\ell)=\mathcal L(X\mid\ell)\otimes\mathcal L(X\mid\ell).
\]
Thus $Y$ is uniform on $E$ and the walk is reversible even when
successive directions are dependent.

If $n$ successive directions are uniformly transverse, their step
lengths parametrize the displacement. The resulting volume bound
and the density estimates force the probability of such paths to
tend to zero (Lemma~\ref{lem:nstep}). To bound a common span, group
indices into \emph{rows} whose limiting direction laws span
\emph{blocks}. Joining paths across shared lines gives
$\dim(\sum B)\le n-1$ for the blocks $B$ of a path configuration
(Lemma~\ref{lem:completion}).

Finer scales can reveal new dimensions. Fit a transverse coordinate
by a linear functional on the span and magnify the residuals.
Either the dimension increases or the rows determine compatible
restrictions of another functional. Iteration gives a finite tree.
Given the preceding choices, a majority in each row identifies
its restriction, and a shared line identifies a restriction at both
endpoints.

Entropy accounts for unequal frequencies. For a label attached to $m_*$
indices of total projection measure $M_*$, let $E_\theta$ denote
the points of $E$ with at least $\theta k$ hits carrying this label.
By \eqref{mi:cmp},
\[
 \frac{m_*}{m}=\frac{M_*}{M}=\tau\le\theta^{1/b_0}
 \quad\Longrightarrow\quad
 \frac{|E_\theta|}{|E|}\le 2\theta^{-2-z}\tau^{z+1}.
\]
Taking logarithms explains the coefficient
$z+1$ in \eqref{local}. Applying the chain rule from both ends
and accounting for shared connections forces the dimension above
$n-1$ at the required exponents.

\subsection{A comparison principle and the stationary walk}
Near-maximality limits how many points can retain $\theta k$
incidences after restricting the lines.

Since $\lambda\le1$, it suffices to test failure at $2<z\le n-2$,
where $z/(z+1)\le b_0$. Round $k$ up, strengthening the bound.
If \eqref{target} fails, take examples with
$\mathcal C=|E|k^2\lambda^z/(KMh^{1/d})\to\infty$. Fix $K,r,h,\delta$
and the cube in each example. Allow sublists, measurable subsets of
the $U_i$, admissible integer thresholds and measurable subsets of
the resulting event. The supremum of $\mathcal C$ is finite since
$k|E|\le\sqrt n M$ and the list length is bounded. Retain the notation
for data attaining at least half this supremum.

If $X\subset E$ has at least $\theta k$ incidences per point with a
sublist of length $m_*$ and subsets of total projection measure $M_*$,
then
\begin{equation}\label{mi:cmp}
 \frac{|X|}{|E|}\le2\theta^{-2-z}
 \left(\frac{m_*}{m}\right)^z\frac{M_*}{M}
 \quad (0<\theta\le1,\ m_*/m\le\theta^{1/b_0}).
\end{equation}
Indeed, $X\ne\varnothing$ implies
$4n m_*^{b_0}K^{1-b_0}\le\theta k\le m_*$ and
$\theta k/m_*\ge\lambda$. Thus $\lceil\theta k\rceil$ is admissible
and the condition on $h$ persists. Comparing ratios gives
\eqref{mi:cmp}, with separate factors for index count and projection
measure.

At each $x\in E$ join $x$ to $\ell=(i,\pi_i x)$ for the first $k$
incident indices $i$. Write $L_i(u)$ for the selected length of
$(i,u)$. A uniform point and a uniform choice among its incidences give
a law $\pi$ with marginals $d\mu=\one_E\,dx/|E|$ and
$d\nu(i,u)=L_i(u)\,du/(k|E|)$. Denote the two conditional laws by
$\mathsf K(x,d\ell)$ and $\mathsf L(\ell,dy)$, the latter uniform
on the selected portion. One step $x\to\ell\to y$ has law
\[
 \mu(dx)\mathsf K(x,d\ell)\mathsf L(\ell,dy)
 =\nu(d\ell)\mathsf L(\ell,dx)\mathsf L(\ell,dy).
\]
Symmetry in $x,y$ gives reversibility and stationarity. Both
$(x,\ell)$ and $(y,\ell)$ have law $\pi$ because $\nu$ weights
lines by $L_i(u)$.

We disregard null sets. In this section $\nu$ denotes the line
marginal and $H$ a Euclidean subspace. Section~\ref{sec:commoninterval}
resumes the notation of Section~\ref{sec:line}.

\subsection{Transverse tuples and coarse density}
Tuple counting and smoothing force $K=o(k)$ and $h=o(\lambda^{zd})$,
respectively.

Indeed, if $K\gtrsim k$ along a subsequence, the threshold gives
$K\asymp k\asymp m$. At each point choose an ordered $n$-tuple
of selected directions at successive distances $>r$ from the
preceding span. A unit normal excludes at most $K\le k/(4n)$
indices per choice, leaving $\ge(k/2)^n$ tuples. For
$B=(v_{i_1},\ldots,v_{i_n})$, Gram--Schmidt gives $|\det B|\ge r^d$,
hence $\sigma_{\min}(B)\gtrsim_n r^d$ since $\|B\|\le\sqrt n$.
The cylinder intersection $Z$ in the unit cube satisfies
\begin{equation}\label{geom:tuple}
 |Z|\lesssim_n h^{1/d}\sum_{j=1}^n|U_{i_j}|.
\end{equation}

Apply Lemma~\ref{lem:density}\textup{(ii)} to $n$ singleton groups
with threshold one, band bound $n$ and $A=B^{-1}/\|B^{-1}\|$.
This gives the coordinate axes as in Loomis--Whitney \cite{LW},
with $\sigma_{\min}(A)\gtrsim_n r^d$. Since $\delta\le r^{D_n}$,
a sufficiently small $c'_n\delta$ meets the scale condition, with
density $O_n(h)$ by inclusion. Choose $c_n$ accordingly. Each index
occurs at most $nm^{n-1}$ times, so
$|E|\lesssim_n h^{1/d}m^{n-1}M/k^n$ contradicts $\mathcal C\to\infty$.
Thus $K/k\to0$, and averaging the band count gives $mr\lesssim_n K$,
hence $r\to0$.

Use $T_i$ and $P_i$ in \eqref{eq:slicebound} at smoothing scale
$r^2$. Thus for $G\in L^2$ of fixed bounded support
\begin{equation}\label{geom:bessel}
 \sum_i\|(1-P_i)T_iG\|_2^2\lesssim K\|G\|_2^2 .
\end{equation}
The kernels of $P_i$ are dominated by
$W(u)=C_n r^{-2d}(1+|u|/r^2)^{-10n}$, with $W*\one_{U_i}\lesssim_n h$
by covering balls of radii $2^j r^2$, $j\ge0$, by $\delta$-balls and
summing. Translating the cube to a fixed location, \eqref{geom:bessel}
and Cauchy--Schwarz give
\[
 k|E|\le\sum_i\int_{U_i}T_i\one_E
 \lesssim_n mh|E|+(KM|E|)^{1/2}.
\]
Absorb the first term since $mh\le c_nk$. Then
$\mathcal C\lesssim_n\lambda^z h^{-1/d}$ forces $h=o(\lambda^{zd})$,
hence $h=o(\lambda^2)$.

For local density, project a $d$-step path onto the last incident
plane. The $d$ transverse steps parametrize this plane, so the final
incidence gains $O_n(h)$.

\begin{lemma}\label{lem:geomrough}
Every cube $B$ of side $s_0\ge\delta r^{-n-2}$ satisfies
\begin{equation}\label{geom:rough}
 \rho_B=|E\cap B|/|B|\lesssim_n h^P\lambda^{-1-P}.
\end{equation}
\end{lemma}
\begin{proof}
For $\rho_B>0$ restrict to $E\cap B$. Alternately delete points
of degree $<k/4$ and lines of length $<\ell_0=c\lambda\rho_Bs_0/h$.
The respective costs are $\le k|E\cap B|/4$ and
$\le\ell_0\sum_i|U_i\cap\pi_iB|\le C_n\ell_0mh s_0^d\le k|E\cap B|/4$
for small $c$. Continuity from above gives both lower bounds on the
positive mass intersection after countably many rounds.

From a surviving point take $d$ steps and choose a final incident line,
choosing each direction at distance $>r$ from the preceding span. At least
$k/4-K\gtrsim_n k$ choices remain each time. Counting indices and
integrating signed step lengths gives mass $\gtrsim_n k^n\ell_0^d$.
For fixed indices project the endpoint onto $v_{i_n}^\perp$.
The resulting affine map of $[-\sqrt n\,s_0,\sqrt n\,s_0]^d$ has
linear part $\mathcal D_n=\pi_{i_n}B'|_{e_n^\perp}$, where
$B'=(v_{i_1},\ldots,v_{i_n})$. For $y\perp e_n$,
$|\mathcal D_n y|=\inf_\tau |B'(y+\tau e_n)|\gtrsim_n r^d|y|$.
Thus the image has inradius $\gtrsim_n s_0r^d\gtrsim_n\delta$ and
admits a covering by $\delta$-balls of comparable total volume,
using a maximal separated set whose half-balls lie in a fixed
dilate. The final incidence occupies at most an $O_n(h)$ fraction
of the box by the constant Jacobian. Hence $k^n\ell_0^d\lesssim_n m^nhs_0^d$,
which gives \eqref{geom:rough}.
\end{proof}

\subsection{The determinant of a stationary path}
Magnifying a thin coordinate may restore transversality.
We thus need determinant decay after a change of coordinates $A$
fixed before sampling each walk. The separation $\delta\le r^{D_n}$
keeps \eqref{geom:rough} available after this change.

\begin{lemma}\label{lem:nstep}
For invertible matrices $A$ varying along the sequence, with
$\|A\|=1$ and $\sigma_{\min}(A)\ge r^{D_n/3}$, put $w_i=Av_i/|Av_i|$.
The indices of a stationary path of $n$ steps satisfy, for fixed $\kappa>0$,
\begin{equation}\label{vanish}
 \PP\{|\det(w_{i_1},\ldots,w_{i_n})|\ge\kappa\}\to0 .
\end{equation}
\end{lemma}
\begin{proof}
Use the same weight $B_i$ for the box intersections
\eqref{geom:charge} and step lengths \eqref{geom:length}. Splitting
at the smallest box then allows averaging over complementary spans
in \eqref{geom:prod}.

Let $C_0\to\infty$ more slowly than every positive power of both
$\mathcal C$ and $\lambda^2/h$, and set $a=C_0(h/\lambda^2)^P=o(1)$,
$B_0=C_0 K/k$. In $Ax$ coordinates take maximal dyadic cubes of
$AE$-density $>a$, of sides $R_Q$, writing $Q$ for their inverse
images. Then $R_Q<r^4\sigma_{\min}(A)$ and
$\operatorname{diam}Q\le\sqrt n\,r^4$. Indeed, otherwise $Q$ would
have inradius at least $r^{4+D_n/3}/2$ and admit a covering by grid cubes
of side $\delta r^{-n-2}$ with total volume $O_n(|Q|)$.
By \eqref{geom:rough} its density would be
$O_n(h^P\lambda^{-1-P})=o(a)$. By differentiation and maximality
the $Q$ disjointly cover $E$ up to null sets, with
$a|Q|<|E\cap Q|\le2^na|Q|$ and $S=\sum_Q|Q|\asymp_n|E|/a$.

Take concentric dilations with $C_3\gg C_2\gg C_1\gg1$ depending on
$n,\kappa$. Set $G=\sum_Q\one_{C_3Q}$ and $B_i=B_0+W*T_iG$.
The support of $G$ stays bounded and $\|G\|_2^2\lesssim S$ since
\[
 \int G|f|\lesssim\sum_Q\int_Q\mathcal M_Af
 \le S^{1/2}\|\mathcal M_Af\|_2\lesssim S^{1/2}\|f\|_2 ,
\]
where the maximal operator over $A^{-1}$-images of cubes has uniform
norm by change of variables. Also $B_i(u')\asymp B_i(u)$ when
$|u'-u|\lesssim_{n,\kappa} r^4$, by the formula for $W$.

To control lines meeting many larger boxes, test only $R_{Q'}\ge R_Q$.
A translation across $Q$ is then small relative to every tested box.

Delete $(Q,i)$ if a line $(i,u)$ meeting $Q$ satisfies
$T_i(\sum_{R_{Q'}\ge R_Q}\one_{C_2Q'})(u)>C_4 B_i(u)$ for a large
fixed $C_4$. Translate this line to any parallel line meeting $Q$
by a difference of points in $Q$. The displacement is at most
$\sqrt nR_Q$ in transformed coordinates and $O_n(r^4)$ originally,
so all segments move inside the respective $C_3Q'$ with multiplicity.
As $|P_iT_iG|\le W*T_iG$, this gives
$\pi_i Q\subset Z_i=\{T_iG>2(B_0+|P_iT_iG|)\}$.
For fixed $i$ the disjoint deleted boxes have total volume at most
$\int_{Z_i}T_iG$, where $T_iG\lesssim B_0^{-1}|(1-P_i)T_iG|^2$.
By \eqref{geom:bessel} the deleted edge mass is at most
\[
 2^na\sum_i\int_{Z_i}T_iG
 \lesssim aB_0^{-1}KS\lesssim C_0^{-1}k|E|=o(k|E|).
\]
The retained boxes $\mathcal Q_i$ satisfy for every line
\begin{equation}\label{geom:charge}
 \int_\R\sum_{Q\in\mathcal Q_i}\one_{C_1Q}(u+tv_i)
                 \frac{dt}{B_i(u)}\lesssim_{n,\kappa}1 .
\end{equation}
For any finite subcollection with $C_1$ dilates meeting the line,
translate the line through a smallest box's center. The shift is
$O_n(C_1R_Q)$ in transformed coordinates and $O_n(C_1r^4)$ originally.
All segments enter the $C_2$ dilates, giving the bound by retention
and comparability of $B_i$. Pass to the limit.

With $C_5=C_0^{1/(2P)}$ a stationary line satisfies, except with probability $o(1)$,
\begin{equation}\label{geom:length}
 L_i(u)\ge C_5\lambda^{-1}a^{1/n}B_i(u).
\end{equation}
Indeed, $\sum_i\int_{U_i}B_i\lesssim B_0M+mhS$ by the bound on
$W*\one_{U_i}$. Thus failure has probability at most
\[
 \frac{C_5a^{1/n}}{\lambda k|E|}\sum_i\int_{U_i}B_i
 \lesssim C_5\left(
 \frac{C_0^{1+1/n}}{\mathcal C}\lambda^{z-1-2/d}+C_0^{-1/P}
 \right)=o(1),
\]
since $z>1+2/d$. By stationarity impose \eqref{geom:length} and
retention at both ends of every step at a total cost $o(1)$.

Split by the first position $b$ of minimal side $R_Q$, $x_b\in Q$.
For fixed $b$ condition only on $x_b$. By reversibility the two
sides are independent original walks from $x_b$. Impose
$R_{Q_\nu}\ge R_Q$ inside the integral and drop the tie rule.
Describe either side inward by a word $I=(i_1,\ldots,i_j)$.
Set $y_j=y$, $y_{\nu-1}=y_\nu-t_\nu v_{i_\nu}$ and integrate
\[
 d\beta_I=\prod_{\nu=1}^j\frac{dt_\nu}{B_{i_\nu}(\pi_{i_\nu}y_\nu)}
\]
over $y_0\in E$ and $y_\nu\in Q_\nu\in\mathcal Q_{i_\nu}$,
$R_{Q_\nu}\ge R_Q$, $Q_j=Q$, dropping other incidence conditions.
Call the integral $H_{Q,I}(y)$. For $F_{Q,I}$ omit the size condition,
keep $y_0\in E$, and replace intermediate arrival indicators by
$\sum_{Q'\in\mathcal Q_{i_\nu}}\one_{C_1Q'}(y_\nu)$ and the last by
$\one_{C_1Q}(y)$ for $Q\in\mathcal Q_{i_j}$ (zero otherwise).
For the empty word set both to $\one_{E\cap Q}$. Then
\begin{equation}\label{geom:F}
 \sum_Q\int F_{Q,I}(y)\,dy\lesssim_{n,\kappa}|E|
 \qquad(0\le j\le n).
\end{equation}
For $j>0$ change $(y,t)$ to $(y_0,t)$ with unit Jacobian, sum over
the last box and integrate $t_j,\ldots,t_1$ successively by
\eqref{geom:charge}, using constancy of each denominator along its
line. For $j=0$ use disjointness.

Suppose words $I,J$ of lengths $b,n-b$ together have absolute
determinant at least $\kappa$, and write $V_I,V_J$ for their
$w$-spans. For $y\in Q$, $u\in V_I$, $|u|\le R_Q$ one has
$H_{Q,I}(y)\lesssim_{n,\kappa} F_{Q,I}(y+A^{-1}u)$.
Indeed write $u=\sum c_\nu w_{i_\nu}$ with
$|c_\nu|\lesssim_{n,\kappa}R_Q$ by the determinant bound.
Shifting $t_\nu$ by $c_\nu/|Av_{i_\nu}|$ fixes $y_0$ and moves each
arrival by $O_{n,\kappa}(R_Q)$ within its $C_1$ dilate in transformed
coordinates. The original shift is $O_{n,\kappa}(r^4)$ since
$R_Q<r^4\sigma_{\min}(A)$, preserving comparability of weights.
Average both words over $R_Q$-balls in their spans (unit mass in
dimension zero) to get
\begin{equation}\label{geom:prod}
 \int_Q H_{Q,I}H_{Q,J}
 \lesssim_{n,\kappa}|Q|^{-1}\left(\int F_{Q,I}\right)\left(\int F_{Q,J}\right).
\end{equation}
For $p=Ay$ the map $(p,u,v)\mapsto(p+u,p+v)$ has absolute Jacobian
equal to the volume of the combined orthonormal bases of the two
spans, at least $\kappa$ as each word has volume at most one.
The averages and the return to original coordinates give the factor
$|\det A|R_Q^{-n}=|Q|^{-1}$.

Put $f_{Q,j}=m^{-j}\sum_{|I|=j}\int F_{Q,I}$. Discard boxes with
$f_{Q,j}>Da|Q|$ for $j=b$ or $n-b$, $D>1$. The probability that $x_b$
is discarded is $O_{n,\kappa}(D^{-1})$ by \eqref{geom:F} and the
upper density bound. Summing \eqref{geom:prod} over eligible words
and remaining boxes and dividing by $m^n$ gives at most
$C\sum_Q|Q|^{-1}f_{Q,b}f_{Q,n-b}\lesssim D^2a^2S\lesssim D^2a|E|$.
The density per index and unit length is
$1/(kL_i(u))\le1/(mC_5a^{1/n}B_i(u))$ by \eqref{geom:length}, and
$x_b$ has original density $\one_E/|E|$. Thus the probability in
\eqref{vanish} for this $b$ is at most $o(1)+C/D+CD^2C_5^{-n}$.
Sum over $b$, take the sequence limit and then $D\to\infty$.
\end{proof}

\subsection{Independent directions on restricted paths}
We seek \emph{linear} independence along one path despite statistical
dependence. We first compare path probabilities before and after
restricting incidences.

Events $\mathcal D$ have \emph{positive proportion} if $\liminf\PP(\mathcal D)>0$. Take subsequences for
joint weak limits on compact metric spaces as needed. Approximation
in measure by continuity sets (finite unions of balls with null
boundary) and diagonal selection realize restrictions of limiting
laws with $o(1)$ error.

For a measurable edge set (\emph{subgraph}) $\Gamma$ of positive
proportion $c=\pi(\Gamma)$, alternate the conditional laws of
$\pi_\Gamma=\pi(\cdot\mid\Gamma)$ for its stationary walk. Write $\PP_\Gamma$ for this walk and $p(v)$ for the original retention probability at a point or line $v$.
The new marginal density relative to the old is $p(v)/c$, so
$\PP_\Gamma\{p(v)<\eta\}\le\eta/c$ at each position. For any
event $\mathcal D$ of $h_1$ half-steps, renormalizing at each vertex gives
\[
 \PP_\Gamma(\mathcal D)\le\frac{(h_1+1)\eta}{c}
 +\frac{\PP(\mathcal D,\ \text{all edges in }\Gamma)}{c\eta^{h_1}} .
\]
For fixed $h_1$, positive proportion therefore transfers to the
original walk with all edges in $\Gamma$.

Assign each index a unit $u_i$ in a fixed Euclidean space $V$ of
dimension $t\ge1$, varying the assignment along the sequence.
A limiting law of $u_i$ under $\pi_\Gamma$ is \emph{nondegenerate}
if every proper linear subspace is null. Domination preserves this
under further restrictions of positive proportion.

A path span may depend on the whole path. We first exclude a proper
span containing $u_i$ identifiable from either endpoint of an edge.

\begin{lemma}\label{lem:geomlabels}
For a nondegenerate limit in $V$ and $0\le j<t$, no measurable
$j$-plane labels $H_x,H_\ell$, depending separately on the point
and line, can satisfy in $\pi_\Gamma$-probability
\[
 \|\operatorname{pr}_{H_x}-\operatorname{pr}_{H_\ell}\|
 +\dist(u_i,H_\ell)\to0 ,
\]
where $\operatorname{pr}$ denotes orthogonal projection.
\end{lemma}
\begin{proof}
Suppose such labels exist. Discard indices of marginal probability
$<\eta/m$ under $\pi_\Gamma$, losing mass $\le\eta<1/4$.
For the retained indices $J$, put
\[
 \eta_*(\tau)=\sup_{\dim H=j}
 \frac{\#\{i\in J:\dist(u_i,H)\le2\tau\}}m
 \le \eta^{-1}\sup_{\dim H=j}\pi_\Gamma\{\dist(u_i,H)\le2\tau\}.
\]
Then $\lim_{\tau\downarrow0}\limsup\eta_*(\tau)=0$ by nondegeneracy
and compactness of the Grassmannian (pass to a limiting plane and
shrink its closed neighborhoods).

Partition the Grassmannian into finitely many continuity sets of
diameter $\le\tau$ for the limiting labels. Require each pair of labels in
the same cell and $\dist(u_i,H_\ell)\le\tau$, losing $o(1)$ for fixed
$\tau$. In a cell $Q$ at most $m\eta_*(\tau)$ indices remain.
Let $M_Q$ be the projection measure of its lines and $E_Q$ the
points retaining $\ge\theta k$ such edges. Since the retained edges have
positive proportion, averaging gives $\sum_Q\mu(E_Q)\gtrsim1$
for some fixed $\theta>0$. For small $\tau$ we eventually have $\eta_*(\tau)\le\theta^{1/b_0}$, so \eqref{mi:cmp}
and disjointness of the line labels give
\[
  1\lesssim\sum_Q\mu(E_Q)
  \le 2\theta^{-2-z}\eta_*(\tau)^z\sum_Q M_Q/M
  \le 2\theta^{-2-z}\eta_*(\tau)^z .
\]
Taking the sequence limit superior and then $\tau\downarrow0$
gives a contradiction.
\end{proof}

For the basis argument we also use the original walk killed at its
first discarded edge. Keeping its transition weights unchanged makes
the second moment matrices monotone under restriction.

\begin{lemma}\label{lem:basis}
For a nondegenerate limiting law in $V$, a positive proportion of
stationary paths of $t$ steps in the subgraph satisfy
$|\det_V(u_{i_1},\ldots,u_{i_t})|\ge c_*$ for some fixed $c_*>0$.
\end{lemma}
\begin{proof}
Otherwise, along a subsequence the determinant tends to zero in
probability, also under further restrictions of positive proportion
by path comparison. Write $e$ for the edge indicator and $\mathcal S_j$
for survival through $j$ steps of the original walk. Set
\[
 Z_j=u_{i_1}\wedge\cdots\wedge u_{i_j},\qquad
 C_j(x)=\EE[Z_j Z_j^{\mathsf T}\one_{\mathcal S_j}\mid X_0=x].
\]
For $D_j(\ell)$ start with an extra half-step from $\ell$ to a point,
omitting $\ell$ from the wedge. With $B_iw=u_i\wedge w$ and $C_0=1$,
\[
 D_j(\ell)=\EE_\pi[e(x,\ell)C_j(x)\mid\ell],\qquad
 C_{j+1}(x)=\EE_\pi[e(x,\ell)B_iD_j(\ell)B_i^{\mathsf T}\mid x].
\]
These positive semidefinite contractions decrease under restriction.
A few branches may dominate the trace, so we stabilize ranks.
Take joint limits $C_j^\infty,D_{j-1}^\infty$
on a stationary restricted edge. Over all subsequences and restrictions
of positive proportion minimize the integer
\[
 \sum_{j=1}^t\bigl(\operatorname*{ess\,sup}\operatorname{rank} C_j^\infty
       +\operatorname*{ess\,sup}\operatorname{rank}D_{j-1}^\infty\bigr).
\]
Each limiting rank is constant almost surely. Otherwise, for some
$F$ and $a=\operatorname*{ess\,sup}\operatorname{rank}F^\infty$,
the $a$th largest eigenvalue of $F^\infty$ vanishes with positive
probability. Retain
$\{\lambda_a(F)\le\tau\}$ for $\tau\downarrow0$ sufficiently slowly.
This keeps positive mass and gives
$\lambda_a(F')\le\lambda_a(F)\le\tau$ for the recomputed matrix.
In a joint limit its rank drops below $a$, while domination preserves
all other upper bounds.

For a parent matrix $F$ in either recursion, let $G=C_j$ or
$B_iD_jB_i^{\mathsf T}$ be the retained edge contribution. For
a parent-measurable unit $a$ and fixed $\gamma>0$, the event
\[
 a^{\mathsf T}Fa\ge\gamma,\qquad a^{\mathsf T}Ga\le\tau
\]
has probability $o(1)$ as $\tau\to0$. Otherwise restricting to
these edges gives $0\le F'\le F$ and $a^{\mathsf T}F'a\le\tau$.
In a joint limit, suppressing superscripts,
\[
 a\notin\ker F,\qquad \ker F'\supseteq\ker F\oplus\R a
 \quad\Longrightarrow\quad \operatorname{rank}F'<\operatorname{rank}F,
\]
contrary to minimality. For $a$ depending on the history up to the
parent, a finite $\tau$-net changes the thresholds to
$\gamma-2\tau,3\tau$. Given the parent, the next edge is independent
of this history. A net vector maximizing conditional success therefore
does at least as well as the history average. Apply the preceding
argument with $\gamma/2$.

If $C_j^\infty$ has positive rank, a measurable unit top eigenvector
$a_0$ of $C_j$ satisfies $a_0^{\mathsf T}C_ja_0\gtrsim1$ outside a
set of arbitrarily small probability. On the restricted walk keep
the covector from line to point. From point to line set
$b_s=B_{i_s}^{\mathsf T}a_{s-1}$ and $a_s=b_s/|b_s|$ (arbitrary unit
vector at zero). Applying the preceding estimate at each half-step
gives, outside another arbitrarily small set, for $D=D_{j-s}(\ell_s)$,
\[
 0<\gamma_s\le b_s^{\mathsf T}Db_s\le |b_s|^2\le1,
 \qquad a_s^{\mathsf T}Da_s\ge\gamma_s .
\]
Iterating to $C_0=1$ gives
$|\langle a_0,Z_j\rangle|=\prod_{s=1}^j|b_s|\ge\prod_s\sqrt{\gamma_s}$.
Thus $Z_j\ne0$ almost surely in every limit.

If $C_j^\infty=0$, compare the restricted and killed walks from the
same restricted point marginal. On $\{\min_v p(v)\ge\eta\}$ along
the path the transition density ratio is at most $\eta^{-2j}$. Hence
\[
 \EE_\Gamma|Z_j|^2\le
 \eta^{-2j}\EE_\Gamma\operatorname{tr}C_j(X_0)+(2j+1)\eta/c .
\]
Since $0\le\operatorname{tr}C_j\le1$, first taking the sequence
limit superior and then $\eta\downarrow0$ gives $Z_j\to0$ in probability.

Let $j$ be maximal with positive limiting rank of $C_j$, so $j\ge1$
by $|Z_1|=1$. If $j<t$, set $V_s=\operatorname{span}
\{u_{i_s},\ldots,u_{i_{s+j-1}}\}$ in the joint limit of a stationary
restricted path of $2j+1$ steps. By stationarity, almost surely
\[
 \dim V_s=j,\qquad \dim(V_s+V_{s+1})<j+1
 \quad\Longrightarrow\quad V_s=V_{s+1}.
\]
The corresponding projections before passage to the limit thus
differ by $o(1)$ in $L^2$, by boundedness and continuity at independent
tuples. Assign any rank $j$ projection on dependent tuples.

Given the middle point $X_j$ of a $2j$-step path, the two window projections
$P_-,P_+$ are conditionally independent and identically distributed.
Hence
\[
 2\EE\|P_--\EE[P_-\mid X_j]\|_{\mathrm{HS}}^2
 =\EE\|P_--P_+\|_{\mathrm{HS}}^2=o(1).
\]
Label $X_j$ by a nearest rank $j$ projection to the conditional
mean (break eigenvalue ties by a fixed basis). Both windows
approximate it in $L^2$. Repeat at the middle line of a $(2j+1)$-step
path with the two windows omitting that line. Its label and the
preceding point label approach the same span containing the middle
direction. This contradicts Lemma~\ref{lem:geomlabels} by stationarity.
Thus $j=t$, contrary to the chosen subsequence.
\end{proof}

To enlarge a known span $C$ we need a basis only modulo $C$.

\begin{lemma}\label{lem:quotient}
Suppose the limiting law of $w_i$ in a subgraph is supported and
nondegenerate on $H_0$. For a fixed subspace $C$ with
$H_0\not\subset C$, let $W=(C+H_0)\cap C^\perp$, $s_W=\dim W$.
A positive proportion of original stationary paths of $s_W$ steps
stay in the subgraph with
$|\det_W(\operatorname{pr}_W w_{i_1},\ldots,
\operatorname{pr}_W w_{i_{s_W}})|\ge c_*>0$.
\end{lemma}
\begin{proof}
Since $\operatorname{pr}_W:H_0\to W$ is onto, every proper subspace
has null preimage under the limiting law. The normalized projections
therefore have nondegenerate limit (assign any unit vector at zero).
Apply Lemma~\ref{lem:basis}. By stationarity we can require all
projected lengths above a sufficiently small fixed cutoff with
arbitrarily small loss. Restore the lengths and use path comparison.
\end{proof}

\subsection{Subspaces along a path}\label{sec:blocks}
The local dimension can stay fixed while the path span grows.

Fix $A$. A \emph{row} is a measurable choice $\mathcal R(x)$ of
$\ge\rho k$ selected indices on $E_0\subset E$ of positive proportion,
with $\rho>0$ fixed. Sample $x$ by $\mu(\cdot\mid E_0)$ and $i$
uniformly in $\mathcal R(x)$. A subspace $B$ is its \emph{block}
if the limiting law $\omega$ of $w_i$ satisfies
\[
 \omega(B)=1,\qquad \omega(B')=0\quad(B'\subsetneq B\text{ a subspace}).
\]
Domination preserves this property upon retaining positive fractions
of the points and of each row. A \emph{local configuration} has $a$
rows on the same set with blocks in direct sum of dimension $l$.
To start with $l=1$, choose a coordinate of magnitude $\ge1/\sqrt n$
on a positive fraction of incidences. Keep points with a positive
fraction of such indices and multiply the other coordinates by
$r\to0$. The chosen axis is the block.

On a stationary path $X_1,\ell_1,X_2,\ldots,\ell_b,X_{b+1}$ require,
with positive proportion, prescribed local configurations at the
$X_j$ with $a$ rows and blocks $H_{j,i}$. Write
\[
 V_j=\bigoplus_{i=1}^a H_{j,i},\qquad \dim V_j=l,\qquad
 H=\sum_{j=1}^{b+1}V_j,\qquad t=\dim H .
\]
Each transition $e$ must use prescribed rows at both ends with
the same block $C_e$. Require a total order $\prec$ with
$C_e\not\subset C_{<e}=\sum_{f\prec e}C_f$. This defines a
\emph{path configuration}, $0\le b\le t$. The order $\prec$ records
span growth independently of traversal, so a transition inserted
midpath may count last.

\begin{lemma}\label{lem:completion}
One can insert transitions preserving $H,l$ until
\begin{equation}\label{coverall}
                     \sum_{e=1}^b C_e=H .
\end{equation}
In the coordinates of Lemma~\ref{lem:nstep} every path configuration
has $l\le t\le n-1$.
\end{lemma}
\begin{proof}
If a row $\mathcal R$ at $j$ has block $B\not\subset\sum_e C_e$,
duplicate $j$ with all its rows. Join the copies through $\mathcal R$,
placing this transition last in $\prec$.
For the original event $\mathcal A$ put
\[
 s_j(x)=\PP(\mathcal A\mid X_j=x),\qquad
 g(\ell)=\EE_\pi[\one_{\{i(\ell)\in\mathcal R(x)\}}s_j(x)\mid\ell],
\]
extending $\mathcal R$ by the empty set. Given a stationary line,
draw two conditionally independent endpoints and independent old
paths through them at $j$. The probability that both paths satisfy
$\mathcal A$ and use the prescribed row at the join is
\[
 \int g^2\,d\nu\ge\left(\int g\,d\nu\right)^2
 =\left(\int s_j(x)\frac{\#\mathcal R(x)}k\,d\mu(x)\right)^2
 \ge\rho^2\PP(\mathcal A)^2.
\]
By reversibility the first prefix, the joining line and the second
suffix have the stationary law before restriction. Each insertion
increases the span, proving \eqref{coverall}.

Suppose $t=n$. Decompose
\[
 W_e=(C_{<e}+C_e)\cap C_{<e}^\perp,\quad
 d_e=\dim W_e\ge1,\quad H=\bigoplus_e W_e,\quad\sum_e d_e=n .
\]
Working from right to left in traversal order, replace transition
$e$ by $d_e$ steps with projected determinant on $W_e$ bounded away
from zero.

Given the starting point $x$, the prefix and suffix (including
transition $e$) are independent. Their conditional probabilities
$u(x),v(x)$ satisfy, for some fixed $\eta>0$,
\[
 \int uv\,d\mu\ge2\eta
 \quad\Longrightarrow\quad \mu\{\min(u,v)\ge\eta\}\ge\eta .
\]
On this set write $\ell_i(x)=(i,\pi_i x)$ and let $s(\ell)$ be
the chance of an admissible endpoint and successful continuation
from $\ell$. For the outgoing row $\mathcal R(x)$,
\[
 v(x)=\frac1k\sum_{i\in\mathcal R(x)}s(\ell_i(x))\ge\eta
 \quad\Longrightarrow\quad
 \#\{i\in\mathcal R(x):s(\ell_i(x))\ge\eta/2\}\ge\eta k/2.
\]
These edges form a subgraph of positive proportion with block $C_e$.
Apply Lemma~\ref{lem:quotient} with $H_0=C_e$, $C=C_{<e}$.
Stop at the last line, where the determinant is already fixed,
and resample its endpoint by the original law. The suffix succeeds
with probability $\ge\eta/2$, and the prefix independently given
the start with probability $\ge\eta$. Since each determinant uses
only its own segment, the same factorization holds at the next step.

On the resulting event of positive proportion each new direction
approaches its block in probability by stationarity and domination.
Order columns by $\prec$ and rows by the $W_e$. The limiting matrix
is block upper triangular with diagonal determinants bounded away
from zero, contradicting \eqref{vanish} for exactly $n$ steps.
\end{proof}

\subsection{Simultaneous linear approximation}
Fit a single functional on $H$ so that each index has the same
residual wherever it occurs. At one position or on a path satisfying
\eqref{coverall}, condition on an event $\mathcal A$ of positive
proportion in the configuration. Sample uniformly within each row.
Since $\PP(X_j\in dx\mid\mathcal A)\le\mu(dx)/\PP(\mathcal A)$,
the block laws remain nondegenerate.

Choose $e\in H^\perp$, $|e|=1$, and put $p_i=\operatorname{pr}_H w_i$,
$u_i=e\cdot w_i$. For small fixed $\eps>0$ minimize $T$ over $b'\in H$
subject to
\begin{equation}\label{eq:fitrows}
 d_i=u_i-b'\cdot p_i,\qquad
 \PP\{|d_i|\le T\}\ge1-\eps\quad\text{in every row}.
\end{equation}
Choosing admissible index subsets leaves finitely many linear
programs, so a minimum exists. Taking $b'=0$ gives $T\to0$.
Also $b'\to0$. Otherwise, along $|b'|\gtrsim1$ take
$b'/|b'|\to a$. Some block is not contained in $a^\perp$, but
\eqref{eq:fitrows} and $u_i\to0$ in probability force its limiting
law to give $a^\perp$ mass $\ge1-\eps$. Moreover,
\begin{equation}\label{eq:fitlower}
                          T\ge r\sigma_{\min}(A).
\end{equation}
Indeed, set $\zeta=A^{\mathsf T}(e-b')$. Then
$|\zeta|\ge\sigma_{\min}(A)$ and
$|v_i\cdot\zeta|=|Av_i|\,|d_i|\le |d_i|$. A smaller $T$ would imply
\[
 1-\eps\le\PP(|d_i|\le T)
 \le\PP(|v_i\cdot\zeta|\le r|\zeta|)\le K/(\rho k)=o(1).
\]

To keep at least half of \emph{each} row at bounded height, use
the upper median (rank $\lfloor N/2\rfloor+1$ for $N$ entries),
\[
 S=\max\Big\{T,\ \max_{\mathcal R}
       \operatorname*{med}^{+}_{i\in\mathcal R}|d_i|\Big\}.
\]
On $\{S\le R\}$, for $R\ge T$ tending to zero, apply
\begin{equation}\label{eq:liftmap}
 y\longmapsto y-(e\cdot y)e+
      R^{-1}(e\cdot y-b'\cdot\operatorname{pr}_H y)e .
\end{equation}

This fixes $p_i$ and changes the height to $d_i/R$. A row that
fails to lie on one graph can increase $l$. Incompatible graphs
on different rows can increase $t$.

\begin{lemma}\label{lem:lifting}
On any positive proportion subevent of $\mathcal A\cap\{S\le R\}$,
after passage to a subsequence, either a local configuration of
dimension $l+1$ exists, or there is a path configuration of total
dimension $t+1$ with unchanged local dimensions, transitions and order,
or the following descriptions hold.

In every row $d_i/R$ is tight. Almost surely in the joint limit each
row of block $B$ has empirical measure of $(p_i,d_i/R)$ carried by
a single graph of $F_B\in B^*$ from a countable family. On each
such path the functionals are restrictions of a unique $F\in H^*$.
For finitely many retained graphs, disjoint index sets identify $F_B$
up to vanishing error at all occurrences of $B$, including actual
transitions.
\end{lemma}
\begin{proof}
Take joint weak limits of the random empirical row measures on
$\overline B_H(0,1)\times[-\infty,\infty]$. For a limiting row
measure $\omega$ with block $B$, the first marginal of
$\bar\omega=\EE\omega$ is nondegenerate on the unit sphere of $B$,
and $\omega\{|s|\le1\}\ge1/2$ almost surely, with $s$ the height.

To realize a Borel restriction $D$ in the limit, approximate by
$\bar\omega$-continuity sets $D'$ using
$\EE|\omega(D)-\omega(D')|\le\bar\omega(D\triangle D')$.
Diagonal selection gives joint convergence of finitely many masses
with the empirical measures, and convergence of the restricted means.
For closed sets take shrinking continuity neighborhoods.
Positive limiting fractions thus admit fixed positive cutoffs.

For a path event $\mathcal B$ write $s_j(x)=\PP(\mathcal B\mid X_j=x)$.
The restriction to $s_j\ge\tau$ gives
\[
 \PP(\mathcal B,\,s_j(X_j)<\tau)\le\tau,\qquad
 \one_{\{s_j\ge\tau\}}\,d\mu
 \le\frac{\PP(\mathcal B)}{\tau}\,d\PP_{X_j\mid\mathcal B}.
\]
Domination persists for row fractions bounded below.

Identify the finite heights with $p+se\in B\oplus\R e$. Any proper
subspace of positive $\bar\omega$-mass projects onto $B$, hence
is a graph $G_F=\{p+F(p)e:p\in B\}$. For $F\ne F'$,
\[
 \operatorname{pr}_B(G_F\cap G_{F'})=\ker(F-F')\subsetneq B,
 \qquad \bar\omega(G_F\cap G_{F'})=0 .
\]
Thus only countably many graphs have positive mass. The remaining
finite part, if nonzero, is nondegenerate in $B\oplus\R e$.

In three cases we can increase $l$ by one. After \eqref{eq:liftmap},
use coordinates $(p,s,y)$ along $B$, $\R e$ and the other local
blocks, leaving a fixed complement unchanged. The limiting mass
selects a map. Apply it to all directions before taking limits and
normalize the images. Choose $L\to\infty$ so slowly that multiplying
the vanishing errors by $L^2$ preserves convergence in probability.
\[
 \begin{array}{c|c|c}
 \text{Positive limiting mass} & \text{Image of }(p,s,y)
   & \text{Blocks replacing }B\\ \hline
 \text{at infinity} & (p,s/L,y) & B,\ \R e\\
 \text{finite, off the graphs} & (p,s,Ly) & B\oplus\R e\\
 \text{on two graphs }G_{F_1},G_{F_2}
      & (p,L(s-F_1(p)),L^2y)& B,\ \R e
 \end{array}
\]
In each case keep $|s|\le1$ in the other rows to recover their
blocks. In the first, retain both $|s|\le1$ and $|s|\ge M_1$ in the
selected row, with $M_1\to\infty$ slowly and $L=o(M_1)$. The latter
portion gives $\R e$. In the second, domination by the remaining
finite measure before normalization gives nondegeneracy on $B\oplus\R e$.

In the third, a single row must charge both graphs simultaneously
with positive probability. By countability fix a pair and positive
lower bounds on both fractions. In shrinking neighborhoods of
$G_{F_1}$ and $G_{F_2}$ the respective limits lie in $B$ and $\R e$,
since $\ker(F_2-F_1)$ has zero projected mass.

Otherwise almost surely each row lies on one graph. Realize a
positive-mass graph tuple by events $\mathcal B$ with probabilities
tending to its mass. In a row at $X_j=x$ let $f(x)$ be the fraction
outside a slowly shrinking neighborhood of the prescribed graph.
Since the row converges to its graph,
\[
 \int s_j f\,d\mu=\PP(\mathcal B)\EE[f(X_j)\mid\mathcal B]=o(1).
\]
For each adjacent transition separately the original conditional
probability of using an exceptional row index is $\le f(x)$.
Thus, writing $s=s_j$,
\[
 \PP(\mathcal B\ \text{and an exceptional transition})
 \le\int\min(s,f)\,d\mu\le\left(\int sf\,d\mu\right)^{1/2}=o(1).
\]
A finite union bound handles all transitions. The two graphs on
$C_e$ must agree, since otherwise the conditional transition law
would concentrate on $\ker(F-F')\subsetneq C_e$, contrary to its
domination by a fixed multiple of the row law.

The lifted span $W$ projects onto $H$. Hence
\[
 \dim W=t+\dim(W\cap\R e)=
 \begin{cases}
 t,& W\text{ is the graph of a unique }F\in H^*,\\
 t+1,& e\in W .
 \end{cases}
\]
In the latter case projection preserves local directness and
strict span growth in the prescribed order. Require $s_j\ge\tau$
at every position for small fixed $\tau$, and exceptional fractions
below a slowly vanishing threshold. Keep the correct indices
(at least half of each row) and impose the graph tests on transitions.
The preceding bounds leave positive path probability. Domination
and \eqref{eq:liftmap} give the required nondegenerate lifted blocks.

For finitely many graphs on $B$, overlaps of slowly shrinking
neighborhoods have vanishing mass under the sum of the row laws.
Assign overlaps to one graph and apply the same transition bound.
\end{proof}

\begin{remark}\label{rem:coordinatebudget}
Let $A'$ be the new matrix normalized to norm one. If
$\|A\|=1$ and $\|A^{-1}\|\le r^{-u}$, then $R\ge r^{1+u}$ by
\eqref{eq:fitlower}. The map \eqref{eq:liftmap} has norm $O(1/R)$
and inverse norm $O(1)$. Choose the slow dilations so that together
with the fixed basis changes their condition number is $\le r^{-1}$.
Thus $\|(A')^{-1}\|\lesssim r^{-u-1}/R\le r^{-2u-2}$.

Keep new coordinates only upon a dimension increase. Restart at one
point if $l$ increases. For fixed $l$, each permanent change increases
$t$ and we apply Lemma~\ref{lem:completion} again. Including one
temporary change, the bound required in Lemma~\ref{lem:nstep} follows
from
\[
 u_0=1,\qquad u_{j+1}=2u_j+4,\qquad
 u_j=5\cdot2^j-4<D_n/3\quad (j\le(n+1)^2).
\]
\end{remark}

\subsection{Residual scales and a finite tree}
To iterate Lemma~\ref{lem:lifting} we discretize the path-dependent
scale $S$. Restart at any dimension increase. Otherwise a \emph{round}
begins with \eqref{eq:fitrows} on a positive proportion event
$\mathcal A$, with $N_0=a(b+1)$ rows and $0<\eps<1/(8N_0)$.
Condition on $\mathcal A$. If $S>T$, at least half of one row
has $|d_i|>T$, so
\begin{equation}\label{eq:medianbound}
                         \PP(S>T)\le 2N_0\eps .
\end{equation}
Similarly $S\to0$ in probability. To improve the loss in
\eqref{eq:medianbound} per round from
$O(\eps)$ to $O(\eps^2)$ we combine \eqref{mi:cmp} with the fact
that $d_i$ depends only on $i$.

\begin{lemma}\label{lem:quantiles}
On a subsequence finitely many ordered intervals $[L_j,R_j]$ of
positive proportion cover all but at most $\eps^2/4$ of the law of
$S$, with $L_1=T$, $R_j\to0$, $R_j/L_j=O(1)$ and
$L_{j+1}/R_j\to\infty$.
\end{lemma}
\begin{proof}
Pass to a subsequence on which all ratios among $T$ and the lower
quantiles $Q(q)$, $q\in\mathbb Q\cap(0,1)$, converge in $[0,\infty]$.
The classes $A\sim B$ defined by $0<\lim A/B<\infty$ are order-convex
in $q$. We claim that the interiors of their hulls cover $(0,1)$
up to a null set.

Otherwise divide the uncovered measure $\beta>0$ into $2N$ equal
parts for large fixed $N$. Within the even parts choose rational-ended
intervals of length $\ge\beta/(3N)$, leaving positive uncovered measure
before and between them. Their closed quantile intervals satisfy
\[
 \PP(A_j\le S\le B_j)\ge\frac{\beta}{3N},\qquad
 \frac{A_1}{T}\to\infty,\qquad \frac{A_{j+1}}{B_j}\to\infty .
\]
Closed endpoints account for atoms. Comparability across any gap
would put its interior in one class hull.

Fix a maximizing row $\mathcal R$ on a subset of
$\{A_j\le S\le B_j\}$ of conditional probability $\ge\beta/(3NN_0)$,
passing to a subsequence. By tightness in Lemma~\ref{lem:lifting}
at $R=B_j$ and Markov's inequality, for some fixed $C_j$ at most
a sixth of this row exceeds $C_jB_j$ on at least half these paths.
The median then gives
\[
 \mathcal J_j=\{i:A_j\le|d_i|\le C_jB_j\},\qquad
 \#(\mathcal R\cap\mathcal J_j)
 \ge(\tfrac12-\tfrac16)\#\mathcal R\ge\rho k/3 .
\]
By stationarity the set $E_j$ of points with $\ge\rho k/3$ hits in
$\mathcal J_j$ has $\mu(E_j)\ge c\beta/N$, where $c$ depends only
on $N_0$ and the lower bound for $\PP(\mathcal A)$.

The $\mathcal J_j$ are eventually disjoint by scale separation.
For $0<\eta<(\rho/3)^{1/b_0}$ put
$\mathcal I=\{j:\#\mathcal J_j\le\eta m\}$ and
$M_j=\sum_{i\in\mathcal J_j}|U_i|$. By \eqref{mi:cmp},
\[
 \frac{(N-\eta^{-1})c\beta}{N}
 \le\sum_{j\in\mathcal I}\mu(E_j)
 \lesssim_{\rho,z}\eta^z\sum_{j\in\mathcal I}\frac{M_j}{M}
 \le\eta^z .
\]
This is impossible for small $\eta$ and then large fixed $N$.

Cover measure $>1-\eps^2/4$ by finitely many closed rational-ended
intervals inside class interiors, merging within classes by convex
hull. Include the class of $T$, with nonempty interior by
\eqref{eq:medianbound}. Take closed quantile intervals starting
the first at $T$. The ratio limits give separation and
$S\to0$ in probability gives $R_j\to0$.
\end{proof}

A zero functional at $R_j$ can conceal a smaller residual.
We therefore test $R_j$ in decreasing order before refitting.
The tree distinguishes the original masses $v_w$ from the
renormalized probabilities $q_w$.

\begin{proposition}\label{prop:tree}
Let $P^0$ be the original stationary path law. Fix a root event of
limiting probability $v_0>0$ in the configuration. For any fixed
positive integer $J$, in the absence of dimension increases, a
subsequence admits a finite tree of $J$ rounds of decisions among
distinct linear functionals $F\in H^*$. Given earlier decisions,
disjoint index sets identify $F|_B$ for each row block $B$ and the
point at position $j$ identifies $F|_{V_j}$. Errors tend to zero
on each retained leaf for the original rows and actual transitions.

Let $v_w>0$ be the limiting $P^0$-probabilities of the disjoint leaf
events, $q_w$ their tree probabilities and $W$ a leaf with law $q$.
With natural logarithms,
\begin{equation}\label{eq:treebounds}
 \mathcal H=-\sum_w q_w\log q_w\ge\eps J/2,\qquad
 v_w\ge q_w e^{-D_0},\qquad D_0=1+|\log v_0|+2\eps^2J .
\end{equation}
\end{proposition}
\begin{proof}
Test the scales $R_j$ of Lemma~\ref{lem:quantiles} in decreasing
order. Apply Lemma~\ref{lem:lifting} jointly to levels $h\le j$
and branch by $F$. On $\{L_h\le S\le R_h\}$ we have
\[
 \begin{aligned}
 h<j&:\quad \frac{d_i}{R_j}=\frac{R_h}{R_j}\frac{d_i}{R_h}
       \longrightarrow0\quad\text{in row probability},\\
 h=j>1&:\quad \max_{\mathcal R}
  \frac{\#\{i\in\mathcal R:|d_i|\ge L_j\}}{\#\mathcal R}
        \ge\tfrac12,\qquad L_j\gtrsim R_j .
 \end{aligned}
\]
The first line follows by tightness and forces $F=0$.
The second excludes $F=0$ by the median. Only the zero branch
continues to the next scale. All branches stop at or before $R_1$.

Take joint limits with the level of $S$. At each decision retain
finitely many positive-mass tuples, including every continuing branch,
on disjoint events as in Lemma~\ref{lem:lifting}. Since there are
finitely many levels and countably many tuples, the limiting loss
per round, conditional on its start, can be made
$\le\eps^2/4+\eps^2/2<\eps^2$, including the discarded scales.

Given the history, decode $F|_B$ by strict row majority using the
disjoint index sets of Lemma~\ref{lem:lifting} (fix a default if there is no majority).
The direct sum then gives $F|_{V_j}$. On each retained leaf $w$ let
$\delta_s$ be the fraction of a given original row failing test $s$.
For the fixed tree,
\[
 \PP\Big(\sum_s\delta_s\ge\lambda\,\Big|\,w\Big)
 \le \lambda^{-1}\sum_s\EE[\delta_s\mid w]=o(1)\qquad(\lambda>0).
\]
Thus a fraction $1-o(1)$ passes all tests in probability. Actual
transitions also pass all tests with probability $1-o(1)$ by a
finite union bound.

Each terminal branch has limiting conditional mass $\le1-\eps$
relative to the start of its round. For $j>1$ this follows from
\eqref{eq:medianbound}. At $j=1$ refit by $b'+R_1F$, identifying
$F$ with its vector. Since $R_1=O(T)$, the new residual
$d_i-R_1F(p_i)=o(T)$ in row probability. Mass $>1-\eps$ would
make $T/2$ admissible in \eqref{eq:fitrows}.

Repeat under the original law conditioned on each retained branch,
on a common subsequence. Along leaf $w$, let $a_r$ be the chosen
terminal mass and $s_r\ge1-\eps^2$ the total retained mass, both
conditional on the start of round $r$. Hence
\[
 \begin{aligned}
 q_w&=\prod_{r=1}^J\frac{a_r}{s_r}
   \le\left(\frac{1-\eps}{1-\eps^2}\right)^J\le e^{-\eps J/2},\\
 \frac{v_w}{q_w}&=v_0\prod_{r=1}^J s_r
   \ge v_0(1-\eps^2)^J\ge v_0 e^{-2\eps^2J}.
 \end{aligned}
\]
Now $\mathcal H\ge-\log\max_w q_w$, giving \eqref{eq:treebounds}.
Transition errors are $o(1)$ per leaf for fixed trees, before
$\eps\downarrow0$, $\eps J\to\infty$.
\end{proof}

\subsection{Information at a point}\label{sec:entropy}

How much of the leaf $W$ in Proposition~\ref{prop:tree} can a point or a line reveal? Use natural
logarithms and \cite{CT}. Under the tree law $q$, write
$W=(F_1,\ldots,F_{s_*})$ with deterministic padding of short branches
and $\mathcal F_{s-1}=\sigma(F_1,\ldots,F_{s-1})$.
For $U\subset H$ let $\pi_{s,U}$ be the conditional mass function
of $F_s|_U$ given the \emph{full} history $\mathcal F_{s-1}$. Set
\[
 I_U=-\sum_s\log\pi_{s,U}(F_s|_U),\qquad h_U=\EE I_U .
\]
Then $h_H=\mathcal H$, $U\subset V\Rightarrow h_U\le h_V$, and
$h_{\sum U_i}\le\sum h_{U_i}$ since the restrictions jointly
determine the label on the sum and may overlap in information.

The following estimate converts $h_U$ into the sizes of index,
projection and point sets in \eqref{mi:cmp}.

\begin{lemma}\label{lem:labels}
In a space of finite positive measure assign disjoint measurable sets
to the possible labels $F_s|_U$ at each fixed history. If $r_w$ is
the relative measure of any measurable subset of the intersection
prescribed along branch $w$, then
\begin{equation}\label{mi:res}
 \EE(e^{I_U}r_W)\le1,\qquad \EE\log(1/r_W)\ge h_U .
\end{equation}
\end{lemma}
\begin{proof}
At a fixed history let $A_{s,a}$ denote the set for label $a$.
For each $x$, disjointness gives
\[
 \EE\left[\left.
 \frac{\one_{A_{s,F_s|_U}}(x)}{\pi_{s,U}(F_s|_U)}
 \right|\mathcal F_{s-1}\right]
 =\sum_{a:\pi_{s,U}(a)>0}\one_{A_{s,a}}(x)\le1.
\]
Iterate backwards and integrate over $x$ to obtain the first
inequality. Jensen's inequality gives the second.
\end{proof}

Discard transition errors on each leaf to obtain disjoint events
$B_w$ with $P^0(B_w)=v_w+o(1)$ for fixed trees. Given $W=w$,
sample the path under $P_w=P^0(\cdot\mid B_w)$. By \eqref{eq:treebounds},
\[
 \overline P=\sum_w q_wP_w,\qquad
 \frac{d\overline P}{dP^0}
 =\sum_w\frac{q_w\one_{B_w}}{P^0(B_w)}\le e^{D_0}+o(1).
\]
Write $D$ for relative entropy, $I$ for mutual information and
superscripts for marginals. Disjointness gives
\begin{equation}\label{mi:k}
 D(\overline P\Vert P^0)\le D_0+o(1),\qquad
 \sum_w q_wD(P_w\Vert P^0)=\mathcal H+D(\overline P\Vert P^0).
\end{equation}
Use the Markov property and reversibility only under $P^0$,
since conditioning may couple distant steps. Take limits first
for fixed trees, then with fixed root as $\eps\downarrow0$,
$\eps J\to\infty$. By \eqref{eq:treebounds},
\[
 \frac{D_0}{\mathcal H}
 \le\frac{2(1+|\log v_0|)}{\eps J}+4\eps\longrightarrow0.
\]
Thus $D_1=1+D_0+\log(2+\mathcal H+D_0)=o(\mathcal H)$. Constants
may depend on the root restrictions and row degree bounds, uniformly
in $\eps,J$ and the leaf count. Set $A_j=I(W;X_j)$,
$x_j=\lim A_j/\mathcal H$ and $p_U=\lim h_U/\mathcal H$.
The normalized information quantities lie in $[0,1]$, so take
common subsequences for all finitely many limits.

Given $\mathcal F_{s-1}$, $X_j$ decodes $F_s|_{V_j}$ with error $o(1)$. For $U=H_{j,i}$ a fixed fraction
of the row also carries $F_s|_U$, giving an extra factor via
\eqref{mi:cmp}.

\begin{lemma}\label{lem:pointinfo}
For each position $j$ and row $i$,
\begin{equation}\label{local}
 1\ge x_j\ge p_{V_j},\qquad x_j\ge (z+1)p_{H_{j,i}} .
\end{equation}
\end{lemma}
\begin{proof}
Let $S_w$ consist of points at $j$ decoding every prescribed row
label by majority, with at least half of each original row passing
all its tests simultaneously. By Proposition~\ref{prop:tree},
$a_w=P_w(X_j\in S_w)=1-o(1)$ and $\mu(S_w)\ge P^0(B_w)a_w$.
For binary entropy $h_{\rm bin}$, the partition $\{S_w,S_w^c\}$ gives
\[
 D(P_w^{X_j}\Vert\mu)\ge a_w\log(1/\mu(S_w))-h_{\rm bin}(a_w).
\]
Since $v_w>0$ on each leaf of the fixed tree,
\[
 \EE\log(1/\mu(S_W))\le\sum_w q_wD(P_w^{X_j}\Vert\mu)+o(1)
 = A_j+D(\overline P^{X_j}\Vert\mu)+o(1).
\]
By \eqref{mi:k}, $D(\overline P^{X_j}\Vert\mu)\le D_0+o(1)$.
Decoding on $V_j$ and \eqref{mi:res} bound the left side below by $h_{V_j}$.

For $U=H_{j,i}$ let $J_w$ be the intersection of the prescribed
index sets. Each $x\in S_w$ has $\ge\rho k/2$ hits in $J_w$.
Put $d_w=\#J_w/m$, $r'_w=M^{-1}\sum_{i'\in J_w}|U_{i'}|$.
By \eqref{mi:cmp} for $d_w\le(\rho/2)^{1/b_0}$ and trivially otherwise,
\[
 \mu(S_w)\lesssim_{\rho,z}d_w^z\bigl(r'_w+\mu(S_w)\bigr).
\]
Indices, the disjoint union of projections with Lebesgue measure,
and points each identify $F_s|_U$ given the history. By \eqref{mi:res},
\[
 \EE\log(1/d_W)\ge h_U,\qquad
 \EE\big[e^{I_U}(r'_W+\mu(S_W))\big]\le2 .
\]
Taking logarithms and applying Jensen's inequality gives
\begin{align*}
 \EE\log\frac1{\mu(S_W)}
 &\ge z\,\EE\log\frac1{d_W}
     +\EE\log\frac1{r'_W+\mu(S_W)}-O(1)\\
 &\ge z h_U+h_U-\log 2-O(1).
\end{align*}
Divide both bounds by $\mathcal H$ and pass to the limit for \eqref{local}.
\end{proof}

At one point, \eqref{local} for arbitrary finite trees would give
\[
 H=\bigoplus_{i=1}^a H_{1,i}
 \quad\Longrightarrow\quad
 1=p_H\le\sum_{i=1}^a p_{H_{1,i}}\le\frac{a}{z+1}.
\]
Thus if $a<z+1$, a finite construction must increase the local dimension.
Restarting gives
\begin{equation}\label{localrank}
 l\ge a\ge\lceil z+1\rceil .
\end{equation}
Complete the span by Lemma~\ref{lem:completion} and fit all positions.
If $l$ increases, restart at one point. If only $t$ increases,
retain the rows and connections and complete again.
Remark~\ref{rem:coordinatebudget} allows only finitely many increases,
leaving a path satisfying \eqref{localrank} and admitting arbitrary finite trees.

To control projection measure by line probability in \eqref{mi:cmp},
first restrict each actual $\ell_e=(i,u)$ to
\begin{equation}\label{eq:longline}
 L_i(u)\ge\gamma k|E|/M .
\end{equation}
The discarded $\nu$-mass is $\le\gamma$ per step, leaving positive
limiting root probability for small fixed $\gamma>0$. For any
family $\mathcal D$ of retained lines, \eqref{eq:longline} gives
\[
 \nu(\mathcal D)=\frac1{k|E|}
 \sum_i\int_{\{u:(i,u)\in\mathcal D\}} L_i(u)\,du
 \ge\frac{\gamma}{M}\sum_i|\{u:(i,u)\in\mathcal D\}|.
\]

\subsection{Information along the path}

Conditioning on a leaf can bias the actual line choice.
We quantify what the line reveals beyond either endpoint and conversely.
For $j=e,e+1$ write $B_e=I(W;\ell_e)$,
$a_{je}=I(W;\ell_e\mid X_j)$ and $b_{je}=I(W;X_j\mid\ell_e)$.
\begin{lemma}\label{lem:actual}
At either endpoint,
\begin{align}
 z h_{C_e}+B_e&\le A_j+(2+z)a_{je}+O(D_1),\label{mi:actual}\\
 (z+1)a_{je}+b_{je}&\ge z h_{C_e}-O(D_1).\label{edge}
\end{align}
\end{lemma}
\begin{proof}
To apply \eqref{mi:cmp} we group point--line pairs by density.
Fix $w$ and let $m_0=|J_{e,w}|$ count indices passing all connection
tests. Under $P_w$ let $f,g,t_0$ be the densities of point, line and
pair relative to $\mu,\nu,\pi$. Partition by
$(a,b',r')=(\lfloor\log f\rfloor,\lfloor\log g\rfloor,
\lfloor\log(t_0/f)\rfloor)$.

In a cell of mass $\eta>0$, all indices are allowed and
\eqref{eq:longline} holds. Points where the conditional cell
probability exceeds $\eta/2$ have $P_w$-mass $\ge\eta/2$, hence
$\mu$-measure $\ge\eta e^{-a-1}/2$. Since $t_0/f<e^{r'+1}$ there,
the original conditional probability is $\ge\beta=\eta e^{-r'-1}/2$.
Thus each such point has $\ge\beta k$ hits on allowed retained
lines with $g\ge e^{b'}$. These have $\nu$-mass $\le e^{-b'}$
and projection measure $\le M\gamma^{-1}e^{-b'}$.
If $m_0/m\le\beta^{1/b_0}$, \eqref{mi:cmp} gives
$\eta e^{-a-1}/2\le2\beta^{-2-z}(m_0/m)^z\gamma^{-1}e^{-b'}$, or
\begin{equation}\label{mi:layer}
 z\log(m/m_0)+b'\le a+(2+z)r'+O(1+\log(1/\eta)).
\end{equation}
Otherwise $z\log(m/m_0)\le(z/b_0)\log(1/\beta)$ and
$\eta\le e^{a+r'+2-b'}$ by integrating $t_0$ on the cell.
These imply \eqref{mi:layer} since $z/b_0\le z+1$ and
$r'\ge-\log(1/\eta)-2$.

Averaging $\log(1/\eta)$ gives the entropy of $(a,b',r')$.
For integer $N$ with $\EE|N|\le R$, comparison with weights
$e^{-|N|/(1+R)}$ gives entropy $\le C+\log(1+R)$.
For $L=f,g,t_0/f$, the chain rule gives
$0\le\EE_{P_w}\log L\le D(P_w\Vert P^0)$ and
$P_w(\log L<-v)\le e^{-v}$ (conditionally for $t_0/f$).
Thus $\EE_{P_w}|\log L|\le D(P_w\Vert P^0)+2$.
Subadditivity, Jensen and \eqref{mi:k} give leaf-averaged error $O(D_1)$.

By \eqref{mi:res}, $\EE\log(m/|J_{e,W}|)\ge h_{C_e}$.
Averaged over leaves, the three log densities have means
$A_j+D_X$, $B_e+D_\ell$ and $a_{je}+D_{X,\ell}-D_X$, respectively,
where $D_Y=D(\overline P^Y\Vert(P^0)^Y)\le D_0+o(1)$ for each
marginal. Thus \eqref{mi:layer} gives \eqref{mi:actual}, and
$B_e-A_j=a_{je}-b_{je}$ gives \eqref{edge}.
\end{proof}

Set $c=z+1$, $\theta=z/c$, $\kappa=z/(z+2)$, $p_e=p_{C_e}$ and
$(a^*_{je},b^*_{je},y_e)=\lim(a_{je},b_{je},B_e)/\mathcal H$. Then
\begin{equation}\label{eq:endconstraints}
 c a^*_{je}+b^*_{je}\ge z p_e,\qquad a^*_{je}-b^*_{je}=y_e-x_j .
\end{equation}

The step $X_e\to\ell_e\to X_{e+1}$ costs $a_{e,e}+b_{e+1,e}$.
In either orientation the total normalized cost is bounded by the
entropy fraction remaining after the initial observation.

\begin{lemma}\label{lem:pathinfo}
In the two orientations we have
\begin{align}
 x_1+\sum_{e=1}^b (a^*_{e,e}+b^*_{e+1,e})&\le1,\label{eq:forwardinfo}\\
 x_{b+1}+\sum_{e=1}^b (a^*_{e+1,e}+b^*_{e,e})&\le1.\label{eq:reverseinfo}
\end{align}
More generally, if a prefix $Y$ ending at a point or line decodes
$F_s|_V$ given each history with error $o(1)$ for fixed trees, then
$p_V$ plus the sum of terms for the remaining transitions is at most one.
\end{lemma}
\begin{proof}
In the chain rule for \eqref{mi:k}, $Y$ contributes $I(W;Y)+D_Y$.
For each later step $Z\to Z'$, the reference kernel under $P^0$
is $K(Z,\cdot)$. By convexity, averaging earlier history given
$(W,Z)$ bounds the contribution below by
$I(W;Z'\mid Z)+\EE D(\overline P^{Z'\mid Z}\Vert K(Z,\cdot))$.
Use $Y=X_1,X_{b+1}$, reversibility and normalization for the two
bounds. In general Fano's inequality for fixed finite labels gives
\[
 I(W;Y)=\sum_s I(F_s;Y\mid\mathcal F_{s-1})
 \ge\sum_s I(F_s|_V;Y\mid\mathcal F_{s-1})\ge h_V-o(1).
\]
\end{proof}

\subsection{The two ends of a path}\label{sec:ends}
Compare the information cost in each orientation with the cost
of completing the span from the opposite end.

Write $(\alpha_i,\beta_i)=(a^*_{i,i},b^*_{i,i})$ and
$(\bar\alpha_i,\bar\beta_i)=(a^*_{i+1,i},b^*_{i+1,i})$.
Set $f_i=\alpha_i+\bar\beta_i$, $g_i=\bar\alpha_i+\beta_i$,
$h_i=(f_i+g_i)/2$ and $\Delta_i=x_{i+1}-x_i=f_i-g_i$.
Then
\begin{equation}\label{eq:tvlocal}
 h_i\ge\theta p_i+\tfrac12\kappa|\Delta_i|,\qquad
 g_i\ge\theta p_i-\Delta_i/(z+2).
\end{equation}
Indeed, for $|v|\le\kappa$ we have $1+v\ge(1-v)/c$, so
\eqref{eq:endconstraints} yields
$a^*_{ji}+b^*_{ji}\ge v(y_i-x_j)+(1-v)\theta p_i$.
Use $v=\kappa\operatorname{sgn}(\Delta_i)$ at $i$ and its negative
at $i+1$, then average. Subtract $\Delta_i/2$ for the second bound.

Pad to $t$ edges by zero blocks and zero edge variables, repeating
the last point. Write $R_0=t-l$. Choose sets $S_L,S_R$ of size
$R_0$, omitting $1$ and $t$, respectively, so that
\[
 H=V_1+\sum_{i\in S_L} C_i=V_{t+1}+\sum_{i\in S_R} C_i .
\]
By \eqref{coverall} choose dimension-increasing blocks, then
fill out the sets, since $C_1\subset V_1$, $C_t\subset V_{t+1}$.
We have
\begin{equation}\label{ends:prefix}
 1\le x_{t+1}+\sum_{k\in S_R}p_k,\qquad
 \sum_{k\le i}g_k\le\sum_{\substack{k<i\\ k\in S_R}}p_k .
\end{equation}
The first bound follows by subadditivity and \eqref{local}.
For the second, given the history the reverse prefix through
$X_{i+1}$ decodes $V^*=V_{t+1}+\sum_{k\ge i}C_k$ by
Proposition~\ref{prop:tree}. Crucially $C_i\subset V_{i+1}$
even before crossing edge $i$, giving the strict index $k<i$.
Lemma~\ref{lem:pathinfo} and subadditivity give
\[
 \sum_{k\le i}g_k\le 1-p_{V^*}
 \le\sum_{\substack{k<i\\ k\in S_R}}p_k .
\]
For padded edges use \eqref{eq:reverseinfo} and the first bound.
Reverse for $S_L$ and $f$.

To compare weights with cardinalities, normalize by the common
upper bound $M_0=c^{-1}\max_j x_j$ for $p_i$ from \eqref{local}.
Write
\[
 w_i=p_i/M_0,\quad \xi_j=x_j/M_0,\quad
 v=(\xi_1+\xi_{t+1})/2,\quad \eta=(\textstyle\sum_i p_i-1)/M_0 .
\]
By \eqref{coverall}, $\sum_i p_i\ge1$, so \eqref{local} gives $M_0>0$ and
$cw_i\le\min(\xi_i,\xi_{i+1})\le c$.
Retain the nonnegative remainders
\begin{align*}
 e_i&=(h_i-\theta p_i-\kappa|\Delta_i|/2)/M_0,\qquad e=\sum_i e_i,\\
 J_0&=M_0^{-1}-\xi_1-\sum_i f_i/M_0
     =M_0^{-1}-\xi_{t+1}-\sum_i g_i/M_0,\\
 d_L&=\xi_1+\sum_{S_L}w_i-M_0^{-1},\qquad
 d_R=\xi_{t+1}+\sum_{S_R}w_i-M_0^{-1}.
\end{align*}
Put $s_0=(d_L+d_R)/2$, $\mathcal L=s_0+c(J_0+e)$,
$D_S=\sum_{i\in S}(1-w_i)$, $Q=\kappa v+z\eta$ and $r_0=l-\lceil c\rceil$.
Since $\sum_i|\Delta_i|\ge2M_0(c-v)$, averaging the two expressions
for $J_0$ gives, with $B(z)=\kappa c^2$,
\[
 v+R_0-\tfrac12(D_{S_L}+D_{S_R})-s_0=M_0^{-1}
 \ge B(z)+c(1-\kappa)v+z\eta+c(J_0+e).
\]
As $c(1-\kappa)-1=\kappa$, this yields
\begin{equation}\label{ends:budget}
 \mathcal E:=t-\lceil c\rceil-B(z)\ge
 r_0+\tfrac12(D_{S_L}+D_{S_R})+Q+\mathcal L .
\end{equation}
In particular $R_0\ge B(z)$. Write
$T=S_L\cap S_R$, $m_0=R_0-|T|$,
$W_0=\tfrac12\sum_{S_L\triangle S_R} w_i$, and $K_0=\kappa c$. Then
\begin{equation}\label{ends:basic}
 \mathcal E\ge r_0+D_T+m_0-W_0+Q+\mathcal L,\qquad
 W_0\le m_0(r_0+1)Q/K_0 .
\end{equation}
Indeed, for $i\notin S_L$ the rows of $V_1$ span the quotient by
$\sum_{k\ne i}C_k$. Its dimension is at most $\dim C_i\le l-a+1\le r_0+1$.
Selecting at most $r_0+1$ rows and applying \eqref{local} gives
$w_i\le\eta+(r_0+1)\xi_1/c$. Average with the right endpoint
bound and use $z\ge K_0$.

Read $S_R$ from the left, and $S_L$ from the right. For the first
orientation define
\[
 G_i=\sum_{k<i,\ k\in S_R}w_k-\sum_{k<i}g_k/M_0+(c-\xi_i)/(z+2).
\]
Equations \eqref{ends:prefix} and \eqref{eq:tvlocal} imply
\begin{equation}\label{ends:step}
 G_i\ge\theta w_i,\qquad G_{i+1}-G_i\le(\one_{S_R}(i)-\theta)w_i .
\end{equation}
Only the first selected weight can contribute to the preceding
sum at the second index. Thus in either order the first two weights
$u_1,u_2$ satisfy
\[
 \theta u_1\le\frac{c(1-u_1)}{z+2},\quad
 \theta u_2\le\min\left\{u_1+\frac{c(1-u_2)}{z+2},
               \frac{c(1-u_1)}{z+2}+\frac{u_1}c\right\}.
\]
For use below set
\begin{equation}\label{ends:constants}
 A=(z+2)\theta,\quad a_0=\frac cA,\quad a_1=\frac{c}{c^2-1}-1,\quad
 \rho=\frac{c^2}{2c^2-1},\quad \sigma=\frac{c(c+1)}{2c^2-1}.
\end{equation}
Thus
\begin{equation}\label{ends:pair}
 u_1\le\rho,\qquad u_2\le\min\{\rho+\sigma u_1,a_0+a_1u_1\},
 \qquad u_1+u_2\le(2+1/z)\rho .
\end{equation}

\subsection{A dimension bound from the first two connections}\label{sec:pair}
Small $\mathcal E$ forces most selected weights near one by
\eqref{ends:budget}, while \eqref{ends:pair} limits the first
two. The overlap $T=S_L\cap S_R$ determines how their deficits add.

For $c\ge27/8$ define
\begin{equation}\label{ends:psi}
\begin{aligned}
 H_0(c)&=2-2/(c^2-1),\qquad \Psi_0(z)=\min\{H_0(c),L(c)\},\\
 L(c)&=\begin{cases}
  3-2\rho-2\omega(a_0-\rho),&27/8\le c<15/4,\\
  2,&c\ge15/4,
 \end{cases}\qquad
 \omega=\begin{cases}13/100,&c<7/2,\\1/10,&c\ge7/2.\end{cases}
\end{aligned}
\end{equation}
\begin{proposition}\label{prop:variation}
For $5\le n\le12$ the preceding path is impossible at $z=24/11$.
For $n\ge13$ and $z\ge19/8$ such a path requires
$d\ge\lceil c\rceil+B(z)+\Psi_0(z)$.
\end{proposition}

\begin{proof}
Split by $m_0=|S_L\setminus T|=|S_R\setminus T|$. The critical case
is $m_0=1$, $r_0=0$.

For $5\le n\le12$, $d-\lceil c\rceil-B(z)\le4781/2783<1.718$.
For $n\ge13$ suppose $d-\lceil c\rceil-B(z)<\Psi_0(z)$.
We contradict these bounds on $\mathcal E$ using
$R_0\ge6$, $K_0\ge1.66$ and $D=2-(2+1/z)\rho>0.70$.
If $r_0,m_0\ge1$, minimizing $m_0-W_0+Q$ in \eqref{ends:basic}
gives
\[
 \mathcal E\ge r_0+\min\{m_0,K_0/(r_0+1)\}\ge\min\{2,1+K_0/2\}.
\]
If $r_0=0$ and $m_0\ge2$, the average deficit in \eqref{ends:budget}
is at least $D$ by \eqref{ends:pair}, and at least $m_0-W_0$.
Minimizing $\max\{D,m_0-W_0\}+K_0 W_0/m_0$ gives
$\mathcal E\ge\min\{2,K_0+(1-K_0/2)D\}$. These bounds suffice.
For $c\ge27/8$ we have $K_0>1.83$, $H_0(c)\le28/15$ up to $c=4$,
and $K_0>2$ thereafter.

If $m_0=0$, let $u$ average the first weights from the two ends.
The disjoint pairs give $D_T\ge2-2(1+cu)/(c^2-1)$ by \eqref{ends:pair}.
Before the first selected edge, \eqref{ends:prefix} gives $g_i=0$,
hence $\Delta_i/M_0=A w_i+(z+2)e_i$, and similarly in reverse.
The weight off $T$ is $v+\eta-s_0$, so
\[
 2cu\le(2+A)v+A\eta+(z+2)e,\qquad
 Q+ce\ge\delta_0 u,\qquad \delta_0=2K_0/(2+A).
\]
Minimizing the resulting affine bound on $0\le u\le\rho$ gives
$\mathcal E\ge\min\{H_0(c),2D+\delta_0\rho\}$, using the same
formula for $H_0$ also at $c=35/11$. Both entries exceed $1.77$
there. For $c\ge27/8$ the second exceeds the first since
$c^3-3c^2-c+1>0$.

For $r_0=0$, $m_0=1$, \eqref{ends:basic} gives
$1\le\mathcal E\le d-\lceil c\rceil-B(z)<2$.
Hence $0\le d-t<1$, so $t=d$. Since $a=l=\lceil c\rceil$, all rows
are lines. Thus \eqref{coverall} forces $b=t$ with $C_i$ forming
coordinate axes in $H$. Write $u_L,u_R$ for the unique weights
in $S_R\setminus T,S_L\setminus T$, respectively, $b_L,b_R$
for the first and last weights of $T$, and $U=(b_L+b_R)/2$.
Then $2W_0=u_L+u_R$ and
\begin{equation}\label{ends:one}
 \mathcal E\ge3-2U-W_0+Q+\mathcal L,\qquad Q\ge K_0W_0.
\end{equation}
If $S_R$ starts in $T$ then $b_L\le\rho$. Otherwise
$b_L\le\rho+\sigma u_L$ with $u_L\le\rho$. Similarly at the right.
If $j$ readings start outside $T$, then
\[
 \mathcal E\ge3-2\rho-\tfrac j2(1+2\sigma-K_0)_+\rho .
\]
For $j\le1$ this exceeds $1.75$ at $c=35/11$ and exceeds $H_0(c)$
for $c\ge27/8$. For $j=2$ it exceeds $H_0(c)$ for $c\ge15/4$.
Indeed check the respective left endpoints. While the positive
part is active the derivative for $j=1,2$ is at least
$K_0'/4>H_0'$ since $\sigma,\rho$ decrease, and otherwise
$3-2\rho>H_0$.

We are left with $j=2$, $l=4$. In particular
\begin{equation}\label{ends:U}
 W_0\le\rho,\qquad U\le\min\{\rho+\sigma W_0,a_0+a_1W_0\}.
\end{equation}
Of the three indices outside $S_L\cup S_R$, call those before
or after all of $T$ outer. Their weight is $H_o$, while all three
weigh $v+\eta-W_0-s_0$. Summing \eqref{ends:step} to the first
common index in each orientation gives
\[
 2U\le2a_0-2v/A+2W_0/z-H_o .
\]
Together with \eqref{ends:one} and \eqref{ends:U}, this yields
$\mathcal E\ge\max\{I_1,I_2\}$, where
\begin{equation}\label{ends:two}
 \begin{aligned}
 I_1&=3-2\rho+\kappa v+z\eta-(1+2\sigma)W_0,\\
 I_2&=3-2a_0+(\kappa+2/A)v+z\eta-(1+2/z)W_0+H_o+s_0 .
 \end{aligned}
\end{equation}
To improve \eqref{ends:two}, stop at $\ell_i$ near an end.
If two continuations disagree on $C_{i+1}$ with positive limiting
probability, splicing supplies a further independent direction,
contradicting \eqref{vanish} since $t=n-1$.

For $i=1$ and also $i=2$ when $1\notin S_R$, we claim
\begin{equation}\label{num:half}
 \bar\beta_i+\sum_{k>i}f_k\le\sum_{\substack{k\in S_L\\k>i+1}}p_k .
\end{equation}
Reverse for the last edge and, if $t\notin S_L$, the penultimate.
It suffices that $\ell_i$ decode the label on $C_{i+1}$ at each
fixed history with error $o(1)$. The prefix through $\ell_i$ then
decodes $V_1+\sum_{k\le i+1}C_k$, giving \eqref{num:half} by
Lemma~\ref{lem:pathinfo}.

For each child $a$ write $r_a(\ell)=P^0(\text{a retained leaf under }a
\mid\ell_i=\ell)$. Choose a maximizer of $r_a$. Since it outweighs
each misclassified child, the $P^0$-mass of label errors is at most
$\sum\int\sqrt{r_ar_{a'}}\,d\nu$ over pairs with distinct labels.
For fixed trees $d\overline P/dP^0$ is bounded. Thus by finiteness
and Cauchy--Schwarz, decoding failure gives a pair $a,a'$ with
$F|_{C_{i+1}}\ne F'|_{C_{i+1}}$ and
$\liminf\int r_ar_{a'}\,d\nu>0$ on a subsequence.

Sample two independent original paths given the same $\ell_i\sim\nu$.
The joint event has probability bounded below. Splice the paths as
$X'_{i+2},X'_{i+1},\allowbreak X_{i+1},X_{i+2},\ldots,X_{t+1}$, starting with
$\ell'_{i+1}$ and the common line. Conditional independence and
reversibility give the stationary law before restriction. On the joint
event, in the common coordinates of this decision, the directions
of $\ell_i,\ldots,\ell_t$ approach the graphs of $F$ on their blocks,
and that of $\ell'_{i+1}$ approaches the graph of $F'$ on $C_{i+1}$.
Convergence in probability persists by the positive probability bound.

For $i=1$ this gives $t+1=n$ steps. For $i=2$, $1\notin S_R$
supplies a row at $X_{t+1}$ with nonzero $C_1$-coordinate. Append
an independent stationary transition given $X_{t+1}$ in the part
of this row approaching its $F$-graph. Row degree and vanishing error
fraction preserve positive probability. Thus $t$ limiting directions
on the graph of $F$ project to a basis of $H$. The extra direction
lies outside since $\dim C_{i+1}=1$ and the labels differ.
Each limiting unit direction is fixed up to sign, so the absolute
determinant stays bounded below with positive probability, contradicting
\eqref{vanish} by Remark~\ref{rem:coordinatebudget}. Reverse for the other end.

Suppose the unique $i\in S_R\setminus T$ starts the left reading
with $i\in\{1,2\}$ and $i+1=\min T$. Then
\begin{equation}\label{ends:half}
 b_L\le d_L+J_0+\theta u_L+
 A\sum_{k<i}w_k+(z+2)\sum_{k\le i}e_k .
\end{equation}
Indeed $g_k=0$ for $k\le i$ by \eqref{ends:prefix}. Hence
$f_k/M_0=A w_k+(z+2)e_k$ there, and $\bar\beta_i/M_0\ge z w_i$
by \eqref{eq:endconstraints}. Subtract \eqref{num:half} from the
identity for $\sum f_k/M_0$ to obtain
$b_L\le d_L+J_0+(\sum_{k<i} f_k+\alpha_i)/M_0$.
This proves \eqref{ends:half} since $A-z=\theta$.

If one end has no outer index, use \eqref{ends:half} at that end
with $i=1$ in its orientation and \eqref{ends:pair} at the other.
Then $2U\le2\mathcal L+\rho+2\max(\theta,\sigma)W_0$. Average with
$2U\le2\rho+2\sigma W_0$ in \eqref{ends:one} to get
\[
 \mathcal E\ge3-\tfrac32\rho-
 \big(1+\sigma+\max(\theta,\sigma)-K_0\big)_+\rho .
\]
This exceeds $1.83$ at $c=35/11$ and $1.91$ on $27/8\le c<15/4$,
using $\theta\le11/15$ and monotonicity of $\rho,\sigma,K_0$.
Thus both ends have outer indices.

At most one $h\notin S_L\cup S_R$ lies between $\min T$ and $\max T$.
If present, $w_h+u_L\le\eta+2\xi_1/c$ by \eqref{local} applied
to two left endpoint rows spanning the quotient by all axes
except $C_h$ and the axis of weight $u_L$. Combining with its
reverse and the weight outside the union gives
\[
 H_o+s_0\ge(1-2/c)v,\qquad v\ge c(W_0-\eta).
\]
If $h$ is absent the first bound follows from the second.

For $27/8\le c<15/4$, choose $\omega$ as in \eqref{ends:psi} to
make both coefficients below nonnegative. Using
$(1-\omega)I_1+\omega I_2$ in \eqref{ends:two} with these bounds
and $E_1=1+2/[c(c^2-1)]$ gives
\[
 \mathcal E\ge L(c)+(\kappa-\omega cE_1)\eta+
 [K_0-1-2(1-\omega)\sigma+\omega(cE_1-2/z)]W_0 .
\]
The first coefficient is positive since
$\kappa\ge19/35$ and $cE_1\le15/4+128/665$.
The second increases on each interval of constant $\omega$ since
$cE_1-2/z=c-2c/(c^2-1)$. At the two left endpoints its values
are $2553539/370804000$ and $1093/42300$, both positive.
This contradicts $\mathcal E<\Psi_0(z)$.

For $c=35/11$ the margin over $4781/2783$ is small, so retain
the exact values
\[
 (\kappa,\theta,A,\rho,\sigma)=
 (12/23,24/35,1104/385,1225/2329,1610/2329).
\]
If all three indices are outer, $H_o+s_0=v+\eta-W_0$.
Using $(53I_1+7I_2)/60$ and $v\ge c(W_0-\eta)$ gives
\[
 \mathcal E\ge\frac{27952213}{15427296}
 +\frac{3019}{364320}\eta-\frac{131247029}{848501280}W_0
 >1.730
\]
by $W_0\le\rho$. Otherwise each end has one outer index.
If the unique index is the first edge at either end, \eqref{local}
gives $u_L\le\xi_1/c$ or $u_R\le\xi_{t+1}/c$, hence
$v\ge c(W_0-\eta/2)$. The two one-axis bounds give
$w_h\le\eta+v/c$, so $H_o+s_0\ge\theta v-W_0$. Substitution in
$(13I_1+3I_2)/16$ gives
\[
 \mathcal E\ge\frac{11856303}{6856576}
 +\frac{60829}{64768}\eta+\frac{193029}{75422336}W_0>1.729 .
\]
In the remaining order both ends start with outer, unique, then
common indices. Apply \eqref{ends:half} at both second edges.
Disjointness and $z+2\le2c$ give
$2U\le2\mathcal L+2\theta W_0+A H_o$.
Eliminate $H_o$ with the bound preceding \eqref{ends:two} to get
\[
 v\le c-(1+A)U+(\theta+A/z)W_0+\mathcal L .
\]
Use $\eta\ge W_0-v/c$ in \eqref{ends:one}, then this upper bound
on $v$ since $\kappa-\theta<0$. Dropping the nonnegative remainder
$(1+\kappa-\theta)\mathcal L$ gives
\[
 \mathcal E\ge\frac{57}{23}-\frac{38482}{28175}U+\frac{7561}{8855}W_0 .
\]
On inserting \eqref{ends:U} the two affine functions have negative
and positive slopes, respectively. Their maximum is minimized at
$W_0=(a_0-\rho)/(\sigma-a_1)=1500625/3451991$. Hence
$\mathcal E\ge65335038/37971901>4781/2783$, a contradiction.
\end{proof}

\subsection{Longer initial segments and the projection exponent}
For large $z$, a small deficit among the first $J$ common weights
forces a large one among the next $K_J=2^J-1$ by \eqref{ends:step}.
The geometric sum comes from iterating the partial sum bound below.
For integer $J\ge1$ set
\begin{equation}\label{ends:C}
 C_J=2J-\frac{2K_J}{c^2-1}-\frac{K_J(2J+K_J-1)}{z}.
\end{equation}
Use only those $J$ for which
\begin{equation}\label{ends:tests}
 C_J>0,\qquad B(z)\ge2(J+K_J)+C_J,\qquad
 (1+2K_J/\theta)(C_J+1)^2\le4K_0 .
\end{equation}
With $\Psi_0$ as in \eqref{ends:psi}, the function in \eqref{intro:phi} is
\begin{equation}\label{ends:gain}
 \Psi(z)=\max\big(\{\Psi_0(z)\}\cup
       \{C_J:J\ge1\text{ satisfies }\eqref{ends:tests}\}\big).
\end{equation}
The second test in \eqref{ends:tests} bounds $J$ and separates the two end segments.
The third controls the unshared weights by $Q$.

Indeed, write $K=K_J$, $C=C_J$ and suppose $\mathcal E<C$.
Then $r_0+Q<C$ and
$m_0-W_0+Q\ge\min\{m_0,K_0/(r_0+1)\}$ by \eqref{ends:basic}.
Since $(r_0+1)(C-r_0)\le(C+1)^2/4$, \eqref{ends:tests} gives
$m_0<C-r_0$, hence
\[
 |T|=R_0-m_0\ge2(J+K),\qquad
 (1+2K/\theta)W_0\le Q .
\]
Write $T=\{t_1<t_2<\cdots\}$, $b_i=w_{t_i}$,
$L_i=\sum_{k\le i}b_k$, $L_0=0$, and $U_R=\sum_{S_R\setminus T}w_k$.
For $1\le i\le J<h\le J+K$, sum \eqref{ends:step} from $t_i$ to
$t_h$. Terms in $S_R\setminus T$ cost at most their weight before
$t_i$ and $1/c$ times their weight thereafter. Thus
\[
 \theta b_h\le L_{i-1}+\frac{c(1-b_i)}{z+2}
             +\frac{L_{h-1}-L_{i-1}}c+U_R .
\]
Put $\lambda_0=1-c^{-2}$ and $B_0=\max_{i\le J}(b_i/\lambda_0-L_{i-1})$.
The last inequality implies
\[
 1-b_h\ge B_0-\frac1{c^2-1}-\frac{h-1}z-\frac{U_R}\theta .
\]
Also $L_i\le(1+\lambda_0)L_{i-1}+\lambda_0B_0$ for $i\le J$, so
$L_J\le K B_0$. Adding $J-L_J$ to the next $K$ deficits gives
at least $C/2-KU_R/\theta$. The opposite end uses disjoint indices.
Consequently $D_T\ge C-2KW_0/\theta$, contradicting \eqref{ends:basic}.
In particular $J=\lfloor\tfrac12\log_2 z\rfloor$ satisfies
\eqref{ends:tests} for large $z$, since the last left side is
$O(\sqrt z\,(\log z)^2)$. Hence $\Psi(z)\ge\log_2 z-O(1)$.

For Proposition~\ref{prop:sparse}, use Proposition~\ref{prop:variation}
at $z=24/11$ when $5\le n\le12$. For $n\ge13$ failure requires
$d\ge\lceil z+1\rceil+B(z)+\Psi(z)$, proving \eqref{target} on
the set defining $Z_n$. This set contains a left neighborhood
of $n-2$ by $B(z)$ alone. Since $\lambda\le1$, choosing a smaller
exponent in the set gives \eqref{target} for every $z>Z_n$ without
attainment at $Z_n$.

For $13\le n\le20$ only $\Psi_0$ is needed.
On $19/8\le z\le3.39$, $C_1<H_0(c)$ and $C_J<0$ for $J\ge2$.
For $J=1$ the last test fails as $C_1>0.96$, $1+2/\theta>3.58$
and $4K_0<11.1$. Here $\lceil c\rceil+B(z)+\Psi_0(z)$ increases
since $a_0,\rho$ decrease and $L$ jumps upwards. Its value at
$3.39$ exceeds $19$, placing all these infima in this interval.
Evaluation at the rational endpoints gives
\[
 2.3773445<Z_{13}<2.3773446,\qquad
 3.3883208<Z_{20}<3.3883209 .
\]

\section{Annular Moment Bounds and Endpoint Counting}\label{sec:commoninterval}
Separated times on one annulus give directional incidences. We sum first
over annuli and then count simultaneous events across depths.
We treat \eqref{eq:radial} and its adjoint together.

\subsection{A common moment estimate}
Each child $J\subset I$ is normalized by $|J|^{-1/2}$ to allow iteration.
All children use the band at $t=3D$, whose energy is summable in depth for
$\nu$ by \eqref{eq:strip}.

Write $P=n/d$, $\beta=1+P$, $N=D^{1+\alpha}$ for $D\ge1$ and use $\psi,H,\nu,c$
from Section~\ref{sec:line}. Put $\chi_D(\xi)=\psi(2^{-D}|\xi|)-\psi(4|\xi|)$.
Let $A_t$ average the multipliers $\chi_D(\xi)\psi(2^t\theta\cdot\xi)$ against
$c\,d\nu$. For $I\subset[3D,7D]$ of positive length, let $F_I$ denote
either of the maps
\[
 g\mapsto |I|^{-1/2}\one_I(t)A_t g,\qquad
 g\mapsto |I|^{-1/2}\int_I A_t g_t\,dt .
\]
For the adjoint replace $c$ by $\bar c$ in the second map. With scalar or
$H$ norms, put
\[
 E_D(g)=N\int |\widehat g(\xi)|^2
 \nu\{\theta:|\theta\cdot\xi|\le8\cdot2^{-3D}|\xi|\}\,d\xi
 \lesssim\|g\|_2^2 .
\]
For empirical measures $\nu_m=m^{-1}\sum_i\delta_{v_i}$ with $|c_i|\le1$,
write $F_Ig=m^{-1}\sum_i h_{i,I}$, including $c_i$ in each summand,
and use $\nu_m$ in $E_D$. We require, with $C_*$ sufficiently large,
\begin{equation}\label{eq:marcband}
 \sup_{\xi\in\Sph}\#\{i:|v_i\cdot\xi|\le 2^{-U/C_*}\}\lesssim m U^{-1-\alpha}
 \quad(1\le U\le4D).
\end{equation}
For finitely many depths approximate $\nu$ by cell representatives repeated
according to rounded weights, with $c_i$ the cell averages. At maximal depth
$D$ take mesh $o(2^{-4D/C_*})$ and total rounding error $o(D^{-1-\alpha})$.
The moment bound on doubled bands yields \eqref{eq:marcband} uniformly.

\begin{proposition}\label{prop:marcinterval}
Let $v_0=\max(4+2\alpha,v_*)$, $B=D/|I|$ and $|g|\le1$, $g\in L^2$.
For either measure, $u,v>v_0$ and $y>0$,
\begin{align}
 |\{|F_Ig|>y\}|&\lesssim_u B^{1+\alpha} N^{-\beta} y^{-u} E_D(g),\label{eq:marctail}\\
 \|F_Ig\|_v^v&\lesssim_v N^{-\beta} E_D(g)\qquad(B\lesssim1).\label{eq:marcstrong}
\end{align}
\end{proposition}

\begin{proof}
Fix an empirical list and $u>v_0$. For two nonadjacent children of $I$, the
earlier event supplies sparsity and the later one a projection bound.
Together they yield $N^{-\beta}$. We start with the directional estimates
for $a\ge2$.
\begin{align}
 \sum_i\|h_{i,I}\|_a^a&\lesssim_a (m/N) E_D(g),\qquad
 \|F_Ig\|_2^2\lesssim N^{-2} E_D(g),\label{eq:marcprofiles}\\
 \|h_{i,I}\|_\infty&\lesssim (1+|I|)^{1/2}.\label{eq:marctrivial}
\end{align}
Localize $g$ by $\chi_D(\xi)\varphi(2^{3D}v_i\cdot\xi)$, with $\varphi$
smooth, one on $[-3/2,3/2]$ and supported in $[-2,2]$. The resulting $g_i$
satisfy $\sup_i\|g_i\|_\infty\lesssim1$ by kernel mass and
$\sum_i\|g_i\|_2^2\lesssim(m/N)E_D(g)$ by support. The remaining line
operators are bounded $L^a\to L^a(H)$ by the line maximal theorem, and
conversely by duality, for $1<a<\infty$. Cauchy--Schwarz over $O(m/N)$
indices per frequency gives the second bound in \eqref{eq:marcprofiles}. For
the reverse map partition $I$ into $\lceil|I|\rceil$ intervals of length
$\le1$. On each, the kernels admit a common majorant of bounded mass.
Cauchy--Schwarz in time and then over intervals yields
\eqref{eq:marctrivial}. The forward bound is $O(1)$.

Tile by cubes $W$ of side $R/\sqrt n$, $R=2^{\inf I}$. With $\pi_i$
projection onto $v_i^\perp$, set $U_{i,W}=\pi_i\{x\in\overline W:
|h_{i,I}(x)|\ge\eta\}$. Then
\begin{equation}\label{eq:marcproj}
 M_\eta:=\sum_{W,i} R|U_{i,W}|
 \lesssim_a (m/N)F E_D(g),\qquad F=\min(\eta^{-2},\eta^{-a}).
\end{equation}
Bandwidth $\le4/R$ along $v_i$, smooth reproduction and Jensen give
$|h_{i,I}(z+tv_i)|^a\lesssim_a\int
|h_{i,I}(z+wv_i)|^a(1+|w-t|/R)^{-3}\,dw/R$. Each $R$-segment meets $O_n(1)$
tiles. Sum over one witness per tile on each line, integrate in $z$ and
apply \eqref{eq:marcprofiles} at $a,2$. Compact Fourier support ensures
continuity, hence measurable projections.

A single large child is controlled recursively at a higher threshold. For
two separated children the time gap permits localization.

At fixed depth and list let $A\ge1$ be the least admissible constant in
\eqref{eq:marctail}, finite by
\eqref{eq:marcprofiles}--\eqref{eq:marctrivial}. Split $I$ into $L$ equal
children. Since $|F_Ig|\le L^{-1/2}\sum_J|F_Jg|$, $|F_Ig|>y$ forces one
child above $\sqrt L\,y/8$ or two nonadjacent children above $y/(4\sqrt L)$.
In the first case $B\mapsto LB$. Since $u>4+2\alpha$, the
coefficient in \eqref{eq:marctail} for large $L$ is
\[
 A\,L\cdot L^{1+\alpha}(\sqrt L/8)^{-u}
 =8^u A L^{2+\alpha-u/2}\le A/4.
\]

For nonadjacent children $I_1<I_2$ of length $U$, rename the common
threshold $y$, put $B'=D/U$, $Y=U^{1+\alpha}=N/(B')^{1+\alpha}$, and fix $0<\omega<1$.
We claim, with $C$ independent of $\omega,A$,
\begin{equation}\label{eq:marcpair}
 |\{|F_{I_1}g|>y,\ |F_{I_2}g|>y\}|
 \le (C_\omega+C\omega A)(B')^{1+\alpha}N^{-\beta}y^{-u}E_D(g).
\end{equation}
The quadratic bound suffices if
\begin{equation}\label{eq:marcsmall}
 N^{1/d}y^{u-2}\le C_\omega'(B')^{1+\alpha} .
\end{equation}
Otherwise $N^{1-1/d}\lesssim Yy^{u-2}$ implies $y\gtrsim Y^{-a_1}$,
$a_1=1/(d(u-2))$. By \eqref{eq:marctrivial}, increasing $C_\omega'$ forces
$U$ arbitrarily large. Put $R=2^{\inf I_2}$. On every cube $Q$ of side $\ge
R2^{-U/2}$ the early event has density $\le\rho=C
A(B')^{1+\alpha}N^{-\beta}y^{-u}$. Indeed the early line and radial scales
are $\le R2^{-U}$ and $\le4$, respectively. Restricting $g$ to $3Q$ thus
costs $O_M(\sqrt{1+U}\,2^{-MU/2})<y/2$ by Schwartz decay on unit intervals.
Apply the definition of $A$ with $E_D(g\one_{3Q})\lesssim|Q|$.

For $|F_{I_2}g|>y$ some dyadic shell $\eta\le |h_{i,I_2}|<2\eta$, $\eta\ge
y/4$, contains at least $k=m\lambda$ indices, where
$\lambda=c_\tau(y/\eta)V^{-\tau}$, $V=\max(\eta,\eta^{-1})$, $\tau>0$ small.
Indeed lower shells contribute $\le y/2$ and $\sum_\eta2\eta\lambda<y/2$ for
small $c_\tau$. Ignore $\lambda>1$. If $d>1$ and $\eta\gtrsim Y^{c'}$ for
fixed $c'>0$, then $N^{1-1/d}\lesssim Yy^{u-2}$ and $y\le4\eta$ give
$N\lesssim\eta^{C'}$. By \eqref{eq:marcprofiles} the shell event costs
$\lesssim_a N^{-1}y^{-1}\eta^{1+\tau-a} E_D(g)$, with arbitrary decay
relative to \eqref{eq:marcpair} for large $a$.

Using $\rho$ directly costs $\rho^{1/n}\propto y^{-u/n}$, acceptable for
$2\le n\le4$. For $n\ge5$ we discard dense cubes at cost $O(\omega A)$ in
\eqref{eq:marcpair}, so Proposition~\ref{prop:sparse} applies without this
loss.

For $2\le n\le4$ take $K=Cm/Y$, $r=2^{-U/C_*}$ in
\eqref{eq:marcband}, with $C_*$ large enough that
$2^{-U/2}\le c_n r^{6n+2}$. If $m\rho/K\gtrsim1$ then
$A\gtrsim N^P y^u$, so $A^{1-1/u}\gtrsim N^{1/d}y^{u-2}$.
Indeed use $A^{1/n}$ for $y\le1$, since $u/n\le u-2$, and the full
power otherwise. The quadratic bound gives \eqref{eq:marcpair} by
$A^{1-1/u}\le C_\omega+\omega A$.

Otherwise take $b=1-1/d+\varepsilon$,
$z=\max((d-1)(1-1/n),1/n)+\varepsilon$ in Lemma~\ref{lem:recursive},
increasing its exponent if necessary. Write $w=z-1/n$. Choose
$\varepsilon,\tau>0$ small so $2+w+u/n<u$, $\tau(2+w)<w$ and
$1-b>a_1$. For $d=1$ require $1-b-a_1>(1+\tau)/(2(1+\alpha))$, possible
since $u>4+2\alpha$, $\alpha>0$. If $k<Cm^bK^{1-b}$ then
$\eta V^\tau\gtrsim yY^{1-b}\gtrsim Y^{1-b-a_1}$, a shell already
treated for $d>1$ and impossible by \eqref{eq:marctrivial} for $d=1$.
For the other shells apply Lemma~\ref{lem:recursive} on the late tiles,
rescaled by $R$, with the early event of density $\rho$. By
\eqref{eq:marcproj} the cost is at most
\begin{align*}
 C(m/k)^z K k^{-2}(k\rho/K)^{1/n} M_\eta
 &\lesssim_a A^{1/n}(B')^{1+\alpha}N^{-\beta} E_D(g)\\
 &\quad{}\times y^{-(2+w+u/n)}\eta^{2+w}V^{\tau(2+w)}F .
\end{align*}
Here $2+(\beta-1)/n=\beta$. The shell factor is summable at zero
and has arbitrary decay at infinity. Since $\eta\ge y/4$ and
$2+w+u/n<u$, summation yields \eqref{eq:marcpair}.

For $n\ge5$ assign each projection to the first generation where it passes a
density test. We choose $L_1$ so the decrease $m_j\le m2^{-L_1 j}$ offsets
the increasing density allowance $t_j$ in \eqref{target}.

Fix $v_*<p_0<u$,
$z=p_0-2$, and $a_1<c_0<1-b_0<1/d$. Choose small $\gamma,\tau>0$
and then a large integer $L_1$ so that
\begin{gather*}
 (2+\gamma)a_1+c_0(1+2/L_1)<1,\quad p_0(1-\tau)>2P+\gamma/d,\\
 L_1 b_0>1+(1+\alpha)(1-b_0),\qquad (1+\alpha)c_0/L_1<1/2,\\
 1+\alpha+(L_1+1)/d-L_1z+p_0<0 .
\end{gather*}
This uses $d\ge4$, $u>4$, $p_0>2P$. If $\lambda<Y^{-c_0}$ then
$\eta V^\tau\gtrsim Y^{c_0-a_1}$, already treated. Assume
$\lambda\ge Y^{-c_0}$.

Subdivide each late tile $W$ until $J=\min\{j:m2^{-L_1j}<k/4\}$. Write
$U_i=U_{i,W}$. At step $0\le j<J$ use reciprocal integer side ratio
$\delta_j\in[\tfrac12 r_j^{D_n+1},r_j^{D_n+1}]$, $r_j=2^{-U2^{-j}/C_*}$.
Since $2^J\lesssim\lambda^{-1/L_1}$, $U2^{-J}\gtrsim U^{1/2}$, so
\eqref{eq:marcband} gives $K_j=Cm2^{j(1+\alpha)}/Y$ at width $r_j$. For
$C_*>8(D_n+1)$ every child $Q$ satisfies
$\log_2(R/\ell(Q))\le2U(D_n+1)/C_*+O_n(1+\log U)<U/2$, preserving the early
density bound.

For each child $Q$ of a generation-$j$ cube set
\[
 b_i(Q)=\ell(Q)^{-d}|U_i\cap\pi_i(10Q)|,\quad
 H_0=\omega^{-1}(m/N)F V^\gamma,\quad t_j=2^{(L_1+1)(j+1)}H_0/m .
\]
Discard $Q$ if $\sum_i b_i(Q)>2^{j+1}H_0$. At each step
$\sum_{Q,i}|Q|b_i(Q)\lesssim M_\eta$ by slicing in $20Q$, bounded overlap
per tile and line length $O_n(R)$. Summing $2^{-j-1}$, the discarded early
events cost $O(\rho M_\eta/H_0)\lesssim_a\omega\rho V^{-\gamma} E_D(g)$,
summable in $\eta$.

Along each surviving chain assign $i$ at the first $j$ with $b_i(Q)\le t_j$.
At a generation-$j$ parent $T$ the preceding test leaves $m_j\le m2^{-L_1j}$
unassigned ($m_0=m$). Since $m_J<k/4$ and $\sum_{j\ge0}k_j=k/2$ for
$k_j=k2^{-j-2}$, some step accounts for at least $k_j$ of the $k$ hits.
Retain $z'\in U_i\cap\pi_i T$ with $|U_i\cap B(z',\delta_j\ell(T))|\le
t_j(\delta_j\ell(T))^d$. Assigned hits survive since their test balls lie in
$\pi_i(10Q)$. After rescaling $T$, cover any $\delta_j$-ball by half-radius
balls and recenter each occupied piece at a retained point. This gives
density $O_n(t_j)$. Before rescaling, slicing bounds the sum of profile
measures weighted by $\ell(T)$ by $O(M_\eta)$.

For $m_j\ge k_j$, using $\eta\gtrsim Y^{-a_1}$ and $Y\le N$,
\begin{align*}
 \frac{k_j}{m_j^{b_0}K_j^{1-b_0}}
 &\gtrsim\lambda Y^{1-b_0}2^{j(L_1b_0-1-(1+\alpha)(1-b_0))}
 \gtrsim Y^{1-b_0-c_0},\\
 \frac{m_jt_j}{k_j}
 &\lesssim_{L_1,\omega} \frac{2^{2j}F V^\gamma}{N\lambda}
 \lesssim_{L_1,\omega}Y^{(2+\gamma)a_1+c_0(1+2/L_1)-1}.
\end{align*}
The first is large and the second small. Also $K_j\ge1$ by a normal
perpendicular to one direction and $\delta_j\le r_j^{D_n}$.
Thus \eqref{target}, with scaling factor $\ell(T)$, bounds the cost
at step $j$ by $C K_j M_\eta t_j^{1/d}(m2^{-L_1j})^z k_j^{-p_0}$.
The exponent of $2^j$ is $1+\alpha+(L_1+1)/d-L_1z+p_0<0$. Summing gives
\begin{equation}\label{eq:boostpair}
 C_\omega (B')^{1+\alpha} N^{-\beta} E_D(g)\lambda^{-p_0}F^P V^{\gamma/d},
\end{equation}
since $p_0=z+2$ and $Y^{-1}N^{-1-1/d}=(B')^{1+\alpha}N^{-\beta}$.
Below one the exponent of $\eta$ is $p_0(1-\tau)-2P-\gamma/d>0$.
Above one we have arbitrary decay. As $p_0<u$, $\eta\ge y/4$,
the sum satisfies \eqref{eq:marcpair}.

With $L$ fixed as above, summing over $<L^2$ pairs at threshold $y/(4\sqrt
L)$ contributes at most $C L^{3+\alpha}(4\sqrt L)^u\omega A$ to the
recursive term. Choose $\omega$ to make this $\le A/4$. Thus
$A\le1+A/2+C_{L,\omega}$. Integrate \eqref{eq:marctail} on $(0,1)$ and
$(1,\infty)$ with $v_0<u_-<v<u_+$, respectively. For $\nu$, dominated
convergence of symbols and Plancherel give $L^2$ convergence in either
direction. Energies converge since band boundaries are $\nu$-null for
$\xi\ne0$. Apply Fatou.
\end{proof}

To compare depths we need two projected families in addition to the early
density estimate. We extract $J_0<J_1<J_2$ for these three tasks, excluding
concentration in time or direction.

\begin{proposition}\label{cor:marcextract}
Use empirical lists with $D\le |I|\le4D$, $|g|\le1$, $g\in L^2$.
Given $A_0>0$ there is $C$ such that for $X\ge2$, $D\ge X^C$,
outside a set of measure at most $X^{-A_0}N^{-\beta}E_D(g)$,
$|F_Ig|>X^{-1}$ forces
\[
 |F_{J_0}g|>X^{-C},\qquad
 \#\{i:|h_{i,J_l}|>X^{-C}\}\ge mX^{-C}\quad(l=1,2)
\]
for three pairwise nonadjacent pieces $J_0<J_1<J_2$ of a fixed
equal partition of $I$, with at most $X^C$ pieces and triples.
\end{proposition}

\begin{proof}
Fix $u>v_0$. For $L=\lceil X^{C_0}\rceil$ pieces, the union where
some $|F_Jg|>\sqrt L/(20X)$ costs
$O_u(X^u L^{2+\alpha-u/2}N^{-\beta}E_D(g))$ by \eqref{eq:marctail},
within half the budget for large $C_0$. Elsewhere at least five
pieces must exceed $2y$, $y=1/(4X\sqrt L)$, by the splitting inequality.
Take the first, third and fifth.

For each nonadjacent pair discard points where the early output exceeds $y$
and $m^{-1}\sum_{i:|h_{i,J_l}|>X^{C_1}}|h_{i,J_l}|>y/2$ on the later piece.
Apply the shell argument for \eqref{eq:marcpair} at $y/2$ with $\eta\ge
X^{C_1}/2$. Now $A\lesssim1$, $B'\le L$, and $D\ge X^C$ for large $C$
excludes \eqref{eq:marcsmall} and, for $n\le4$, $m\rho/K\gtrsim1$. Including
the discarded cubes with factor $V^{-\gamma}$ gives cost
$O(X^{-cC_1}L^{1+\alpha} y^{-u}N^{-\beta}E_D(g))$ per pair for fixed $c>0$.
Choose $C_1$ so the sum over pairs fits the remaining half of the budget.
Each later piece retains at least $myX^{-C_1}$ terms above $y/2$.
\end{proof}

\subsection{Summing annuli at fixed depth}\label{up:radial}
To sum uniformly in the number of annuli, estimate a square function. The
diagonal uses \eqref{eq:marcstrong}. In mixed terms the lower frequencies
weight a local $L^2$ estimate.

For $q>v_*$ choose $v_0<v_-<q<v_+$, since $q>4+2\alpha$. Summation across
depths requires both $v_\pm$, whereas Theorem~\ref{main}(2) uses only one
$v>v_0$.

Writing $t'=t+aD$ in \eqref{eq:radial} gives $I=[3D,6D]$ for all $a$ and
also $I=[6D,7D]$ for odd $a$. For finite lists $\mathcal J_I$, \[
 Y_j f=\sum_I\sqrt{|I|}\sum_{a\in\mathcal J_I}M_a\Delta_{a,D}f ,
\]
where $M_a$ has
symbol $m_a$ given by $F_I$ at $2^{-aD}\xi$ with unitary time translation on
input or output. Indeed $\chi_D(2^{-aD}\xi)=1$ on the annular support. For
$|f|\le1$, $f\in L^2$ and $v\in\{v_-,q,v_+\}$ put $\mathcal
B_j(f)=E_D(f)+N^{\beta-v_-}\|f\|_2^2$. We claim
\begin{equation}\label{up:eq:Epair}
 \|Y_j f\|_v^v\lesssim 2^{j(v-q)/2}\mathcal B_j(f),
 \qquad \sum_{j\ge0}\mathcal B_j(f)\lesssim\|f\|_2^2 .
\end{equation}
Only the first bound is needed for empirical lists. The second follows
from \eqref{eq:strip} with $D=2^j$, $a=3$, and geometric summation.

We choose $R_a=2^{(9-a)D}$ large enough to control multiplier derivatives,
yet small enough for low frequencies to vary little on an $R_a$-cube. Fix
$I$. For each multi-index $\nu$,
\begin{equation}\label{up:eq:derivative}
 R_a^{-|\nu|}\|\partial^\nu m_a\|_{L^\infty_\xi(\mathrm{op})}
 \lesssim_{\nu,\alpha} N^{-1}.
\end{equation}
Each derivative costs $O(2^{(7-a)D})$ within the band of $E_D$, and
$|I|^{-1/2}$ cancels the time norm. On an $R_a$-cube $C$ centered at $x_C$
this yields
\begin{equation}\label{up:eq:local2}
 \int_C|M_ag|^2\lesssim N^{-2}\int |g|^2W_C,\qquad
 W_C(y)=(1+|y-x_C|^2/R_a^2)^{-2n}.
\end{equation}
Write $g=W_C^{-1/2}h$ and expand the polynomial $W_C^{-1/2}(y)$
at $x\in C$. The coefficient of $(y-x)^\nu$ is $O_n(R_a^{-|\nu|})$,
so \eqref{up:eq:derivative} and Plancherel applied to $h$ suffice.

Write $g_a=\Delta_{a,D}f$, $X_a=|M_ag_a|^2$, $Z=\sum_a X_a$.
The cutoffs $d_{a,D}$ and $\chi_D(2^{-aD}\cdot)$ have square function
and dual synthesis bounds on all $L^p$, $1<p<\infty$, by bounded
overlap, uniform Mikhlin estimates for signed sums
\cite{GrafakosClassical,Stein93} and Khintchine's inequality \cite{Kh}
(also randomize Hilbert coordinates). For $1<u<\infty$ and nonnegative
$h_a,h$ with $\sup_C h_a\lesssim\inf_C h$ on cubes of side $R_a$,
\begin{equation}\label{up:eq:weighted}
 \sum_a\int X_a h_a\lesssim N^{-2}\int\sum_a|g_a|^2\,\mathcal M h
 \lesssim N^{-2}\|f\|_{2u}^2\|h\|_{u'} .
\end{equation}
Indeed in each tiling $\sum_C W_C(y)\inf_C h\lesssim\mathcal M h(y)$
by averaging on annuli. Apply \eqref{up:eq:local2}, H\"older and
the ball maximal theorem.

Set $u=v/2$, $H_a=\sum_{i\le a-13}X_i$. Telescoping powers and applying
Young to the preceding twelve terms gives
$Z^u\lesssim_u\sum_a(X_a^u+X_a H_a^{u-1})$. By \eqref{eq:marcstrong},
\[
 \sum_a\int X_a^u\lesssim N^{-\beta}\sum_a E_D(g_a)
 \lesssim N^{-\beta} E_D(f),
\]
since $\|g_a\|_\infty\lesssim1$ by kernel mass, the energy weight is
homogeneous of degree zero and $\sum_a|d_{a,D}|^2\lesssim1$.
The Fourier support of $H_a$ lies in $|\xi|\le2\cdot 2^{(a-12)D}
\le R_a^{-1}$, also for squared Hilbert norms by finite projection and
$L^1$ passage. Smooth reproduction and $H_a\le Z$ give
$\sup_C H_a\lesssim\inf_C\mathcal M Z$. Thus \eqref{up:eq:weighted}
with $h_a=H_a^{u-1}$, $h=(\mathcal M Z)^{u-1}$ gives
\[
 \|Z\|_u^u\lesssim N^{-\beta}E_D(f)+N^{-2}\|f\|_v^2\|Z\|_u^{u-1}.
\]
Absorb by Young at cost $O(N^{-v}\|f\|_2^2)$ since $|f|\le1$.
Synthesis bounds $\|\sum_a M_ag_a\|_v^v$ by $C\|Z\|_u^u$.
Restoring $\sqrt{|I|}\lesssim\sqrt D$ gives \eqref{up:eq:Epair} by
$N^\beta=D^{q/2}$. One may first work with Schwartz inputs and pass
by bounded truncation, smoothing, $L^2$ convergence and Fatou.

\subsection{Detecting one large annulus}\label{up:sec:extract}
To isolate a large annulus we truncate each term at height $b$. The diagonal
gains $b^{q-v_-}$, but truncation spreads the spectrum. We control low
frequencies by the truncation error and high frequencies by differentiation.

\begin{lemma}\label{up:lem:extract}
Write $y_{a,I}=M_a\Delta_{a,D}f$ and assume $q>v_0$, $|f|\le1$,
$f\in L^2$. For each $A>0$ there are $B,\eps>0$ depending only on
$n,\alpha,v_-,A$ such that for $2\le X\le D^\eps$,
\[
 \left|\left\{|Y_j f|>\sqrt D/X,\ \max_{a,I}|y_{a,I}|\le X^{-B}\right\}\right|
 \lesssim_A X^{-A} D^{-q/2}\mathcal B_j(f).
\]
\end{lemma}

\begin{proof}
Fix $I$, suppress it in $y_a$ and set $v=q$, $U=D^{-q/2}\mathcal B_j(f)$.
The preceding proof gives
\begin{equation}\label{up:eq:extract-energy}
 \sum_a\|y_a\|_{v_-}^{v_-}+\|Z\|_{v/2}^{v/2}\lesssim U,\qquad
 \|f\|_2^2\le D^{(1+\alpha)v_-}U.
\end{equation}
Set $b=X^{-B}$ and $u_a=y_a\eta(|y_a|/b)$ with $\eta$ smooth,
$\one_{[0,1]}\le\eta\le\one_{[0,2]}$ on $[0,\infty)$. This uniformly
Lipschitz map fixes $y_a$ when $|y_a|\le b$, so it suffices to estimate
$\{|\sum_a u_a|>c/X\}$. Let $P_k$ have symbol $\psi(2^{-k}|\xi|)$ and
$k_a^-=(a-10)D$, $k_a^+=(a+2)D$.

Signed multiplier synthesis bounds the $v$-th moment of
$\sum_a(P_{k_a^+}-P_{k_a^-})u_a$ by $C\int(\sum_a|u_a|^2)^{v/2}$.
Telescoping gives diagonal cost $\lesssim b^{v-v_-}U$ by
\eqref{up:eq:extract-energy}. For mixed terms $|u_i|\le|y_i|$ recovers
$H_a$, so \eqref{up:eq:weighted} gives $\lesssim
N^{-2}\|f\|_v^2\|Z\|_{v/2}^{v/2-1}\lesssim D^{-2(1+\alpha)(1-v_-/v)}U$.

For low frequencies $P_{k_a^-}y_a=0$, $|u_a-y_a|\le b^{-1}|y_a|^2$.
With $K_a$ the absolute kernel of $P_{k_a^-}$,
\[
 \Big\|\sum_a P_{k_a^-}u_a\Big\|_v
 \le b^{-1}\Big\|\sum_a K_a*|y_a|^2\Big\|_v
 \lesssim b^{-1} N^{-2}\|f\|_{2v}^2.
\]
Indeed $\sup_C K_a*h\lesssim\inf_C\mathcal M h$ for $h\ge0$ since
$2^{-k_a^-}\ge R_a$. Use \eqref{up:eq:weighted} with $u=v$,
$h_a=K_a*h$ and majorant $\mathcal M h$, then duality.

For high frequencies, difference quotients give
$\|\nabla u_a\|_2\lesssim 2^{(a+1)D}\|y_a\|_2$. By bounded overlap of
$P_{k_a^++l+1}-P_{k_a^++l}$ over $a$ at fixed $l$, Plancherel gives
\[
 \Big\|\sum_a(1-P_{k_a^+})u_a\Big\|_2
 \lesssim \sum_{l\ge0}\Big(\sum_a 2^{-2(k_a^++l)}
       \|\nabla u_a\|_2^2\Big)^{1/2}
 \lesssim 2^{-D}N^{-1}\|f\|_2 .
\]
Chebyshev bounds the exceptional measure by a constant times
\[
 U\left[X^v\left(b^{v-v_-}+D^{-2(1+\alpha)(1-v_-/v)}
 +b^{-v}D^{-(1+\alpha)(2v-v_-)}\right)+X^2 2^{-2D}D^{(1+\alpha)(v_--2)}\right].
\]
Choose $B>(A+v)/(v-v_-)$, then $\eps>0$ small so
$\eps(A+v)<2(1+\alpha)(1-v_-/v)$ and $\eps(A+v+Bv)<(1+\alpha)(2v-v_-)$.
\end{proof}

\subsection{Two layers of projections}\label{up:upper-events}
Each later interval in Proposition~\ref{cor:marcextract} gives a layer of
cylinders. Varying $a$ rescales both lengths by the same factor. Besides
local sparsity we need \eqref{up:eq:mpcar} to sum over all shorter scales in
each cube.

For $A\ge A_0\ge2$,
$B\ge2$, write $\mathcal P_A$ for a variable bound $CA^C$ depending
only on $n,\alpha$ and the band constant. The power of $B$ will be explicit.
Use finitely many active indices $j$, meaning
\begin{equation}\label{up:eq:active}
 D=2^j,\qquad N=D^{1+\alpha}\ge(2A)^{C_0}B
\end{equation}
with $C_0$ sufficiently large. Set $\sigma=e^{-D/A_0}$ and use one
common list of $m$ directions with
\begin{equation}\label{up:eq:mpband}
 \sup_{\xi\in\Sph}\#\{i:|v_i\cdot\xi|\le\sigma^{1/(100n)}\}
 \le C_\alpha A_0^{1+\alpha} m/N .
\end{equation}
At each $j$ take at most $A$ families, each containing finitely many
$a\in\Z$ with two lengths
\begin{equation}\label{up:eq:mplengths}
 R_\nu(a)=R_{\nu,0}2^{-aD},\quad \nu=1,2,\qquad
 e^{10D/A_0}\le R_2(a)/R_1(a)\le e^{50D}.
\end{equation}
For $R=R_\nu(a)$ tile by half-open $R$-cubes $C$ on a translated grid. Each
profile $\one_{U_{i,C}}$ has $U_{i,C}\subset v_i^\perp$ a finite-measure
union of half-open grid cubes of side $R e^{-100D}$, with one grid per
direction and length. Require relative measure $\le B/N$ on every $\sigma
R$-ball and, per family and layer, for every cube $V$,
\begin{equation}\label{up:eq:mpcar}
 \sum_{a:R\le\ell(V)}\sum_{C:C\cap V\ne\varnothing}
 \frac Rm\sum_i|U_{i,C}|\le (B/N)|V| .
\end{equation}
At $x\in C$ a layer is present if $\#\{i:\pi_i x\in U_{i,C}\}\ge m/A$. Let
$E_j$ be the union over families and $a$ of events with both layers present.
Assume finite cost
\begin{equation}\label{up:eq:mpcost}
 U_j=N^{-P}\sum_{\text{families},\,a,\,\nu,\,C}
                   \frac{R_\nu(a)}m\sum_i |U_{i,C}|.
\end{equation}
Lemma~\ref{lem:singlelayer} on a rescaled tile gives
\begin{equation}\label{up:eq:mpsingle}
 |\{x\in C:\text{layer present}\}|
 \le \mathcal P_A B^{1/d}N^{-P}\frac Rm\sum_i |U_{i,C}|.
\end{equation}
Hence $|E_j|\le\mathcal P_A B^{1/d}U_j$. By \eqref{up:eq:mpcar}
the sum of all layer measures in $V$ with $R\le\ell(V)$ is at most
\begin{equation}\label{up:eq:mplocal}
 \mathcal P_A B^P N^{-\beta}|V| .
\end{equation}

For induction we extend hits of density $\ge H$ to nearby points at cost
$O(H^{-1})$, retaining both sparsity estimates.

Double balls of radius $t\le C_nR$, $C_n=10\sqrt n$, centered at profile
points with density $\ge H$ on the ball, $0<H\le1$. Enlarge each profile to
all grid cells meeting such doubled balls from its tile or a tile with
touching closure. Subject to the new \eqref{up:eq:active}, we obtain
\begin{equation}\label{up:eq:mpenlarge}
 A'=2A,\quad A'_0=A_0,\quad B'=C_* B/H,\quad
 U'_j\le C_* H^{-1} U_j
\end{equation}
with $C_*=C_*(n)$. Indeed rounded balls of radius at least the mesh
size lie in a maximal function level set at height $c_nH$. Smaller
balls add boundedly many cells per occupied cell. This proves the cost
bound and \eqref{up:eq:mpcar}, since neighboring tiles have bounded
multiplicity and meet a fixed dilate of $V$ for $R\le\ell(V)$.
Local sparsity is trivial for $H\le C'_nB/N$ with $C_*$ large.
Otherwise balls of radius $\ge\sigma R$ fail the density test by covering.
Repeat the maximal and grid estimates with the original profile restricted
to a fixed dilate of the $\sigma R$-ball in question.

\subsection{Comparing two depths}
At the smaller depth choose an intermediate cube $W$ with
$R_1(b)\ll\ell(W)\ll R_2(b)$. The first layer is sparse there and the second
tests small densities on such cubes. At the larger depth we split according
to $R_1(a)\le\ell(W)$ or $R_1(a)>\ell(W)$.

For $j>k$ write $D_0=2^k$, $L=D_0^{1+\alpha}$, $\omega=e^{-D_0/A_0}$. Call
families at $j$ long and at $k$ short. For a short family and index $b$ put
$l=R_2(b)$ and denote the first layer event by $G_b$. Use dyadic cubes $W$
of side $\omega l\le w<2\omega l$. By \eqref{up:eq:mplengths} and
\eqref{up:eq:mplocal}, $G_b$ has density $\le\mathcal P_A B^P L^{-\beta}$ on
every cube of side $\omega w$. For dyadic $V$ we also have
$\sum_{\mathrm{families},\,b:w\le\ell(V)}|G_b\cap V|\le\mathcal P_A B^P
L^{-\beta}|V|$. If all marked $W$ lie in $Z$, summing over maximal marked
cubes gives
\begin{equation}\label{up:eq:mpmax}
 \left|\bigcup_{\text{families},\,b,\,W\text{ marked}}(W\cap G_b)\right|
 \le \mathcal P_A B^P L^{-\beta}|Z|.
\end{equation}

Let $F$ in a cube of side $h$ have density at most $\rho$ on cubes of
side $\omega h$, with $L\rho$ sufficiently small. For arbitrary
integrable profiles $\one_{V_i}$,
\begin{equation}\label{up:eq:mpdensity}
 |\{x\in F:\#\{i:\pi_i x\in V_i\}\ge m/(2A)\}|
 \le \mathcal P_A L^{-d/n}\rho^{1/n}\frac h m\sum_i |V_i| .
\end{equation}
Rescale to a unit cube. Apply
Lemma~\ref{lem:recursive} with $r=\omega^{1/(100n)}$, $\delta=\omega$,
$K=C_\alpha A_0^{1+\alpha} m/L$. Condition \eqref{up:eq:active} ensures the threshold
bound, $m\rho/(2AK)\lesssim L\rho$, and
$K^{1-1/n}(m/(2A))^{-2+1/n}\le\mathcal P_A L^{-d/n}/m$.
If sets $F_b$ have density $\le\rho$ on their $W$ cubes, covering gives
density $O_n(\rho)$ on cubes of side $\omega l$. By \eqref{up:eq:mpdensity}
in the short second-layer tiles, the union of intersections of $F_b$
with their respective second layers costs at most
\begin{equation}\label{up:eq:mpfinal}
 \mathcal P_A (L^\beta\rho)^{1/n}U_k,\qquad P-d/n=\beta/n .
\end{equation}

For each short choice, long witnesses with $R_1(a)\le w$ have density
$\le\mathcal P_A B^P N^{-\beta}$ in $W$ by \eqref{up:eq:mplocal}. For
$R_1(a)>w$, a witness $x\in W$ of both long layers is high at $H$ if in each
layer $\ge m/(2A)$ hits have density $\ge H$ on $B(\pi_i x,C_n w)$. Then
$W\subset E'_j$ by \eqref{up:eq:mpenlarge}, since displacement $\le\sqrt
n\,w$ reaches only neighboring tiles.

For $H\le c_n$ the union of the remaining low witnesses intersected
with $G_b$ has relative measure in $W$ at most
\begin{equation}\label{up:eq:mplow}
 \mathcal P_A B^{1/d} L^{-P}H.
\end{equation}
Indeed one layer has $\ge m/(2A)$ hits of density $<H$. An occupied cell
gives density $\ge c_n$ up to the mesh radius, so $w<R_1(a)<C_n w e^{100D}$.
This leaves $O_n(1)$ indices $a$ per family, each with $O_n(1)$ tiles
meeting $W$. One test ball covers $\pi_i W$, so low profile points there
have measure $\lesssim H w^d$ per tile and direction. Apply
\eqref{up:eq:mpdensity} in $W$ using the band bound at $k$ for profiles from
$j$, with $F=G_b\cap W$ and $\rho=\mathcal P_A B^P L^{-\beta}$. By
\eqref{up:eq:active}, $L\rho\le\mathcal P_A(B/L)^P\ll1$. Now $P/n=1/d$ and
$(d+\beta)/n=P$.

\subsection{Counting simultaneous events}
To gain $M^{-r}$ with a fixed power of $A$, select a depth with many larger
witnesses. Sum low densities on unmarked cubes and apply induction to
enlarged events on marked cubes.

\begin{lemma}\label{up:lem:multicount}
For the data in Subsection~\ref{up:upper-events}, every integer $r\ge6$,
finite set $J$ of active indices and $M\ge1$,
\begin{equation}\label{up:eq:mp}
 \left|\left\{x:\sum_{j\in J}\one_{E_j}(x)\ge M\right\}\right|
 \le C_r A^{C_2}B^{1/d} M^{-r}\sum_{j\in J}U_j .
\end{equation}
The exponents $C_0$ in \eqref{up:eq:active} and $C_2$ here are
independent of $r$.
\end{lemma}

\begin{proof}
Induct on $\#J$ with a common constant $K_r$ replacing $C_r$ for all
parameters. Put $\mathcal U=\sum_{j\in J}U_j$. Fix $C_0$ as above and
take $C_2$ at least one larger than the power of $A$ in \eqref{up:eq:mpsingle}.
Round $M$ up. For $M\le C'_r\log_2(2A)$ sum \eqref{up:eq:mpsingle},
using $(\log_2(2A))^r\lesssim_r A$. Choose $C'_r$ before $K_r$.

Otherwise take the $\lceil M/4\rceil$-th smallest of $M$ witnessing
indices, denoted by $k$. Then $k\ge M/4$ and at least $M/2$ witnesses
belong to $J_k=\{j\in J:j>k+M/8\}$. At fixed $k$ the union over $J_k$
of witnesses with $R_1(a)\le w$ has density on each $W$ at most
$\mathcal P_A B^P\sum_{j\in J_k}2^{-j\beta(1+\alpha)}
\lesssim\mathcal P_A B^P L^{-\beta}2^{-(1+\alpha)\beta M/8}$.
By \eqref{up:eq:mpfinal} the intersection with the short second layers
costs at most $\mathcal P_A B^{1/d}2^{-(1+\alpha)\beta M/(8n)}U_k$.
Here and below $L\rho$ is small by $B/L\le(2A)^{-C_0}$.

Lowering $H_0$ to $2^{-i}H_0$ increases the bound for $(B')^{1/d}U'_j$ by a
factor $2^{iP}$. Requiring $2^{i/2}$ times as many witnesses gives the
summable factors $2^{-i/2}$ for low densities and $2^{i(P-r/2)}$ in the
induction.

For $R_1(a)>w$ put $\gamma=(1+\alpha)M/64$, $H_i=(B/L)2^{-\gamma-i}$,
$i\ge0$. For each short choice mark $W$ at level $i$ if $\ge (M/16)2^{i/2}$
indices in $J_k$ admit high witnesses at $H_i$ somewhere in $W$. On
never-marked cubes discard the $<M/16$ indices high somewhere at $H_0$. Each
remaining witness is low at $H_i$ and high at $H_{i+1}$ for some $i$, since
every hit has positive density. At most $(M/16)2^{(i+1)/2}$ indices qualify
at this level. Summing \eqref{up:eq:mplow} and dividing by $M/4$ bounds the
required relative measure in $W$ of points in $G_b$ by
\[
 \mathcal P_A B^{1/d}L^{-P}\sum_{i\ge0}2^{i/2}H_i
 \lesssim \mathcal P_A B^P L^{-\beta}2^{-\gamma}.
\]
Thus \eqref{up:eq:mpfinal} costs $\mathcal P_A B^{1/d}2^{-\gamma/n}U_k$.

At fixed $k,i$, enlarge all data at $j\in J_k$ by \eqref{up:eq:mpenlarge}
with $H=H_i$, independently of the short choice. Each marked $W$ lies
entirely in at least $(M/16)2^{i/2}$ enlarged events. For $C'_r$ large,
\[
 (2A')^{C_0} B'/L=C_*(4A)^{C_0}2^{\gamma+i}\le2^{(1+\alpha)M/8+i}.
\]
Since $N/L=2^{(1+\alpha)(j-k)}$, the new cutoff removes at most
$i/(1+\alpha)+1<(M/32)2^{i/2}$ indices. Induction on the remaining proper
subset and \eqref{up:eq:mpmax} bound the contribution by
\[
 \mathcal P_A B^P L^{-\beta}K_r
 (2A)^{C_2}(C_*B/H_i)^{1/d}
 ((M/32)2^{i/2})^{-r} C_*H_i^{-1}\mathcal U .
\]
After extracting $B^{1/d}$ we have
\[
 B^P L^{-\beta} H_i^{-P}2^{-ir/2}
 =2^{-(1+\alpha)k+P\gamma}2^{-i(r/2-P)}\le2^{-(1+\alpha)k/2-i/2}
\]
since $k\ge M/4$, $r\ge6$. The sum over $i,k$ costs at most
$C_r''\mathcal P_A 2^{-(1+\alpha)M/8}$ times the proposed bound, below half
for large $C'_r$. Other costs sum to
$\mathcal P_A B^{1/d}2^{-c_\alpha M}\mathcal U$. Exponential decay absorbs
the fixed powers of $A$ and $M^r$. Choose $K_r$ last.
\end{proof}

\section{Proof of the Main Theorems}\label{sec:sum}
Theorem~\ref{main}(1) follows from counting large outputs across depths and
summing over levels. Part (2) uses interpolation at each depth.
Section~\ref{sec:marc-obstruction} proves Theorem~\ref{thm:obstruction}.

\subsection{From three intervals to two layers}
Assume $q>v_*$. The first interval controls density and the other two provide projections.
Since input levels depend on depth, take arbitrary $g_j\in L^2$,
$|g_j|\le1$, for finitely many depths in either linear problem. Put
\[
 \mathcal H_j=\{|Y_jg_j|>\sqrt D/X\},\quad
 \mathcal U=\sum_j D^{-q/2}\mathcal B_j(g_j),\quad D=2^j.
\]
We claim that for some fixed $C_1,C$, whenever $X\ge2$, $j\ge C_1\log_2(2X)$
throughout, $H_0\ge1$ and $r\ge6$ is an integer,
\begin{equation}\label{up:eq:height-count}
 \left|\left\{\sum_j\one_{\mathcal H_j}\ge H_0\right\}\right|
 \lesssim [X^{-2}+C_r X^C H_0^{-r}]\mathcal U .
\end{equation}
The terms bound exceptions and repeated occurrences, respectively. We will
take $X$ a power of the multiplicity, so $C,C_1$ must be independent of $r$.

Use a common empirical list satisfying \eqref{eq:marcband} at all depths.
Taking $U=D/A_0$ and $C_*$ large gives \eqref{up:eq:mpband}. Fix all powers
of $X$ before increasing $C_1$.

On $\mathcal H_j$, Lemma~\ref{up:lem:extract} with $A=3$ yields one annular
output above $X^{-b}$, $b\ge1$ fixed, outside a set of measure
$O(X^{-3}\mathcal U)$. After dilation and time translation apply
Proposition~\ref{cor:marcextract} with parameter $C'X^b$ and error exponent
$3$ to $\Delta_{a,D}g_j$ normalized by a fixed supremum bound. Undoing
dilation and summing costs $O(X^{-3}\mathcal U)$ since $\sum_a
E_D(\Delta_{a,D}g_j)\lesssim E_D(g_j)$ and $N^{-\beta}=D^{-q/2}$.

This yields $\le X^C$ families per depth, each with an annular list, an
interval type and a translated triple $J_0<J_1<J_2$ of lengths and gaps $\ge
D/X^C$. For $t_*=X^{-C'}$ sufficiently small and some $a$, the normalized
early output on $J_0$ exceeds $t_*$ in norm (event $F_a^0$), and
$\#\{i:|h_{i,a}|>t_*\}\ge mt_*$ on each $J_l$, $l=1,2$. Here $h_{i,a}$
denotes the physical directional output on $J_l$ with input cutoff
$\Delta_{a,D}$, suppressing $l$. The factor $\chi_D$ is redundant there.
Choose $A_0$ a sufficiently large power of $X$ and put
\[
 R_l(a)=2^{-aD+\inf J_l},\qquad \sigma=e^{-D/A_0}.
\]
Then \eqref{up:eq:mplengths} holds and the largest early line
scale is at most $\sigma^{10}R_l(a)$ for either $l$.

To remove dense parts of the later projections, localize the early event
using this gap. Fix $l$, write $R=R_l(a)$ and tile by $R$-cubes $C$.
Whenever $\ell(W)\ge\sigma R/(100\sqrt n)$,
\begin{equation}\label{up:eq:height-early}
 |W\cap F_a^0|\lesssim X^C N^{-\beta}|W|.
\end{equation}
Restrict $g_j$ to $3W$ before the radial cutoff. The radial and directional
scales are $\le C2^{-aD}$ and $\le\sigma^{10}R$, respectively. As in
\eqref{eq:marcpair}, the error is $O_n(\sqrt{1+D}\,\sigma^8)<t_*/2$. Apply
\eqref{eq:marctail} with $D/|J_0|\le X^C$ to this localized annular input of
$L^\infty$ norm $O(1)$ and energy $O(|W|)$.

For marking, each hit needs positive density at small radii. Let $U_{i,C}$
be the union of half-open grid cells in $v_i^\perp$ of side
$\delta=Re^{-100D}$ meeting
\[
 \pi_i\{x\in\overline C:|h_{i,a}(x)|\ge t_*/2\}.
\]
Use one grid per direction and length. Each point in such a cell lifts to a
witness in $3C$ at height $t_*/4$ by a transverse shift $\le\sqrt d\,\delta$
from an original witness. Indeed Bernstein and \eqref{eq:marctrivial} give
$\|\nabla h_{i,a}\|_\infty\lesssim 2^{(a+1)D}\sqrt{1+D}$ and
$2^{(a+1)D}\delta\le2^{8D}e^{-100D}$. By \eqref{eq:marcproj}, valid for the
triples by bounded overlap and the same line count, and bounded annular
overlap,
\begin{equation}\label{up:eq:height-profile}
 \sum_{a,C}\frac Rm\sum_i |U_{i,C}|
 \lesssim X^C N^{-1} E_D(g_j).
\end{equation}
This holds per layer and family, including the normalized dual time
integral. To remove dense clusters allowed by \eqref{up:eq:height-profile},
we count only points of $F_a^0$ losing many hits.

Take $A\ge A_0$ a fixed power of $X$ bounding the number of families with
$2/A\le t_*$. From $U=U_{i,C}$ delete cells containing a point $z$ where
$|U\cap B(z,10\sigma R)|>(B_0/N)|B(z,10\sigma R)|$, with $B_0$ to be chosen.
Centering at a retained point gives density $\le C_nB_0/N$ for the remainder
$U'_{i,C}$ on every $\sigma R$-ball. Since $\delta\ll\sigma R$, the weak
$(1,1)$ maximal theorem on $v_i^\perp$ bounds the $\sigma R$-neighborhood of
deleted cells by $O_n(N|U|/B_0)$ in measure. Partition $C$ into cubes of
side in $[\sigma R/(100\sqrt n),\sigma R/(50\sqrt n)]$. Those meeting the
deleted cylinder project into this neighborhood and have total volume
$O_n(RN|U|/B_0)$ by slicing. By \eqref{up:eq:height-early}, the part of
$F_a^0\cap C$ losing $\ge m/A$ hits costs at most
\[
 X^C N^{-\beta}\frac N{B_0}\frac Rm\sum_i |U_{i,C}|.
\]
By \eqref{up:eq:height-profile} the sum over both layers,
families and depths costs $O(X^C B_0^{-1}\mathcal U)$. Choose
$B_0$ a sufficiently large power of $X$ to make this at most
$X^{-2}\mathcal U$. Outside these exceptions both layers retain
at least $m/A$ hits for a witnessing triple.

For \eqref{up:eq:mpcar} fix a cube $V$ of side $h$. To avoid paying $|V|$
per annulus, localize once for all sufficiently small scales.

For $R\le h<R2^{|J_l|}e^D$ there are $O(1)$ indices $a$ per family by scale
separation $\ge2^D$. Covering a fixed dilate of the projected tile at radius
$\sigma R$ gives $|U'_{i,C}|\lesssim B_0R^d/N$. With $O_n((h/R)^n)$ tiles
meeting $V$, this costs $O(B_0|V|/N)$. Otherwise $R\le h$ implies
$R2^{|J_l|}\le e^{-D}h$. Restrict $g_j$ to $9V$ before all these annular
cutoffs. On triples of tiles touching $V$ the kernel error is
$O_n(\sqrt{1+D}\,e^{-D})<t_*/8$. Apply \eqref{up:eq:height-profile} at the
surviving height $t_*/8$ to this single input of energy $O(|V|)$. The cost
$O(X^C|V|/N)$ allows a fixed power $B$ of $X$ for both sparsity conditions.
Choose $C_1$ to ensure \eqref{up:eq:active} and all preceding size
requirements.

By \eqref{up:eq:height-profile} and $1+P=\beta$, $\sum_j U_j\lesssim
X^C\mathcal U$ in \eqref{up:eq:mpcost}. Lemma~\ref{up:lem:multicount} plus
the exceptions gives \eqref{up:eq:height-count}. Approximate $\nu$ by common
lists at all finitely many depths. Bounded convergence of symbols and
Plancherel give $L^2$ convergence for each $Y_j g_j$. Pass to an almost
everywhere convergent subsequence. Strict thresholds and energy convergence
allow Fatou's lemma.

\subsection{Summation at the two endpoints}
For the operator and its adjoint we order $|Y_j f(x)|$ by size
and seek a summable bound in the rank $M$. For simple $f$ supported on a set
of finite measure write
\[
 f=\sum_{t\in\Z}2^t f_t,\qquad
 f_t=2^{-t}f\one_{\{2^{t-1}<|f|\le2^t\}},\quad
 e_{j,t}=2^{qt}\mathcal B_j(f_t).
\]
By \eqref{up:eq:Epair},
$\mathcal A=\sum_{j,t}e_{j,t}\lesssim\|f\|_q^q$.
Let $z_j=|Y_j f|$ and $N_h(x)=\#\{j:z_j(x)>2^h\}$ for $h\in\Z$.
We show for positive integers $M$ that
\begin{equation}\label{up:eq:height-many}
 \sum_{h\in\Z}2^{qh}|\{N_h\ge M\}|\lesssim M^{-q-2}\mathcal A.
\end{equation}

The ratio $2^w=2^t\sqrt D/2^h$ determines which moment to use. Choose
$\eta>0$ with $\eta v<|v-q|/2$ for $v=v_\pm$. If $z_j>2^h$, then for some
$w=t+j/2-h\in\tfrac12\Z$,
\[
 |Y_j f_t|>c_\eta\sqrt D\,2^{-w-\eta|w|},
 \qquad c_\eta\sum_{w\in\frac12\Z}2^{-\eta|w|}<1 .
\]
By \eqref{up:eq:Epair}, the measure of this event times $2^{qh}$
is bounded by
\[
 C2^{(v-q)w+\eta v|w|} e_{j,t}\lesssim 2^{-c|w|}e_{j,t},
 \qquad
 v=\begin{cases}v_-,&w\ge0,\\ v_+,&w<0.\end{cases}
\]
At fixed $w,j$,
summing in $h$ counts each admissible $t$ at most once.
This proves \eqref{up:eq:height-many} for bounded $M$ and bounds
the total cost of events with $|w|>L$ by $C2^{-cL}\mathcal A$.

Among $O(\log M)$ remaining offsets, one must occur at many depths. For
large $M$ put $L=\lceil c_0\log_2 M\rceil$, $cc_0>q+3$, and $X=M^{c_1}$,
$c_1>(1+\eta)c_0+1$, $2c_1>qc_0+q+4$. All remaining thresholds are $\ge\sqrt
D/X$.
Fewer than $M/2$ depths lie below $C_1\log_2(2X)$. Thus,
outside the discarded tail, $N_h\ge M$ implies that some
$|w|\le L$ gives at least $M/(2(4L+1))$ active depths with
$|Y_j f_{h-j/2+w}|>\sqrt D/X$, taking a nonintegral subscript
to mean zero. For fixed $w$, the relation $t=h-j/2+w$ gives
$2^{qh}D^{-q/2}=2^{-qw}2^{qt}$ and hence
\[
 \sum_{h,j}2^{qh}D^{-q/2}\mathcal B_j(f_{h-j/2+w})
 \le 2^{-qw}\mathcal A .
\]
Consequently \eqref{up:eq:height-count} bounds the remaining
weighted cost by
\[
 C(4L+1)2^{qL}\mathcal A
 \left[X^{-2}+C_r X^C\left(\frac{2(4L+1)}M\right)^r\right].
\]
Choose $r>\max(6,Cc_1+qc_0+q+4)$ to obtain
\eqref{up:eq:height-many}. For the $M$th largest value $z_{(M)}$
at each point, padded by zeros, dyadic integration now gives
\[
 \Big\|\sum_j Y_j f\Big\|_q\le \sum_{M\ge1}\|z_{(M)}\|_q
 \lesssim\mathcal A^{1/q}\sum_{M\ge1} M^{-1-2/q}
 \lesssim\|f\|_q.
\]
The adjoint bound gives $L^{q'}\to L^{q'}(H)$ for the forward sums by
density and duality. First exhaust the annuli at finitely many depths, using
bounded overlap and Plancherel for $L^2$ convergence. Then add $S_1$ and
exhaust the depths to obtain $(L_t f)_t$ in $L^2(H)$. At each stage pass to
an almost everywhere convergent subsequence in $H$ and apply Fatou.
Interpolation, the initial line estimate and scaling give
Theorem~\ref{main}(1).

\subsection{The open interval in higher dimensions}\label{rem:higher}
For $4+2\alpha<q\le v_*$, Proposition~\ref{prop:marcinterval} supplies no
$v_-<q$ for $w\ge0$ in the preceding argument. We interpolate a higher
moment with the decaying $L^2$ bound at each depth. Put $c=1/(d(v_*-2))$, so
\[
 R_n(1+\alpha)=\frac{4(1+\alpha)(1-c)}{1-2(1+\alpha)c}.
\]
We prove sufficiency for $p^\#<R_n(1+\alpha)$. For either operator,
synthesis at a single $v>v_*$ requires no assumption $q>v_*$. For $|f|\le1$
this gives the first estimate below, and bounded overlap and the strip mass
give the second.
\[
 \|Y_j f\|_v^v\lesssim D^{v/2-(1+\alpha)\beta}\|f\|_2^2,\qquad
 \|Y_j f\|_2\lesssim D^{-1/2-\alpha}\|f\|_2.
\]
Real interpolation between $L^2$ and the restricted strong estimate at $v$
gives strong type at $2<w<v$ with exponent of $D$
\[
 \tfrac12-\frac{1+\alpha}{w}
 \left(2+\frac{w-2}{d(v-2)}\right).
\]
Indeed restricted weak type, the layer decomposition and an equivalent norm
on weak $L^v$ give $L^{v,1}\to L^{v,\infty}$. Apply Lorentz interpolation
\cite{BL}, also for Hilbert-valued inputs or outputs. Since $2(1+\alpha)c<1$
and $R_n(1+\alpha)\le v_*$, this exponent is negative for fixed
$2<w<R_n(1+\alpha)$ and $v>v_*$ close enough to $v_*$. Sum geometrically and
use duality. The range $R_n(1+\alpha)\le p^\#\le q$ remains open.

\section{Sharpness and Counterexamples}\label{sec:marc-obstruction}
For real even $\Omega$, a self-adjoint time average tests both
$p$ and $p'$. Writing $w=\max(p,p')$, we will compare the upper
bound $M^{n/w}$ in \eqref{eq:marc-necessary} with a lower bound
of order $M^{n/q}$ for a difference of admissible kernels.

\subsection{Choosing the lattice directions}
We need many resonances per direction and few directions per
nonzero frequency. For primitive $v$ with $|v|\asymp R$, the perpendicular
lattice has covolume $|v|$. Balancing its expected count $M^d/R$
with the number $N$ of directions leads, for large integers $M$, to
\[
 X=M^{1/\beta},\qquad R=X^d,\qquad
 N=X^n=(M/X)^d,\qquad T=N^{1/(1+\alpha)}.
\]
For a pair of caps of radius $e^{-T}$ and mass $1/N$, the moment cost
at an equator through their centers and the gain at an orthogonal
frequency are governed by
\[
 T^{1+\alpha}/N=1,\qquad \sqrt T=M^{n/q}.
\]
All constants below are independent of $M$.

\begin{lemma}\label{lem:marc-vectors}
There is a list $\mathcal V$ of $\asymp N$ primitive integer
vectors $v$ with $R\le |v|\le2R$ having the following properties.
\begin{enumerate}
\item Every nonzero $h\in\mathbb Z^n$ perpendicular to a listed
vector has length at least $c_n X$.
\item Every hyperplane through the origin contains at most $K_n$
listed vectors, counted with multiplicity.
\item For every unit $u$ and $0<r\le1$,
\[
 \#\{v\in\mathcal V:|u\cdot v|\le r|v|\}
 \lesssim_n N(r+X^{-1/2}).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We impose (1) before sampling, check (3) on independent draws
and enforce (2) by deletion.

M\"obius inversion gives limiting primitive proportion $1/\zeta(n)$
in the annulus, since the fraction divisible by $b$ is $O_n(b^{-n})$
for $b\le2R$ and zero otherwise. Thus there are $\asymp R^n$
primitive vectors. Unit cubes give the band count
$O_n(R^n(r+R^{-1}))$. For $n=2$ take all these vectors. Then
$R^2=N$, the shortest perpendicular integer vector has length $|v|$,
and each line contains at most one antipodal pair.

For primitive $h$, let $\Lambda_h=h^\perp\cap\mathbb Z^n$.
Adjoining $w\in\mathbb Z^n$ with $h\cdot w=1$ to a basis of
$\Lambda_h$ gives a basis of $\mathbb Z^n$. Its height $1/|h|$
gives $\operatorname{covol}(\Lambda_h)=|h|$. For $A\ge1$,
\[
 \#\{v\in\Lambda_h:|v|\le A\}
 \lesssim_n A^d/|h|+A^{d-1}.
\]
If these points span the hyperplane, rounding in $d$ independent
such vectors gives covering radius at most $dA$. The bound then
follows by comparing volumes of Voronoi cells. Otherwise unit
separation in dimension at most $d-1$ suffices.
For $n\ge3$, summing over primitive $0<|h|<c_nX$ excludes at most
$C_n(R^d(c_nX)^d+R^{d-1}(c_nX)^n)\lesssim_n c_n^d R^n$
vectors, since $R=X^d$. For $c_n$ small, $\gtrsim_n R^n$ remain.

Draw $\lfloor N\rfloor$ times independently and uniformly from the
remaining vectors. Delete $v$ if a primitive $h\in\Lambda_v$,
$|h|\le H_0=C_nR^d$, is orthogonal to at least $K$ earlier
original draws. This gives (2) with $K_n=K$. Indeed, complete a
maximal independent sublist in a hyperplane to rank $d$ using
coordinate vectors. The signed maximal minors yield such a normal
after division by their greatest common divisor.

Conditioning on $v$ confines all relevant normals to $\Lambda_v$.
For $H\le |h|<2H$ we have $H\ge c_nX/2$ and $O_n((H/X)^d)$
choices by (1). For each, the expected number of earlier hits is
at most
\[
 C_n N\big((RH)^{-1}+R^{-2}\big)
 = C_n(X/H+X^{2-n}).
\]
For each hit count $Z$, the binomial bound
$\PP(Z\ge K)\le\EE\binom ZK\le(\EE Z)^K/K!$
gives, on summing over dyadic $H\le H_0$ with $K>d$, a deletion
probability at most
\[
 \frac{C_n^K}{K!}\left(1+X^{d(d^2-1)-(n-2)K}\right).
\]
Choose $(n-2)K>d(d^2-1)$ with $K$ large, then $M$ large so
this is $<1/100$. By Markov's inequality at least half the
draws survive with probability $>0.9$.

For (3), put $\eta=X^{-1/2}$. Replace $u$ by an $\eta$-net point
and $r$ by $\eta\lceil(r+\eta)/\eta\rceil$. The enlarged count $Z$
satisfies $\EE Z\lesssim_n N(r+\eta)$ by the unit cube bound.
Independence gives $\EE 2^Z\le e^{\EE Z}$, hence
$\PP(Z>C_n N(r+\eta))\le e^{-cN\eta}$ for large $C_n$.
There are polynomially many tests in $X$, so (3) holds with
probability $1-o(1)$ and survives deletion.
\end{proof}

\subsection{The torus test and construction of the kernel}
A product Fej\'er kernel tests all resonant frequencies at once.
Random signs will turn the lattice count into an $L^1$ lower bound.

\begin{proof}[Proof of Theorem~\ref{thm:obstruction}]
For a real even kernel $\Omega$ put
\[
 S_T^\Omega f(x)=\frac{2\log 2}{\sqrt T}
       \int_{T/(4\log 2)}^{T/(2\log 2)} 2^{-t}F_{\Omega,t}(x)\,dt.
\]
By Cauchy--Schwarz in $t$, $|S_T^\Omega f(x)|\le\sqrt{\log 2}\,\mu_\Omega(f)(x)$.
Polar coordinates in \eqref{intro:identity} show that $S_T^\Omega$
is convolution with a finite real even measure.
Substituting $u=t\log 2$ gives its multiplier
\[
 m_T^\Omega(\xi)=\frac2{\sqrt T}\int_{T/4}^{T/2}
  \int_{\Sph}\Omega(\theta)
  \frac{\sin(2\pi e^u \theta\cdot\xi)}{2\pi e^u \theta\cdot\xi}
  \,d\theta\,du ,
\]
where the quotient equals one at zero. On the probability torus
$\mathbb T^n$ define
\[
 c_k=\prod_{i=1}^n(1-|k_i|/M)_+,\qquad
 U_M(\Omega)=\sum_{0\ne k\in\mathbb Z^n}
        c_k m_T^\Omega(k)e^{2\pi i k\cdot x}.
\]
Here and below $T$ is tied to $M$ as above.

If $\mu_\Omega$ is of restricted weak type $(p,p)$, set
$w=\max(p,p')$. Integration over a set and self-adjointness
of $S_T^\Omega$ give
\[
 |\langle S_T^\Omega\mathbf1_A,\mathbf1_B\rangle|
 \lesssim_{p,\Omega}|A|^{1-1/w}|B|^{1/w}
\]
uniformly in $T$. Indeed for $p>2$ interchange $A$ and $B$.
Splitting $B$ by the sign of the output and integrating the
positive and negative layers of any real bounded integrable $f$
yields, by H\"older in the layer variable,
\[
 \int_B|S_T^\Omega f|\lesssim_{p,\Omega}
 |B|^{1/w}\|f\|_1^{1-1/w}\|f\|_\infty^{1/w}.
\]
To transfer this estimate to the torus, take
$f=\mathbf1_{[0,H]^n}\sum_{k\ne0}c_k e^{2\pi i k\cdot x}$,
$H\in\N$. The polynomial is the product Fej\'er kernel minus one
\cite{Zyg}, so $\|f\|_1\le2H^n$ and $\|f\|_\infty\le 2M^n$.
On $B=[L,H-L]^n$ with $L=\lceil e^{T/2}\rceil$ and $H>2L$,
finite propagation gives $S_T^\Omega f=U_M(\Omega)$ exactly.
Divide by $|B|$ and let $H\to\infty$ with $M$ fixed. This proves
\begin{equation}\label{eq:marc-necessary}
 \|U_M(\Omega)\|_{L^1(\mathbb T^n)}
 \lesssim_{p,\Omega} M^{n/w}.
\end{equation}

Since $e^{-T}=o(M^{-B})$ for each fixed $B>0$, exact hyperplane
counts suffice near the equator. Elsewhere we use the band count.

For each $v\in\mathcal V$ let $\rho_v$ be the probability density
uniform on the two antipodal caps of radius $\delta=e^{-T}$
centered at $\pm v/|v|$, and put $\rho_0=1/|\Sph|$.
All kernels
\[
 C_M=N^{-1}\sum_{v\in\mathcal V} b_v(\rho_v-\rho_0),
 \qquad b_v\in\{0,1\},
\]
have zero mean, bounded $L^1$ norm and a common finite lower bound.
Fix $\xi\in\Sph$ and $B_0>nd+10$. For any $n$ vectors with
$|v\cdot\xi|\le M^{-B_0}|v|$,
\[
 |\det(v_1,\ldots,v_n)|\lesssim_n R^nM^{-B_0}<1.
\]
Integrality forces all such vectors into one hyperplane. By
Lemma~\ref{lem:marc-vectors}(2) there are at most $K_n$.
For every cap pair,
\[
 \int_{|\theta\cdot\xi|<\delta e^{-a}}\rho_v(\theta)\,d\theta
 \lesssim_n e^{-a},\qquad a\ge0.
\]
Indeed, if the strip meets a cap, $|\xi\cdot v|/|v|\le2\delta$.
In tangent coordinates the derivative of $\theta\cdot\xi$ along
the unit tangential direction of $\xi$ is $\ge1/2$, and the
Jacobian is bounded. Slicing proves the claim. Layer integration
gives $O_\alpha((1+T)^{1+\alpha}/N)=O_\alpha(1)$ per exceptional
vector. Otherwise $|\theta\cdot\xi|\asymp|v\cdot\xi|/|v|$ on the caps.
Grouping the central values in $(e^{-j-1},e^{-j}]$,
Lemma~\ref{lem:marc-vectors}(3) bounds the remaining cost by
\[
 C\sum_{0\le j\le B_0\log M}(1+j)^{1+\alpha}(e^{-j}+X^{-1/2})\lesssim_{n,\alpha}1.
\]
The constant density has finite moment by spherical integration.

For $0<|k|\le\sqrt n M$, $u\in[T/4,T/2]$, the sinc factor
averaged against $\rho_v$ equals $1+O_n(M^2e^{-T})$ if $k\perp v$.
Otherwise $|\theta\cdot k|\ge(2R)^{-1}-\sqrt n M\delta\ge(4R)^{-1}$
on both caps, so the average is $O_n(R e^{-T/4})$.
Its average against $\rho_0$ is $O_n(e^{-T/8})$ by separating
$|\theta\cdot k|<e^{-T/8}$ and its complement. Consequently
\[
 m_T^{\rho_v-\rho_0}(k)
 =\frac{\sqrt T}{2}\left(\mathbf1_{\{k\perp v\}}+O_n(e^{-T/8})\right)
\]
for all sufficiently large $M$.

To pass from $L^2$ to $L^1$ we control the fourth moment by
randomizing the resonances. Split independent signs $\epsilon_v$
between $A_M$ and $B_M$ by taking $b_v=(1+\epsilon_v)/2$ and
$b_v=(1-\epsilon_v)/2$, respectively. Both kernels retain the
common lower bound. Parseval gives
\[
 U_M(A_M-B_M)=\frac{\sqrt T}{2N}Z+
   O_{L^2(\mathbb T^n)}(\sqrt T M^{n/2}e^{-T/8}),
\]
where
\[
 Z=\sum_v\epsilon_v P_v,\qquad
 P_v=\sum_{0\ne k\in\Lambda_v} c_k e^{2\pi i k\cdot x}.
\]
Separation by $c_nX$ gives $\|P_v\|_2^2,\|P_v\|_\infty\lesssim N$.
Averaging over a fundamental cell yields a translate of the
$M/4$-ball in $v^\perp$ containing $\gtrsim M^d/|v|\asymp N$
lattice points. Subtract one of them from the others. Then
$0<|k|\le M/2$, so $c_k\ge2^{-n}$ and $\|P_v\|_2^2\gtrsim N$.

Put $W=\sum_v|P_v|^2$. Then $\mathbb E\int |Z|^2=\int W\asymp N^2$.
At any nonzero frequency $h$ the only summands of $W$ contributing
have $v\in h^\perp$. Hence Cauchy--Schwarz and Parseval give
\[
 \left\|W-\int W\right\|_2^2
 \le K_n\sum_v\|P_v\|_4^4
 \le K_n\sum_v\|P_v\|_\infty^2\|P_v\|_2^2\lesssim N^4 .
\]
Pairing signs gives $\EE|Z|^4\le3W^2$. On the product
of the torus and the sign space we obtain
\[
 \EE\|Z\|_{L^1(\T^n)}
 \ge \frac{(\EE\int|Z|^2)^{3/2}}{(\EE\int|Z|^4)^{1/2}}
 \gtrsim \frac{(N^2)^{3/2}}{(N^4)^{1/2}}=N .
\]
We may thus fix the signs so that
\begin{equation}\label{eq:marc-violation}
 \|U_M(A_M-B_M)\|_1\gtrsim\sqrt T=M^{n/q}.
\end{equation}

For a single kernel it suffices to lose $M_j^{1/j}$ at test $j$,
since $1/j<n/q-n/w$ eventually for each $w>q$. Choosing between
$A_{M_j}$ and $B_{M_j}$ prevents cancellation by earlier terms.
Let $a_1=1$, $\Omega_0=0$. Choose increasing integers $M_j$
so large that $a_j M_j^{1/j}\ge j$, then put
$a_{j+1}=a_j/(10M_j^n)$. By the triangle inequality we can choose
$C_j=A_{M_j}$ or $B_{M_j}$ so that $\Omega_j=\Omega_{j-1}+a_j C_j$
satisfies $\|U_{M_j}(\Omega_j)\|_1\gtrsim a_j M_j^{n/q}$,
by \eqref{eq:marc-violation}. Absolute summability gives an
$L^1$ limit $\Omega$ having the asserted mean, symmetry, lower
bound and logarithmic moment. By Parseval and
$\|m_T^{C_i}\|_\infty\lesssim\sqrt T$, the contribution of the
tail to the $j$th test is at most
\[
 C M_j^{n/q+n/2}\sum_{i>j}a_i
 \lesssim a_j M_j^{n/q-n/2}=o(a_j M_j^{n/q}).
\]
For each fixed $w>q$ we eventually have $n/q-n/w>1/j$, so
$\|U_{M_j}(\Omega)\|_1/M_j^{n/w}\gtrsim a_j M_j^{1/j}\ge j$.
This contradicts \eqref{eq:marc-necessary}. Since $\Omega$ was
chosen independently of $w$, Theorem~\ref{thm:obstruction} follows.
\end{proof}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-1.25\baselineskip \@plus .25\baselineskip \@minus .1\baselineskip}%
  {.65\baselineskip}{\normalfont\large\bfseries\raggedright}}
\makeatother

\section*{Declaration of AI use}
\noindent
During the preparation of this manuscript, the authors used GPT-6 Astra
to assist with mathematical computations, the development and checking
of parts of the proofs, and language editing. The authors take full
responsibility for the mathematical arguments and the final content of
the manuscript.

\section*{Acknowledgments}
\noindent
J.~Chen and D.~Fan are partially supported by the National Key R\&D
Program of China under Grant No.~2022YFA1005703. Additional support
is provided by the National Natural Science Foundation of China
under Grant No.~12571109 (J.~Chen, D.~Fan, and S.~Ru) and
Grant No.~12371105 (D.~Fan).

\end{document}